\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\definecolor{ink}{RGB}{19,54,86}
\definecolor{accent}{RGB}{0,99,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=accent,
   bookmarksopen=true,bookmarksdepth=2,bookmarksopenlevel=1,bookmarksnumbered=true]{hyperref}
\newcommand{\papertitle}{Fermat’s Last Theorem in Peano Arithmetic}
\hypersetup{pdftitle={\papertitle},
  pdfsubject={A proposed proof of provability by analysis of nonstandard models},
  pdfauthor={},pdfkeywords={mathematical logic, Peano arithmetic, Fermat's Last Theorem, tensor comparison}}
\allowdisplaybreaks[1]
\makeatletter
\def\ps@research{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\small\color{ink}%
  \textit{\papertitle}\hfil\rightmark}%
  \vspace{4pt}\color{accent}\hrule height .45pt}}%
  \def\@oddfoot{\hbox to\textwidth{\small\color{ink}%
  Proposed proof\quad\textbar\quad December 2026\hfil\thepage}}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-3.35ex plus -.7ex minus -.2ex}{1.8ex plus .1ex}%
  {\normalfont\LARGE\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-2.7ex plus -.7ex minus -.2ex}{1.2ex plus .1ex}%
  {\normalfont\large\bfseries\color{accent}}}
\makeatother
\newcommand{\entry}[1]{\par\medskip\noindent{\color{ink}\bfseries #1.}\enspace}
\newcommand{\sourcegroup}[1]{\par\medskip\noindent
  {\color{ink}\bfseries #1}\par\nobreak\smallskip\noindent\ignorespaces}
\newcommand{\Sec}[3]{\section{#2}\label{#1}\markright{#3}}
\newcommand{\Topic}[2]{\subsection{#2}\label{#1}}
\newcommand{\Sref}[1]{\S\ref{#1}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\PA}{\mathrm{PA}}
\newcommand{\ACA}{\mathrm{ACA}_0}
\newcommand{\FLT}{\mathrm{FLT}}
\newcommand{\Def}{\operatorname{Def}}
\newcommand{\MM}{\mathfrak M}

\newcommand{\HH}{\mathcal H}
\newcommand{\sft}{\operatorname{soft}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\lip}{\operatorname{Lip}}
\newcommand{\avg}{\operatorname{avg}}
\newcommand{\ellh}{\ell_0}
\newcommand{\wgt}{\operatorname{wt}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\Vo}{\hyperref[refV]{\textup{[V]}}}
\newcommand{\Ab}{\hyperref[refA]{\textup{[A]}}}
\newcommand{\AT}{\hyperref[refT]{\textup{[T]}}}
\newcommand{\Ad}{\hyperref[refC]{\textup{[C]}}}
\newcommand{\Eg}{\hyperref[refG]{\textup{[G]}}}
\newcommand{\Wi}{\hyperref[refW]{\textup{[W]}}}
\newcommand{\Si}{\hyperref[refS]{\textup{[S]}}}
\newcommand{\Di}{\hyperref[refD]{\textup{[D]}}}
\newcommand{\sourcecite}[1]{\hyperref[ref#1]{\textup{[#1]}}}
\newcommand{\src}[1]{\textup{\texttt{#1}}}
\begin{document}
\pagestyle{research}
\thispagestyle{empty}
\pdfbookmark[1]{Title and abstract}{abstract}
\noindent{\bfseries\color{accent} MATHEMATICAL LOGIC\hfill 17 DECEMBER 2026}
\par\vspace{5pt}{\color{accent}\hrule height .9pt}
\vspace{27pt}
{\noindent\fontsize{25}{29}\selectfont\bfseries\color{ink}%
Fermat’s Last Theorem\\[2pt]in Peano Arithmetic\par}
\vspace{24pt}
\noindent{\bfseries\color{accent} ABSTRACT}\par\smallskip
\noindent This manuscript proposes a proof that Fermat’s Last Theorem (FLT) is provable in first-order Peano arithmetic (PA). The central claim is that there exists a uniform standard bound, provable in PA, on the heights of primitive counterexamples with exponent at least four. The proposed argument combines a finite four-party tensor comparison, spectral geometry, height inequalities and residue-field constructions to exclude counterexamples of nonstandard height in models of PA. Compactness, together with a descent for exponent three, then reduces the problem to a finite search and establishes that PA decides FLT. The established truth of FLT over the natural numbers selects the positive conclusion.

\bigskip
\noindent{\bfseries\color{accent} STATEMENT}\par\smallskip
\noindent Write $\FLT$ for the sentence
\[
  \forall x,y,z,r\,
  \big((xyz>0\ \wedge\ r\ge3)\ \longrightarrow\ x^r+y^r\ne z^r\big).
\]
The decision in Theorem~\ref{decision} is the assertion that either
$\PA\vdash\FLT$ or $\PA\vdash\neg\FLT$. Wiles's theorem \Wi{}
enters only in the deduction of $\PA\vdash\FLT$ in
Corollary~\ref{main}. The argument gives no explicit value of the
height bound.

\bigskip
\noindent{\bfseries\color{accent} SCOPE}\par\smallskip
\noindent This AI-generated manuscript presents a proposed proof
for mathematical review. The submitter claims no credit for the
argument. An AI-assisted review examined the height argument and
tested finite examples of its constructions using exact arithmetic.
The Lean formalization verifies the descent for exponent three
and the reduction to the uniform height bound of
Theorem~\ref{uniform}. It takes that bound as a hypothesis.
Section~\ref{finish} concludes the argument for the bound using
the crossing obstruction of Theorem~\ref{obstruction}.

\bigskip
\noindent{\bfseries\color{accent} READING GUIDE}\par\smallskip
\noindent The argument adapts the tensor methods of \Eg, \AT, \Ad,
\Ab, \Vo{} and \Di. The finite test in \Sref{requests} and its proof in
Appendices~\ref{replay}--\ref{diagproof} can be read separately.
For the height argument, \Sref{short} and \Sref{smooth} treat
the grid, \Sref{special} compares rational lifts at a prime,
and \Sref{finish} collects the parameter choices.

\vfill
\noindent{\color{accent}\hrule height .6pt}
\vspace{6pt}
\noindent\small The proof takes place in ordinary classical mathematics.
Throughout, $\PA$ denotes first-order Peano arithmetic with induction
for every first-order formula. Integer exponentiation abbreviates its
usual primitive recursive definition.\normalsize
\clearpage
\markright{Contents}
\pdfbookmark[1]{Contents}{contents}
\tableofcontents
\clearpage

\Sec{logic}{The statement and its proof strategy}{Logical reduction}

The quantifiers in $\FLT$ on the title page range over the
nonnegative integers. We work in the metatheory throughout.

\entry{The question in context}
Friedman's conjecture on elementary function arithmetic
\sourcecite{F} would give a still weaker theory in which to prove
$\FLT$. McLarty \sourcecite{Mc} examines the foundations of the
modularity argument, and Macintyre \sourcecite{Ma} discusses how
one might formalize Wiles's proof in first-order arithmetic.
Here the proposed route is to bound solutions in arbitrary models
of $\PA$ using arithmetic tensor geometry. In particular, the
exponent ranges over the model. We use the exponential function
defined by recursion in $\PA$ throughout. This matters because
Glivick\'y and Kala \sourcecite{GK} show that a separately axiomatized
exponential can admit counterexamples even over a model of true
arithmetic. The Lean proof of $\FLT$ in \sourcecite{An} and the
equal-exponent case of Beal's conjecture in \sourcecite{B} both
concern the natural numbers. The issue here is the existence of
a derivation in the specified first-order theory.

\begin{theorem}[Decision of Fermat's Last Theorem]\label{decision}
Peano arithmetic decides $\FLT$, in the sense that
\[
               (\PA\vdash\FLT)\quad\text{or}\quad
               (\PA\vdash\neg\FLT).
\]
\end{theorem}

\begin{corollary}[Using Wiles's theorem \Wi]\label{main}
There is a proof of $\FLT$ in $\PA$.
\end{corollary}

The disjunction concerns the existence of proofs. The tautology
$\FLT\lor\neg\FLT$ inside arithmetic would give no such information.

For $c\ge2$ write $h(c)$ for the least integer $h$ with $c\le 2^h$.
Let $P(t)$ say that
\[
  x^r+y^r=z^r,\quad x,y,z>0,\quad r\ge4,\quad
  \gcd(x,y,z)=1,\quad h(z^r)=t
\]
for some integers $x,y,z,r$.

\begin{theorem}[Uniform height bound]\label{uniform}
There is a standard integer $b$ such that
$\PA\vdash\forall t\,(P(t)\rightarrow t\le\overline b)$.
\end{theorem}
The word \emph{standard} is essential. A bound found inside a model
could itself be nonstandard. We use no information from Wiles's
theorem in the argument for this bound.

\Topic{reduction}{From a uniform bound to provability}

A standard bound for $P$ is provable in $\PA$ if and only if
every realization of $P$ in every countable model of $\PA$ is
standard. One direction follows since every predecessor of a
numeral is standard. Conversely, if no bound is provable, then
\[
  \PA\ \cup\ \{P(d)\}\ \cup\
          \{\overline n<d:n\in\mathbb N\}
\]
is finitely satisfiable by completeness, with a single new constant
$d$. Compactness and downward L\"owenheim--Skolem give a countable
model with $P(d)$ and $d$ nonstandard.

In any model with a solution at $r\ge4$, minimize the positive
output base $z$ at that same exponent by induction with parameter
$r$. A common divisor $d>1$ could be cancelled to give a smaller
output, so the resulting solution is primitive. We have $z\ge2$,
and $t=h(z^r)$ exists since $m<2^m$. Monotonicity gives
\[
  2^r\le z^r\le2^t,\qquad x,y,z\le 2^t,\qquad r\le t .
\]

Given Theorem~\ref{uniform}, the normalized tuple lies in the
fixed standard box $1\le x,y,z\le 2^b$, $4\le r\le b$.
Each entry is a numeral, and the recursion equations for powers
on numerals agree with ordinary exponentiation. If the finite
search finds a solution, its numerals witness $\neg\FLT$ in
every model. Otherwise no model has a solution of exponent
at least four. The next descent excludes exponent three in
every model. Completeness gives the indicated proof in each
case. The disjunction requires only the existence of $b$.

Conversely, any proof of $\FLT$ in $\PA$ gives the bound with
$b=0$, since $\PA$ then refutes every instance of $P(t)$ uniformly.
Write $B$ for the assertion of Theorem~\ref{uniform}. By soundness
in the standard model and the finite search above, we have
\[
     (\PA\vdash\FLT)\quad\Longleftrightarrow\quad
        B\ \land\ (\mathbb N\models\FLT).
\]
This equivalence in the metatheory uses no assumption about the
truth of $\FLT$. Given that truth, $B$ alone is equivalent to
provability.
The substantive task is to exclude a solution whose height is
larger than every standard numeral, without making standardness
an induction predicate.

\Topic{cube}{The exponent three}

We give the descent using Eisenstein integers, with every
minimization stated inside the model. For a classical descent
in the third cyclotomic ring over the standard integers see
\sourcecite{E}.

Work in a model $M$ of $\PA$. Let $D$ be its signed integers,
represented by pairs with
$(a,b)\sim(c,d)$ if $a+d=b+c$. The ring operations on differences
give a discretely ordered domain. Its nonnegative elements are
exactly the images of $M$. A polynomial condition on signed
integers, with existentially quantified signed variables, translates
into arithmetic by replacing each variable by a difference and
clearing subtractions in equalities. Thus a nonempty definable
set of positive values has a least element by the least number
principle in $M$. We use this principle only for the specific
polynomial conditions below.

\paragraph{A cube extraction identity.}
Consider a domain in which, for $a\ne0$, one can choose a divisor
$d$ of $a,c$ of the form $d=ua+vc$. Say two elements are coprime
when a linear combination of them is one. If $ab=c^3$ and $a,b$
are coprime, then $a$ is a cube times a unit. Indeed, expansion of
$(ua+vc)^3$ gives $a\mid d^3$. Conversely, choose $p,q$ with
$pa^2+qb=1$. Then
\[
                 a=pa^3+qc^3
\]
is divisible by $d^3$. This proves the assertion by cancellation.
In $D$ the units are $\pm1$, both cubes.

We use the identity in $D$ and in $E=D[\omega]$, where
$\omega^2+\omega+1=0$. In $D$ minimize a positive linear
combination of $a,c$ and use division with remainder. In $E$
minimize the positive norm of a linear combination, with
\[
 N(u+v\omega)=u^2-uv+v^2,\qquad
 4N(u+v\omega)=(2u-v)^2+3v^2 .
\]
For division of $x$ by $y\ne0$, put $B=N(y)$ and round the
two coordinates of $x\bar y$ to multiples of $B$, say $Bq$.
Rounding uses signed integer division. Each coordinate of
$w=x\bar y-Bq$ has twice its absolute value at most $B$.
Consequently $N(w)\le 3B^2/4<B^2$. As $w=(x-qy)\bar y$,
multiplicativity gives $N(x-qy)<B$. Dividing either generator
by a minimizing combination leaves a remainder that is again a
combination. Minimality forces it to vanish. These two minima
therefore supply the required B\'ezout divisors.

\paragraph{A minimal signed solution.}
Suppose $x^3+y^3=z^3$ with $xyz\ne0$, and minimize $(xyz)^2$
among such triples in $D$. Every common divisor of the triple is
a unit, by division and cancellation. If $d$ divides $x,y$, a
B\'ezout divisor of $d,z$ must therefore be a unit. Thus $d$ is
coprime to $z$ and divides $z^3$, so $d$ is a unit. Taking a
B\'ezout divisor of $x,y$ proves coprimality. Rotation
$(x,y,z)\mapsto(y,-z,-x)$ preserves the equation and the measure,
so all pairs are coprime.

Every element of $D$ is $3q$ or $3q\pm1$ by centered division.
In the latter cases its cube is $\pm1$ modulo nine. Three such
residues cannot satisfy the equation. Rotate to arrange $3\mid z$,
so $3\nmid y$. Write $z=3c$. Since $3\mid(x+y)^3$ we have
$x+y=3l$. Substituting $x=3l-y$ gives
\[
 l(3l^2-3ly+y^2)=3c^3 .
\]
Thus $3\mid ly^2$. The centered remainder of $y$ gives a
B\'ezout identity with three, whence $3\mid l$. Put $l=3t$.
We obtain
\[
 x+y=9t,\qquad tA=c^3,\qquad A=27t^2-9ty+y^2 .
\]
Here $t\ne0$, and $3t,y$ are coprime because $x+y,y$ are.
In particular $t,A$ are coprime. The extraction identity in $D$
shows that $t$ is a cube.

\paragraph{Extraction in $E$.}
Put $B=(6t-y)+3t\omega$ and $\rho=1+2\omega$.
Then $B\bar B=A$, $\rho^2=-3$, and $B-\bar B=3t\rho$.
The coordinates of $B$ are coprime. Their B\'ezout identity
shows that $B$ is coprime in $E$ to $3t$, hence also to $\rho$
and to $3t\rho$. Subtracting gives coprimality with $\bar B$.
Apply the extraction identity to $B(t\bar B)=c^3$ to obtain
$B=\varepsilon w^3$ for a unit $\varepsilon$.

Call the coefficient of $\omega$ the second coordinate. For
$w=u+v\omega$ the second coordinate of $w^3$ is $3uv(u-v)$.
Its first coordinate cannot be divisible by three, for then
both coordinates of $B$ would be. As the second coordinate of
$B$ is divisible by three, multiplication shows that the second
coordinate of $\varepsilon$ is also divisible by three. The
identity for $4N$ and $N(\varepsilon)=1$ force that coordinate
to vanish. Thus $\varepsilon=\pm1$ and, after changing the sign
of $w$ if necessary, $B=w^3$.

\paragraph{The smaller triple.}
We now have $t=uv(u-v)$. Any common divisor in $D$ of $u,v$
divides both coordinates of $B$, so it is a unit. The three
factors of $t$ are therefore pairwise coprime. Since $t$ is a
cube, the same extraction identity in $D$ gives
\[
              u=a^3,\qquad v=b^3,\qquad u-v=d^3 .
\]
The triple $(b,d,a)$ solves the equation and has nonzero product.
From $(bda)^3A=c^3$ and $|A|\ge1$ we get
$|bda|\le |c|<|z|\le|xyz|$. This contradicts minimality.

This proves Theorem~\ref{decision} given Theorem~\ref{uniform}.
The semistable modularity theorem \Wi{} and the argument of
Frey, Serre and Ribet \sourcecite{R} give $\mathbb N\models\FLT$.
Soundness rules out the negative disjunct, giving
Corollary~\ref{main}. Only this last step uses the truth of $\FLT$.

\Topic{guide}{Dependency of the arguments}
Fix a countable $\MM\models\PA$ with a primitive solution of
nonstandard height $h$. We seek a contradiction.

\begin{enumerate}
\item In $(\MM,\Def(\MM))$ we construct a nonnegative value
$\HH$ on nonzero rational tensors with legs assigned to points
of a plane. Its value on a wire is distance times log rank.
\Sref{fourpair} reduces existence of the plane to the finite
obstruction in Appendices~\ref{replay}--\ref{diagproof}.
\Sref{height-thm} gives the height estimate.
\item The local values $Q_p$ derived from $\HH$ satisfy a sum
bound over finite lists of primes. In \Sref{test}, each prime
admitting certain matrix and rank data contributes a deficit
of at least one for the same rational tensor. Thus the primes
admitting these data are bounded in $\MM$.
\item In \Sref{witt}--\Sref{transport} the Fermat solution supplies
fixed integer matrices and, for every sufficiently large prime,
a polynomial test and decoder with the forbidden ranks.
\Sref{finish} gives the order of the choices.
\end{enumerate}

\entry{Sources}
The geometry follows \Eg{} and \Ab, the finite obstruction follows
\Di{} and \AT, and the height argument adapts Appendix A of \Ad.
The arithmetic test uses \Vo, Sections 3--7 and Appendix A, and the
polarization and packet constructions of \Ab. We give the arguments
for internal data here. The \hyperref[sourcelist]{source notes}
detail the adaptations.

\Sec{codes}{Arithmetic constructions and their scope}{Arithmetic coding}

Unless qualified by \emph{standard}, finite means finite in $\MM$.
A list of possibly nonstandard length requires one code for the
entire list, even when its entries are infinite objects.

\Topic{definable}{Definable sets and real names}
Let $\Def(\MM)$ consist of sets definable by first-order formulas
with number parameters. Substituting these definitions for the
finitely many set parameters of an arithmetical formula proves
arithmetical comprehension and induction in $(\MM,\Def(\MM))$.
This is the familiar model proof of the arithmetical conservativity
of $\ACA$ over $\PA$ (see \Si). Each construction uses a fixed
formula. No uniform truth predicate is needed.

Finite lists, rationals, polynomials, matrices, rational tensor
maps and decompositions have integer codes. Induction on coded
recursions gives polynomial division, determinants, rank by row
operations and the Chinese remainder algorithm. Real names give
rational approximations within $2^{-j}$ at precision $j$.
Comparisons of given names are arithmetic, so we may select
maxima in coded lists. For a bounded nonempty family indexed
arithmetically by integers, the strict upper cut of its infimum
asks whether some value is below the rational threshold. The
least passing index gives a choice with any prescribed positive
slack.

We use ordinary real functions with arithmetic moduli. For example
$\exp x$ on $|x|\le b$ has a power series whose absolute terms
decrease geometrically past $2b+1$. The sum through that point is
bounded by an explicit integer using factorials. Logarithms can be
obtained by inversion on a compact positive interval with rational
bounds, using strict bracket tests. Square roots use bisection,
and all strict choices of scalar parameters can use rational slack.
The elementary limits of exponentials against powers follow by
a term of the exponential series, or by the binomial theorem.
These arguments also apply when the bounds are parameters.
Logarithms are natural in the main text unless a base is displayed.
The appendices use binary logarithms.

\entry{Compact presentations}
A code consists of countably many bounded real coordinates with given
rational bounds and a list of forbidden open rational cylinders.
The list can be given by an arithmetic definition in existing codes.
The following operations are available in $\ACA$.
\begin{enumerate}
\item Feasibility is an arithmetic predicate. After rescaling to
the unit cube, interleave binary expansions and reject finite
prefixes whose closed boxes are known to be covered by one of the
listed open cylinders. A real in a forbidden open cylinder eventually
has such a prefix. Existence is equivalent to having surviving
prefixes at every level, by weak K\"onig's lemma.
\item A choice can be made uniformly from a sequence of nonempty
presentations. The set of extendible nodes of all their trees is
given by one arithmetic formula. Following the first live child
uses ordinary recursion on integers relative to that set.
\item Projections onto any specified list of coordinates are compactly
presented. Exclude an open box with rational endpoints whenever its
closure has empty intersection with the projection. Emptiness is
tested before projecting. The complement is exhausted by these
boxes by compactness.
\item Minima and maxima of a coded continuous function with supplied
uniform approximation are obtained by testing rational thresholds
and adding the closed equality to the optimum. Finite lists of strict
conditions on a compact set admit uniform slack when their open
sets cover it, by the finite subcover property.
\end{enumerate}
We present continuous constraints by excluding certified open
violations. To choose a sequence of counterexamples, first specify
integer bounds and positive rational gaps, then apply the compact
choice above. Quantification over arbitrary real names would
require a separate justification.

\Topic{choices}{Simultaneous choices and minimization}
For the addition of midpoints we present all stages jointly.
At each finite stage realize the preceding presentation, extend
the witness and infer feasibility of the next stage. Induction
applies to the arithmetic predicate on finite prefixes. A single
path then makes all choices. Iterating choices depending on
previous infinite answers would be unjustified in general.

For a sequence of tuples with coordinatewise bounds, choose
nested binary boxes on increasing finite sets of coordinates,
retaining infinitely many indices at each stage. This last test
is arithmetic in the sequence. A diagonal subsequence converges
in every coordinate. Coordinates absent at finitely many stages
may be padded by zero.

\entry{Two compact optimizations}
Normalize each coordinate affinely into $[0,1]$. Minimizing
$\sum_j2^{-j-1}x_j$ on a nonempty compact set gives a pointwise
minimal element. To obtain an extreme minimizer of a continuous
linear functional on a compact convex set, maximize
$\sum_j2^{-j-1}x_j^2$ on its minimizing face. Both tails have
known moduli. Strict convexity at any differing coordinate makes
this maximizer extreme on the face and hence on the original set.

\entry{Standard constants}
If $h$ exceeds every standard integer, each fixed standard
positive power of $h$ dominates every standard polynomial in
$\log h$. Thresholds depending on data constructed from $h$,
such as tensor dimensions, may exceed $h$.

\Sec{spectra}{Two comparisons of rational tensors}{Spectral points}

\Topic{arrays}{Arrays, legs and wires}
An array with a finite list of index sets, or \emph{legs}, is a
tensor in the standard bases. We multiply arrays by tensor product,
grouping all legs assigned to the same party. Thus an index at one
party can itself be a tuple. A restriction $X\le Y$ means that
one rational linear map at each party transforms $Y$ into $X$.
We allow permutations within a party, insertion of a dimension-one
leg and deletion of unused basis positions. A nonzero rational
scalar can be put on any one map. Consequently nonzero scalar
multiples have equal values for any invariant monotone under
restriction.

At a fixed list of $k\ge2$ parties a direct sum $X\oplus Y$ puts
the two arrays in separate blocks at every party, with all mixed
blocks zero. The zero tensor and the all-one scalar tensor are
zero and one, respectively, up to mutual restriction. We use $lX$
for $l$ direct copies when $l$ is a multiplicity. A sum in one
format, $\sum X_i$, is ordinary addition of entries and is a
restriction of the direct sum, by folding the blocks. For a nonempty
sublist $S$ let $D_S(q)$ be the array with a common $q$-valued
label on $S$, equal to one at constant label tuples and zero
elsewhere, with other parties trivial. The special case
$I_q(a,b)=D_{\{a,b\}}(q)$ is an identity matrix, called a
\emph{wire}. Two successive wires of the same size can be joined
by summing out their common end with the equality pairing.

\Topic{preorder}{The blocked comparison}
Fix integral representatives of the rational arrays. The following
relation is the rational-field case of \Ad, Definition A.2.
We give details on estimates and quantifiers because a failure
of this relation will be essential.

Write $X\preceq Y$ if for every
integer $c\ge1$, rational $\epsilon>0$ and seed bound $b\ge1$, there exist
a block bound, a finite library of integral local maps, an exponent
bound $C$ and a threshold. For every $n$ above the threshold and
every partition of its positions into seeds of sizes at most $b$, we require
\[
 X^n=P_n+G_n+L_n,\qquad
 G_n\in2^{cn}\Z,\qquad |L_n|\le2^{-cn}\quad\text{entrywise}.
\]
Each of at most $2^{\epsilon n}$ summands in $P_n$ uses a partition
into bounded blocks coarsening the seeds, one choice of library maps
on each block of $Y^n$, and a scalar in $2^{-Cn}\Z$ of absolute value
at most $2^{Cn}$. Summands can have different partitions. Rational
$\epsilon$ can be tested after raising to its denominator power.
A seed is a nonempty subset of positions. A block acts on the
tensor product of the copies indexed by it. The library may depend
on the parameters preceding $n$ but is uniform over all partitions
and lengths to which it is applied. All quantifiers are first-order.

\entry{Semiring rules}
We check the properties in \Ad, Lemma A.3.
Clear denominators and round scalar coefficients at the end to binary
precision linear in $n$. For $X\le Y$ take the same maps on each copy and
group them by the seeds. Clear a fixed denominator per copy
and approximate its reciprocal power by a dyadic number to
sufficiently many bits per copy. Since the cleared output grows
at most exponentially, this costs only the allowed small error. For composition first choose outer
blocks and use those blocks as inner seeds. The inner accuracy absorbs
the outer exponential denominators, numbers of entries and sizes.
Concretely, the sum of absolute coefficients in any
output row after applying the outer maps and summing their
terms is at most $2^{an}$ for a fixed integer $a$. Denominators
divide $2^{Cn}$. Use accuracy at least $c+a+C+3$ for the
inner comparison, $c+2$ for the outer accuracy and at most
half the requested rate for either. The composites use finitely
many block maps, since a block in the inner library contains
only boundedly many outer blocks. This proves transitivity
and shows that the relation is independent of integral
representatives. Tensoring by an integral tensor
only increases the accuracy required, by the logarithm of its
largest absolute entry rounded upwards. Insertion of a trivial party
and merging parties preserve the comparisons.

For direct sums group seeds into pieces of sizes in $[d,3d]$ with
$d\ge b$ large. In $(X\oplus Z)^n$ there are at most
$(3d+1)^{n/d}$ patterns of counts of $X$ positions on the pieces.
If their total is at least $\theta n$, apply the old comparison to
these positions with the portions of the pieces as seeds. Use the
word tags at every point to apply the same maps to all words of this
pattern. Enlarge each block to whole pieces. The errors are bounded
per word. For totals below $\theta n$ use a fixed number $r$ of
restrictions of $Y$ summing to $X$, at cost at most $r^{\theta n}$
terms. To see the simultaneous map explicitly, group the letters
of a word within each piece by the tags of its direct-sum positions.
Act on the $Y$ positions of the group by the indicated library map
and identically on the others, then undo the grouping with $X$ in
place of $Y$. The block map is the direct sum of these maps over
the permitted local words. Only whole pieces occur because the
nonempty portions of the pieces are seeds. Pieces with zero count
use identities. A word contributes to just one pattern, with
errors tensored by a bounded-entry exponential from the $Z$ factors.
Increase the accuracy per $X$ position by a factor $1/\theta$ and
by this entry bound in logarithmic units. In the small-count case
number the restrictions in word order inside each piece. The
number of choices per piece only depends on the count. To
return to integral maps, clear a common denominator for the
$r$ one-letter restrictions, the same at each occurrence.
Its total power is fixed by the pattern. Round its reciprocal
at the end with enough extra bits to pay for the entry bounds
and the number of terms.
Choose $d$ large and then $\theta$ and the inner rate small.
The zero-supply case follows from the rank bound below.

These constructions prove compatibility with multiplication and
direct sum. On passing to equivalence by mutual comparison one
gets a commutative ordered semiring. The same assertion for
ordinary restriction follows immediately from the block maps.

\Topic{rank}{Rank and spectral points}

Flatten across any partition of the parties into two nonempty
sets, regarding the tensor as a matrix. Combine all block maps at a party
and absorb each scalar into one map. The entries still have binary
height $O(n)$. Flattening rank cannot increase under $\preceq$.
Indeed suppose the demand has an invertible $r$-minor $A$ and the
supply rank is $s<r$. Restrict to the powered minor and take
$2^\epsilon s<r$. The integer matrix $B=A^{\otimes n}-G_n$ is
nonsingular since $(A^{-1})^{\otimes n}G_n$ is zero modulo two over
the rationals integral at two if $c>v_2(\det A)$. In the row expansion
of $\det B=\det(P_n+L_n)$ at most $(2^\epsilon s)^n$ rows may come
from $P_n$. Its entries have size $2^{O(n)}$. Each other row
contributes at most $2^{-cn}$ entrywise. With $r^n$ rows, the
factorial in the determinant bound costs at most $n r^n\log_2 r$
bits and the row choices at most $r^n$ bits. Taking $c>1+\log_2 r$
as well forces $|\det B|<1$ eventually, a contradiction.

\entry{The spectrum}
We use Strassen's asymptotic spectrum of tensors \sourcecite{St}
and the variant for blocked comparison in \Ad.
For either ordinary restriction or $\preceq$, a spectral point
$\phi$ is a monotone unital semiring homomorphism to $\R_{\ge0}$.
Every nonzero tensor is between the unit and a finite sum of units.
The coordinate intervals $[1,\#\text{entries}]$ and the closed
additive, multiplicative and monotonicity conditions present a compact
space. Monotonicity is required for every pair in the arithmetic
preorder. The space is nonempty since a flattening rank is additive on
direct sums, multiplicative on products and monotone. In particular
$X\preceq0$ forces $X=0$, which also deals with the zero-supply
case above.

\begin{lemma}[Strict comparison]\label{strict}
If $\phi(X)<\phi(Y)$ at all the indicated points and $X,Y\ne0$,
some integer $K$ satisfies $X^m\preceq K Y^m$ for all $m\ge1$.
The same is true with ordinary restriction throughout.
\end{lemma}
\begin{proof}
We detail the countable version of the argument of \Eg, Lemma 2.2.
In the proof, $\preceq$ stands for whichever comparison is being used.
Pass to the additive group completion and invert all nonzero tensor
classes. This is a countably presented rational algebra. Equalities
are witnessed by a common denominator, a further nonzero multiplier
and an additive stabilizing summand. Let $P$ be the cone of finite
sums $(a-b)/s$ for $b\preceq a$ and $s\ne0$. All these definitions
are arithmetic. Flattening rank shows $-1\notin P$. All coordinates
are order bounded by integers, using $s\ge1$ and the bound on $a$.
For instance $a/s\le r$ follows from $a\le r$ and $1\le s$
in the cone order. Take the sum of the individual bounds for
a general rational linear combination.

If $z\notin P$, the cone $P'=P-\Q_{\ge0} z$ still excludes $-1$.
A normalized rational-linear functional nonnegative on $P'$ exists.
For any finite list of conditions on coordinates and their rational
relations, inconsistency would by rational elimination give a
nonnegative rational combination of the inequalities, together with
linear equalities, proving $-1\in P'$. The coordinate bounds are
themselves cone inequalities. This is the finite linear alternative,
proved by eliminating the variables in succession. Compactness
therefore gives a state on the whole algebra with value at $z$ at
most zero.

In the compact space of states on $P$, minimize evaluation at $z$
and choose an extreme minimizer by the strictly convex objective
above. For any nonzero tensor $s$, multiplication by either
$u=s/(1+s)$ or $v=1/(1+s)$ preserves $P$. Both have positive
lower bounds since $1\le s\le r$ for some integer $r$.
The two functionals $\ell(u\,\cdot)$ and $\ell(v\,\cdot)$,
normalized at one, express $\ell$ as a proper convex combination.
Extremality gives $\ell(uh)=\ell(u)\ell(h)$ and similarly for $v$.
Since $vs=u$ this proves $\ell(sh)=\ell(s)\ell(h)$.
The restricted state is a spectral point, with the indicated extension
to fractions.

By compactness choose $b\ge1$ with $b\phi(Y)>(b+1)\phi(X)$ throughout.
Thus $bY-(b+1)X\in P$. Clearing the finite witnesses gives a nonzero
$c$ and a tensor $D$ such that
\[
          bcY\oplus D\ \succeq\ (b+1)cX\oplus D.
\]
Choose $q$ with $qcY\succeq D$. Start with $q(b+1)cY$, set aside
$qcY$ for $D$, and use the comparison $q$ times retaining $D$.
Dropping $D$ gives $c'Y\succeq c'X$ for $c'=q(b+1)c$.
Reuse this multiplier at each factor. Since $c'$ dominates one, any integer $K\succeq c'$
then works.
\end{proof}

\begin{lemma}[Weak comparison]\label{weak}
If $\phi(X)\le\phi(Y)$ at all blocked spectral points, then
$X\preceq Y$.
\end{lemma}
\begin{proof}
The zero cases follow by the rank bound and the zero restriction.
If $\phi(X)\le\phi(Y)$ everywhere, for each $j$ apply the strict
result to $X^j$ and $2Y^j$. At powers $jm$ this gives
$X^{jm}\preceq K_j2^mY^{jm}$. First take $j$ large and then $m$
large to make the log multiplicity per copy arbitrarily small.
It remains to absorb the direct copies into the rate.

Suppose for one large block length $j$ that
$X^j\preceq lY^j$ with $\log_2(l)/j<\epsilon/3$.
For a prescribed seed bound $b$, group seeds of each size $s\le b$
into batches of $j$. For each batch line up the first positions as
one unit of $j$ copies, the second positions as another, and so on.
The $s$ units together are one seed at the unit level. There are at
most $jb(b+1)/2$ unused positions. Apply the comparison at increased
accuracy per unit with small rate. Expanding the choices of copies
of $Y^j$ costs at most $l$ per unit. Supply the unused positions by
a bounded sum of restrictions, keeping their seeds intact. This is
the batching argument of \Ad, Lemma A.4.

Here is a detail about denominators. For the supply take an integral
representative of $Y$ whose entries have gcd one. A B\'ezout
combination of its entries is one. Extracting the entries by
coordinate projections and placing the outputs at prescribed basis
positions therefore writes any fixed integral demand as a finite
sum of integral images of $Y$. Products of these images handle
the unused positions without introducing a denominator into the
large error. The number of unused positions is bounded independently
of the length, so their costs are absorbed by the rate and accuracy
slack. Given the desired
accuracy per original copy, take more than $j$ times that accuracy
per unit. This proves the claimed comparison. All inductions here
are over finite codes or arithmetical feasibility predicates.
\end{proof}

\Sec{midpoint}{Interpolation on finite lists of parties}{Midpoints}

\Topic{scales}{Distances and widths}
Use either spectrum. We pass to logarithms, assigning the value
$-\infty$ to the zero tensor. At width $w>0$ put
\[
  \sft_w(t_1,\ldots,t_l)=w\log\sum_i\exp(t_i/w).
\]
Use the maximum at $w=0$. Direct sums at full width take this
value, and ordinary sums in one format cost at most this much.
In particular the overhead over the largest value is at most
$w\log l$.

At scale $w>0$ the value of a tensor is $H=w\log\phi$.
At $w=0$ set $H=0$ off zero. For any nonempty sublist $S$ write
$d(S)=H(D_S(2))/\log2$ with unused legs trivial. Comparison of
powers with adjacent binary alphabets gives $H(D_S(q))=d(S)\log q$.
For pairs this defines a pseudometric, writing $d(a,b)=d(\{a,b\})$.
Indeed $I_{2^j}$ is the product of $j$ binary wires. Comparing
$I_{q^n}$ with the bounding powers of two and dividing by $n$
gives the log formula for any $q$. The triangle inequality follows
by contracting two successive wires. The diameter is at most $d(S)$, which in turn is at most
the length of any spanning tree,
by equating all labels at each node. A leg of dimension $q$ can
be moved a distance $d$ at cost at most $d\log q$. Thus zero-distance
sites may be identified, and evaluations extend continuously in
leg positions.

For a positive-width sublist, $H$ divided by that width is again the
log of a spectral point there. The issue is the direct sum rule on
a proper sublist. In the $n$th power of a direct sum, project onto
each type of word. Its value is the sum of the factor values and
$d(S)$ times the log multinomial coefficient. The power is bounded
below by the maximum of these values and above by that maximum plus
the ambient width times the log number of types. This follows by
local permutations, padding and the ordinary sum inequality. After
division by $n$ the error vanishes. The multinomial expansion, or
the bounds of the largest term and the number of terms in that
expansion, gives the soft sum at width $d(S)$. Comparisons on the
sublist survive adjoining trivial legs. This proves consistency
under restriction. A one-party tensor has value zero when
nonzero. All values on a list of zero width are likewise zero
off zero, by moving all its legs to one party.

\Topic{extend}{Adjoining a midpoint}
We need extensions which preserve evaluations of \emph{all} rational
tensors at the old positions. We use the product test of \Eg{}.
A finite configuration is a choice of scale and a spectral point
on a finite list, with its restrictions to all sublists.

Start with a finite configuration with $H=w\log\phi_0$ and positive
width. Given $a,b$ at distance $d>0$, prescribe on a new configuration
the old evaluations $\phi_0$ with trivial new leg, and prescribe
$2^{d/(2w)}$ for both new binary wires $az,bz$.
If impossible, finite compactness gives $s$ tests including the
two wires and $\sigma>0$ such that some evaluation or its reciprocal
relative to its prescribed value differs by a factor at least
$1+\sigma$ at every point. Write $f$ for the prescribed evaluations
on formal products of tests. Take $T$ to be the product of their
$e$th powers with $(1+\sigma)^e>8s$. Let $T_i$ run over the $2s$
variants obtained by deleting or doubling a single exponent. Take
positive integer multiplicities with
\[
             \frac1{8s}<\frac{r_i f(T_i)}{r f(T)}<\frac1{4s}.
\]
Some variant at any point beats the main product after these
multiplicities. Indeed a relative excess is magnified by doubling,
a relative deficiency by deleting. The larger ratio is at least
$(1+\sigma)^e/(8s)>1$. Thus $rT\preceq\bigoplus_i r_iT_i$ by
Lemma~\ref{weak} in the blocked case. For ordinary restriction
use Lemma~\ref{strict} with bounded overhead at powers.

Replace the two bundles at $z$ of sizes $u,v$ in bits by
$\lceil(u+v)/2\rceil$ wires $ab$. At the target contract $z$ by
matching the equal bundles and summing the copy labels. On the
supply side pull this covector through the map at $z$ on each block.
For each supply word what is needed is a matrix on the two bundles.
Transmit the smaller bundle between $a,b$ and use the matrix at the
other end. This requires at most the available number of wires,
including when words are grouped. In fact the minimum of the two
total bundle lengths in a block is at most half their sum.
A matrix with side lengths $2^u,2^v$ is obtained from the identity
of the smaller size by putting all its entries on one end. Use the existing direct sum tags
to choose the maps. Bounded blocks give a finite library again.
Contractions are integral and have at most exponential loss at
infinity, absorbed by initially increasing the accuracy.
For ordinary restriction the overhead disappears on taking roots
of powers. Thus the comparison of the modified tensors holds at
$\phi_0$. The target keeps its prescribed evaluation and each
variant increases it by a factor at most two, by the width bound.
Their weighted sum is strictly below $r f(T)$, a contradiction.

\entry{Simultaneous construction}
A zero-distance duplication can be made by merging the two parties
for evaluation. The mixed blocks of a full direct sum after merging
are zero and can be removed, and merging preserves the comparisons.
If the whole list has zero width take the zero value off zero.
Prescribe formal midpoints for all pairs at each finite stage.
Zero distances are handled by repetition. The width on a finite
list is bounded by the spanning tree estimate, with an explicit
bound from the previous diameter and the number of sites. Existence
at each stage is arithmetic by compact presentation. Joint
compactness gives a simultaneous system on the countable union,
without iterating an operation of choosing new infinite sets.

\Topic{halving}{Joint midpoint convexity}
Here is a quantitative version of the argument of \Ab{}, Section 10.
We will use it twice. It applies to the present logarithmic values,
and later to a local quantity $Q_p$. The required rules for the
quantity $P$ are monotonicity for integral restrictions, the ordinary
sum bound at one fixed ambient width $w$, homogeneity under powers,
and exact additivity with a wire of value $d(a,b)\log q$.
We need only integral restrictions of the form specified below.
A new stationary index on a wire is assigned the indicated site,
even if it coincides with another leg.

For a nonzero tensor let
$N(a),N(b),N(z)$ be its values with a list of $h$ legs of dimensions
$q_i$ at starts $a_i$, ends $b_i$, and midpoints $z_i$, respectively.
Allow any stationary legs, and put $d_i=d(a_i,b_i)$. A midpoint has distances $d_i/2$ to both ends. For each integer
$r\ge0$ we claim
\[
 N(z)\le\frac{N(a)+N(b)}2
       + h(r+1)w\log2+2^{-r-1}\sum_{i=1}^h d_i\log q_i.         \tag{M}
\]

\entry{One moving leg}
Omit zero distances and dimensions one. For a distinguished leg
of dimension $q$ write $X=\sum_i e_i\otimes X_i$. On degree $l$
of the exterior algebra let $L_i$ be exterior multiplication by
$e_i$ and $D_j$ contraction by its $j$th dual. Put
$R=\binom ql$, $R_\pm=\binom q{l\pm1}$. The integral identity
$D_jL_i+L_iD_j=\mathbf{1}_{i=j}I_R$ gives
\[
 X I_R(a,b)=U+V,\qquad
 U_i=\sum_j X_j\otimes D_jL_i,\quad
 V_i=\sum_j X_j\otimes L_iD_j .
\]
The two new wire ends are stationary. With the new $i$ at $z$,
$U$ is obtained from the old $j$ at $b$ using wires of sizes
$R$ along $az$ and $R_+$ along $zb$. The maps at $z,b$ have
entries from $L_i,D_j$. For $V$ start at $a$ and use $R_-$ along
$az$ and $R$ along $zb$. These are integral maps.

For any $|c|\le d\log q$ choose the \emph{smallest} $1\le l<q$
with $(q-l)/(l+1)\le e^{c/d}$. It exists since the final ratio
is $1/q$. Then
\[
                   R_+/R\le e^{c/d},\qquad R_-/R\le e^{-c/d}.
\]
For the latter use minimality if $l>1$, and $1/q$ otherwise.
This choice has no rounding loss. Subtract $d\log R$ from each
value. The two upper bounds are $N(b)+c/2$ and $N(a)-c/2$.
Take $c=N(a)-N(b)$, allowed by moving the leg on a wire.
The sum costs at most $w\log2$ beyond their common bound.

\entry{Several moving legs}
Induct on $h$ in (M). Write the four endpoint values as $N_{ja},N_{jb}$,
where $j=0,1$ locates all other moving legs at their starts or ends.
Put $\delta_j=N_{ja}-N_{jb}$ and
\[
 F_\gamma(N)=\tfrac12(N_{0a}+N_{1b})+\gamma(\delta_1-\delta_0).
\]
Its weights for $0\le\gamma\le1/4$ are nonnegative and sum to one.
Independent midpoint interpolation of the distinguished leg and
the other legs gives $F_{1/4}$, plus the inductive error for the others
and $w\log 2$ for the distinguished leg.

Suppose $F_\gamma$ is a bound up to error $E$ for all tensors with
these moving dimensions and positions and any stationary legs.
Apply the preceding split with $c=(\delta_0+\delta_1)/2$.
For $U,V$, after subtracting the stationary wire cost, upper tables
in row $j$ are respectively
\[
    (\min(N_{ja},N_{jb}+c),N_{jb}),\qquad
    (N_{ja},\min(N_{jb},N_{ja}-c)).
\]
Indeed both operators can act at the same endpoint, or the preceding
wire construction can be used there instead. The differences between
columns become $\min(\delta_j,c)$ or $\max(\delta_j,c)$.
Their change from row zero to row one is halved in both tables,
and the diagonal entries do not increase. Thus $F_{\gamma/2}$ is a
bound with error $E+w\log2$. A zero summand can be omitted. Repeat
$r$ times and bound the residual by $2^{-r-1}d\log q$.
This proves (M).

\entry{Joint convexity}
Apply (M) to $X^k$ and divide by $k$. The error is
\[
  h(r+1)w\log(2)/k+2^{-r-1}\sum_i d_i\log q_i .
\]
Choose $r$ first, then $k$, to make it arbitrarily small. The
moving dimensions stay $q_i^k$ and each new stationary end has
dimension at most $2^{q_i^k}$. Induction to depth $h(r+1)$ uses
an arithmetic predicate on tensor codes with the positions fixed
and arbitrary stationary legs. There is no further spectral choice.

\Topic{completion}{Completion and marked limits}
Applying the inequality to one binary wire gives, for any midpoints,
\[
 d(m(x,y),m(x',y'))\le
               \tfrac12\big(d(x,x')+d(y,y')\big).
\]
Thus midpoints are unique in the metric quotient. On fast
Cauchy names from the dense list take termwise midpoints with
a fixed shift of precision. Dyadic subdivision and continuity
then give unique geodesics. Distance and nonzero tensor values
are jointly convex along them by continuity and leg transport.

\entry{Countable configurations}
Record all rational tensor values on finite tuples in one code.
Impose consistency under permutations, adjoining trivial legs and
merging repeated positions, with the direct sum rule at each
tuple's own width as in \Sref{scales}. Distance bounds give
coordinate bounds by the spanning tree estimate. The rules are
closed, since fixed nonzero arrays have values tending to zero
at vanishing width. This gives a compact presentation. It also
shows that finite tuples of Cauchy names inherit the rules in
the completion. A \emph{plane} is such a system with Euclidean
distances on rational points, extended by leg transport.

\entry{Marked limits}
After rescaling, retain a specified countable list of marked
points, such as rays at rational parameters, and all their finite
midpoint expressions. For each fixed pair the distances are
bounded on a tail. Take a single diagonal subsequence as in
\Sref{choices} for these distances and all the tensor values
on finite tuples. The closed rules persist, including blocked
comparisons. Complete the metric quotient to obtain the marked
configuration and its geodesics.

\Sec{metric}{A finite crossing and the metric it forces}{Metric rigidity}
The next argument applies to both spectra. The only array comparisons
needed in this section are rational restrictions and ordinary sums.
A tensor on four legs factors in size $r$ across a split if the
matrix whose rows and columns are the two groups of legs has rank
at most $r$. Equivalently, two local tensors joined by an $r$-wire
give that tensor.

\Topic{crossing}{The shifted crossing estimate}

We use the shifted crossing identity of \Eg, \S4, and record its
arithmetic content. For weights $t,u>0$ put $S=t^2+u^2$. For arbitrary $-S<\delta<S$ there are two
identity wires of binary log dimensions asymptotic to $nt,nu$
which have an ordinary sum decomposition into two tensors, one factoring
across each of the two transverse pairings. Their binary log
factorization sizes are at most
\[
             n\sqrt{S+\delta}+o(n),\qquad
             n\sqrt{S-\delta}+o(n)
             \quad (-S<\delta<S).
\]
Here the index $n$ may run through a sequence tending to infinity.
Rational $t,u,\delta$ suffice for all strict tests by continuity.

\entry{Exact form}
A state is an increasing list $I$ of distinct nonnegative
integers with energy $h(I)=\sum_{i\in I}(i+1/2)$.
Write $D(H)$ for the number of states of energy at most
$H$, zero at negative $H$. For positive integral $E,H$
and any integer shift $s$, the tensor
\[
                      I_{D(H)-1}\otimes I_{D(E)}
\]
is an ordinary sum of two tensors factoring across the two
transverse pairings in respective dimensions at most
$\poly(H+1)D(E+H+s)$ and $\poly(H+1)D(E+H-s)$, where
$\poly$ denotes a fixed polynomial. The assertion is
about finite integer matrices. We explain the coefficient
interpretation to avoid any completeness hypothesis for
an operator algebra.

On the exterior basis let $c_i,a_i$ be signed insertion
on the left and deletion. They satisfy
$a_i c_j+c_j a_i=\mathbf1_{i=j}I$, and like kinds
anticommute. Use the notation
\[
    \psi(z)=\sum_{i\ge0}(c_i z^i+a_i z^{-i-1}),\qquad
    Y_I(z)={:}\prod_{i\in I}\partial_z^{(i)}\psi(z){:},
    \qquad
    \partial_z^{(j)}z^b=\binom bj z^{b-j}.
\]
Normal ordering inside the colons puts insertions first
using signs alone. A surviving term at exponent $b$ shifts
energy by $b+h(I)$. Take nonempty $I,J$ of the same cardinality
$m$ with $h(I),h(J)\le H$ and put $L=h(I)+h(J)-1$. We claim
the following coefficient identity
\[
 \begin{split}
 [z^{-s-1}w^s]\,(z-w)^L\{Y_I(z)Y_J(w)-(-1)^{m^2}Y_J(w)Y_I(z)\}
 \\ =
 (-1)^{\binom m2+\sum_{i\in I}i}
                \det\left[\binom{i+j}i\right]_{i\in I,j\in J}\Id .
 \end{split}
\]
The right-hand side gives the same matrix
coefficient for every integer $s$. Generalized binomial
coefficients at negative integers are integral by
$\binom{-b}j=(-1)^j\binom{b+j-1}j$ for $b>0$.

To check the claim fix the modes first.
Commute deletions past insertions between the two blocks.
Each step gives a signed swap or a contraction, so induction
gives partial matchings. The contraction for $i,j$ is the
expansion in $w/z$ of
\[
 \partial_z^{(i)}\partial_w^{(j)}(z-w)^{-1}
                  =(-1)^i\binom{i+j}i(z-w)^{-i-j-1}.
\]
This follows from the geometric series and binomial expansion.
The matching sign brings the ordered pairs to the front,
preserving the order of unmatched fields. Reversing the
blocks contributes $(-1)^{m^2}$ and reverses the order
in each contracted pair. The latter sign cancels the
sign change of its rational kernel. Thus after the indicated
block sign the same kernels occur, now expanded in $z/w$.
An incomplete matching omits at least one unit of pole
order. Multiplication by $(z-w)^L$ makes both expressions
identical for that matching. The full matchings have order
$L+1$. The difference of the expansions of $(z-w)^{-1}$
has coefficient one at every requested pair of exponents.
Interleaving the two lists takes $\binom m2$ swaps, then
the permutations of partners give the determinant in
the formula.

To interpret this calculation first truncate modes. Between
fixed input $\beta$ and output $\alpha$ of energy at most
$E$ the two intermediate energies at any multiplier term
are at most $E+H+|s|$. The normal word of unmatched fields
uses deletion modes from $\beta$ and creation modes from
$\alpha$. Its exponents have magnitude at most $4E+4H+2$,
using their sums of indices and derivative orders. For the
forward contraction expansion all surviving creations in
the second block have nonnegative $w$-power. Consequently
each contracted mode is bounded by the remaining $w$-power
plus its derivative index. Use $z$ for the reverse expansion.
For example a common cutoff $20(E+H+|s|+1)$ suffices for
these tests, including the multiplier. Binomial multiplication
of the scalar kernels uses only the corresponding finite
coefficient ranges. Hence the preceding calculation needs
only induction on finite matchings and polynomial arithmetic.

For multiplier term $z^{L-a}w^a$ the intermediate states
have energies at most $E+h(J)+s-a$ and $E-s-h(J)+a$ in
the two orders. Their bases give the claimed transverse
factorizations before inversion, since $0\le a\le L$.

Sum the factorizations over $m,h(I),h(J)$ and $a$, extending
each by zero outside its block. There are polynomially many
choices in $H$. The matrix on $I,J$ just obtained is invertible
over $\Z$. Indeed put $P_{ij}=\binom ij$ on the finite mode
range. By Vandermonde's identity
$(PP^{\rm t})_{ij}=\binom{i+j}i$. In the product of the
two matrices of minors of order $m$, nonzero contributions
have intermediate mode lists componentwise bounded by the
row lists. This follows by the permutation expansion and
triangularity. Restricting to the energy downset therefore
retains every term of Cauchy--Binet. The two triangular
matrices of minors have diagonal ones and the row signs
are units. Undo this invertible map on one leg. This
proves the crossing identity over the rationals.

For clarity, in a forward product a single term of the multiplier
has entry
\[
  \sum_\nu
   \big([z^{-s-1-L+a}]Y_I\big)_{\alpha\nu}
   \big([w^{s-a}]Y_J\big)_{\nu\beta}.
\]
It factors across $(I,\alpha)\mid(J,\beta)$. The reverse product
uses $(J,\alpha)\mid(I,\beta)$. This confirms the simultaneous
bounds on the two ranks. All state sums can be made in increasing
order of their integer codes.

\entry{Finite counting}
We give the constant in the growth rate by finite sums.
Let $f(x)=\log(1+e^{-x})$, $b(x)=(1+e^x)^{-1}$ and
\[
 A_d=d^{-1}\sum_{i=0}^{d^2-1}f(i/d).
\]
Since $f$ decreases, refining the mesh by an integer factor
changes the sum up to the old endpoint by at most $f(0)/d$.
The remaining tail is at most $2e^{-d}$ by geometric summation.
Compare two meshes with their common refinement. Thus $A_d$ has
a limit $A\ge f(1)>0$ with an arithmetic modulus.

Take $d$ comparable to $\sqrt H$, $\lambda=1/d$, $m=2H+1$ and
$x_i=\lambda(i+1/2)$. Include the modes $0\le i<m$ independently
with probabilities $b(x_i)$. A state of energy $h$ has probability
$e^{-\lambda h}/Z$, where $\log Z=\sum_{i<m} f(x_i)$.
These modes suffice to count $D(H)$. By the same mesh and tail
bounds $\lambda\log Z\to A$. Also
\[
 b(x_{i+1})\le (f(x_i)-f(x_{i+1}))/\lambda\le b(x_i)
\]
by convexity. Multiply the differences by $i+1$ and telescope.
Since $\lambda^2\sum_i b(x_i)=O(\lambda)$, this gives
\[
 \big|\lambda^2\mathbb E h-\lambda\log Z\big|
           \le O(\lambda)+\lambda m f(x_m)=o(1).
\]
Moreover $\operatorname{Var} h\le\sum_{i<m}(i+1)^2e^{-\lambda i}
\le2(1-e^{-\lambda})^{-3}=O(\lambda^{-3})$.
For the upper bound $D(H)\le Ze^{\lambda H}$ take
$d\sim\sqrt{H/A}$. For the lower bound use
$d\sim\sqrt{(1-\eta)H/A}$, $0<\eta<1/2$. The interval
$[(1-2\eta)H,H]$ has probability tending to one by the variance
estimate. Each state in it has probability at most
$e^{-\lambda(1-2\eta)H}/Z$. Letting $\eta\downarrow0$ gives
$\log_2 D(H)\sim c\sqrt H$, where $c=2\sqrt A/\log 2$.
Taking $(H,E,s)$ within one of $j(t^2,u^2,\delta)$ and
$n=c\sqrt j$ proves the asserted rates. Integer rounding of $n$
changes nothing.

\Topic{rigidity}{A normed patch is Euclidean}

Suppose every finite subset of some open patch of a normed plane
occurs as a wire configuration at some positive scale. The property
extends to arbitrary finite configurations by shrinking and translating.
At smooth unit directions $x,y$ write $f,g$ for the norm derivatives.
We claim that for $t,u>0$,
\[
                 \|tf+ug\|_*^2+\|tf-ug\|_*^2\le2(t^2+u^2).
\]
Otherwise put $S=t^2+u^2$ and $A_\pm=\|tf\pm ug\|_*$. Since each square is
at most $2S$, choose $-S<\delta<S$ with both
$A_\pm>\sqrt{S\pm\delta}$. Choose maximizing unit directions
$z_\pm$. Place the wires on $(x,-x)$ and $(y,-y)$. For the
two transverse factorizations place centers at $\pm h z_+$ and
$\pm h z_-$ respectively. The two terminal pairs served by a center
and its opposite correspond to the appropriate pairing. Send terminal
labels to the centers and join them by one wire of the factorization
size. Local contractions there give the summand. In units of
$2n\log 2$ times the common scale, the two costs are bounded by
\[
 t\|x-hz_\pm\|+u\|\pm y-hz_\pm\|+h\sqrt{S\pm\delta}+o_n(1)
 =t+u-h(A_\pm-\sqrt{S\pm\delta})+o(h)+o_n(1).
\]
Fix a small $h>0$ first. The simultaneous set of sites here is fixed after
$h$ is chosen, so one configuration works for every $n$.
The ordinary sum costs at most the maximum
plus one fixed direct sum overhead, negligible in these units.
This contradicts the limiting cost $t+u$ of the wires.

\entry{An elementary density argument}
On a bounded slope chart $v=(1,s)$ the norm is a Lipschitz convex
function of $s$. In every subinterval one can find a closed rational
subinterval with a little room on both sides on which the range of
one-sided derivatives is less than $2^{-j}$. Indeed the ordered
slope ranges on disjoint intervals have bounded total length. One
can witness the strict bound by two exterior secant slopes.
Iterating the search with lengths tending to zero produces a smooth
direction, by homogeneity. Interchanging coordinates and changing
signs covers the circle.

The derivatives have support supremum one on each unit vector by
density and the dual norm bound. Hence their closed convex hull is
the dual ball, by finite-dimensional separation (or nearest point
projection onto a finite approximating polygon). For a coded dense
choice of smooth directions, membership in this closure is arithmetic.
Joint convexity now gives the displayed inequality throughout the
dual ball. Apply it to arbitrary scaled vectors and then to their
sum and difference. Equality is the parallelogram identity, giving
a quadratic norm by polarization and continuity. This proves the
norm rigidity used in \Eg\ with just real arithmetic and compactness
in fixed dimension.

\Topic{cn}{Sectors and a squared distance inequality}

Write $[x,y]_s$ for geodesic interpolation. Suppose two rays
$a,b$ start at $o$ and have $d(a(r),b(r))=cr$.
On a quadrant set
\[
       F(u,v)=[a(u+v),b(u+v)]_{v/(u+v)},\qquad F(0,0)=o.
\]
By joint convexity, an affine interpolation of two images has
distances at most $cv,cu$ to the respective boundary points at the
interpolated parameter $u+v$. They sum to their mutual distance,
so uniqueness proves that $F$ preserves affine interpolation.
The speed in each direction is independent of the interior base
point. Indeed write $q=(1-s)p+sz$ with $s<1$ and $z$ interior.
Compare $q,q+hw$ using $p,p+hw/(1-s)$ and $z$ by joint convexity.
This bounds the speed at $q$ by the speed at $p$. Interchange them.
Speeds therefore give a seminorm by small triangles, and continuity
extends its distance formula to the boundary. If the seminorm
has a kernel it is already Euclidean of rank at most one. Otherwise
the preceding argument makes it Euclidean of rank two. To see the
required continuity directly, the ray speeds bound the cost of
radial changes. At fixed radius $r$ the length of the interpolating
segment is $cr$. These bounds give a Lipschitz estimate in the
coordinates, including at the origin.

\entry{The three marked rays}
For a pair of segments issuing from $m$, the ratio of their
equal-parameter distance to the parameter is nondecreasing. Rescale
distances by $j$ and parameters by $1/j$ and use the countable
marked limit. The limit consists of rays with precisely linear
separation. Apply this simultaneously to the segments from
$m=[x,y]_{1/2}$ to $x,y,z$ with speeds $A,A,B$. The first two
rays are opposite. For positive $A,B$ let $u,v$ be their two
angle cosines with the third ray in the respective Euclidean sectors.
The triangle inequality through its point at time one gives
\[
 2TA\le\sqrt{T^2 A^2+B^2-2TABu}+\sqrt{T^2 A^2+B^2-2TABv}.
\]
Subtract $2TA$ and take $T\to\infty$ to obtain $u+v\le0$.
The two original distances to $z$ are at least the limiting ones
by monotonicity. Thus $d(x,z)^2+d(y,z)^2\ge 2(A^2+B^2)$.
This also holds for zero speeds. Dyadic interpolation gives
\begin{equation}
 d(z,[x,y]_t)^2\le (1-t)d(z,x)^2+t d(z,y)^2-t(1-t)d(x,y)^2.
 \label{eq:cn}
\end{equation}
This is the $\mathrm{CAT}(0)$ estimate we use. The argument follows
\Eg, \S4. Its two limits involve a countable construction of rays
and a scalar limit. In particular no tangent object with a point
for every sequence has been used.

\Topic{tree}{When the tree test is sufficient}
A tree metric here allows several labels at one vertex. Segments
of a tree can be subdivided and have arbitrary nonnegative lengths.
A triangle is a tripod if its three sides are unions of the
corresponding pairs of arms from a common point.

\begin{proposition}\label{tripod}
If some finite wire configuration fails to be a tree metric, the
same class of spectral spaces admits the Euclidean plane.
\end{proposition}
\begin{proof}
Complete the midpoint extension. For a finite
list the failure of a triangle to be a tripod can be tested using
the point on one side at the uniquely prescribed arm length. Only
distances and interpolation of named points occur. If every triangle is a tripod,
the finite union of the segments from one base point to the marked
points is a finite tree. To add one segment, its intersection
with the old segments is a union of initial subsegments, hence
the longest of these. Distances are path lengths by the tripod
property. This is finite induction, since the intersection lengths
are given by the three distances. Take a nontripod with side
$\gamma$ parametrized by length and opposite vertex $z$.
Then $f(t)=d(z,\gamma(t))$ is positive, convex and $1$-Lipschitz.
It is not $a+|t-t_0|$ with $t_0$ on the side. Such an equality
at the endpoints and $t_0$ would give a tripod by uniqueness.

At some interior $t$ one has $-1<f'_+(t)<1$. Otherwise the
nondecreasing right derivative has only the values $-1,1$.
Taking the threshold between them and bounding secant slopes
gives the excluded form, including monotone endpoint cases.
Equivalently one can take the threshold on the rational parameters.
Consider the unit-speed germs $\gamma(t+r)$ and $\sigma(r)$,
the latter towards $z$. Their distance divided by $r$ has a limit
$c\in[0,2]$ at zero. If $c=0$ then
$f(t+r)=f(t)-r+o(r)$, impossible. If $c=2$ then the distance is
$2r$ for every sufficiently small $r$. For fixed such $r$, distance
from $\gamma(t+r)$ along $\sigma$ has slope one from $0$ to $r$,
hence all the way to $z$ by convexity. This too is impossible.

Thus $0<c<2$. The marked limit contains a nondegenerate Euclidean
sector by the preceding calculation. Its interior contains discs
of arbitrarily large radii. Mark rational plane points inside
successive concentric-coordinate discs, using a moving center.
A diagonal limit gives the rational plane and completion gives
the entire plane.
\end{proof}

\Sec{plane}{A single crossing and the spectral plane}{One crossing}

\Topic{fourpair}{The four parties}
Write $I_{ij}=I_2(i,j)$. On four parties consider the matchings
\[
 X=I_{13}I_{24},\qquad Y=I_{12}I_{34},\qquad Z=I_{14}I_{23}.
\]

\begin{proposition}\label{fourth}
For each integer $b\ge4$ a blocked spectral plane exists if and only if
\[
                    X^b\not\preceq Y^b\oplus Z^b .
\]
\end{proposition}
\begin{proof}
A failure of comparison gives, by Lemma~\ref{weak}, a spectral
point with $\phi(X)^b>\phi(Y)^b+\phi(Z)^b$. Thus the diagonal
distance sum exceeds both opposite-side sums. In a tree, cuts
isolating one mark contribute equally to all three sums. Every
two-against-two cut induces the same split by compatibility, so
the two largest sums are equal. Apply Proposition~\ref{tripod}.

Conversely, take a unit square in cyclic order in the plane.
Its width $w$ is at most three by the spanning tree bound in \Sref{scales}. In units of
$\log 2$, the diagonal value $2\sqrt2\,b$ exceeds the direct
sum value $2b+w$ for $b\ge4$. Monotonicity rules out comparison.
\end{proof}

\Topic{requests}{A finite arithmetic test}
For $l\ge0$ put $[l]=\{0,\ldots,2^l-1\}$. The entries of $X^k$
are $E(x)={\bf1}_{x_1=x_3}{\bf1}_{x_2=x_4}$ on $[k]^4$.
An elementary summand of width $k$ has two integers $u,v\ge0$
with $u+v\le k$, an integer $e$, and four tables
$t_i:[k]\times[u]\times[v]\to\Z$. Its value is
\begin{equation}\label{squareterm}
 2^e\!\!\sum_{i,j\in[u],\ \alpha,\beta\in[v]}
 t_1(x_1,i,\beta)t_2(x_2,i,\alpha)
 t_3(x_3,j,\alpha)t_4(x_4,j,\beta).
\end{equation}
This is precisely a local image of $Y^uZ^v$ times $2^e$.
The parameters may vary between summands.

For integers $A,D,k\ge1$ let $F(A,D,k)$ assert that there is a
sum $S$ of at most $2^{\lfloor k/D\rfloor}$ such summands with
\[
 t_i\in\{-1,0,1\}\ \text{entrywise},\qquad -(A+4)k\le e<Ak,
\]
such that
\begin{equation}\label{crossclose}
 \forall x\in[k]^4\ \exists z\in\Z\qquad
              |E(x)-S(x)-2^{Ak}z|\le 2^{-Ak}.
\end{equation}
This is a bounded test with exponentiation. After multiplication by
$2^{(A+4)k}$ use division with remainder to find the distance to
the nearest multiple of $2^{(2A+4)k}$.

Write $G(A,D,C,k)$ for the variant in \Di, \src{PatchCrossing},
with the same count and accuracy but integral tables of entries
bounded in modulus by $2^{Ck}$ and $|e|\le Ck$.

\begin{lemma}[Normalization]\label{normalcrop}
For $A'\ge A$ and $D'\ge D$, $F(A',D',k)$ implies $F(A,D,k)$.
For fixed $C,D$ and all sufficiently large $k$,
$G(A+1,2D,C,k)$ also implies $F(A,D,k)$.
\end{lemma}
\begin{proof}
For ternary tables at the desired count, lowering the precision
by at least one allows arbitrary initial exponents. Absorb terms
with $e\ge Ak$ into the multiple in \eqref{crossclose}. Drop
terms with $e<-(A+4)k$. At most $2^k$ summands of at most
$2^{2k}$ products cost at most $2^{-(A+1)k}$ in total, as does
the initial error. This proves the first implication when $A'>A$.
At equal precision only the count changes.

For $G$, expand each table into signed binary digit tables,
adding the four digit positions to $e$. Multilinearity gives at most
\[
 (Ck+1)^4\,2^{\lfloor k/(2D)\rfloor}\le 2^{\lfloor k/D\rfloor}
\]
ternary summands eventually, so the same truncation applies.
For an explicit threshold take $k\ge 2D(64+4CD)$ and put
$m=\lfloor k/(2D)\rfloor$. Then $k\le4Dm$ and
$Ck+1\le(4CD+1)m\le m^2$. For $m\ge64$, induction gives
$m^8\le2^m$. Indeed $64^8=2^{48}$ and
$(1+1/m)^8\le(17/16)^8<2$. Now
$(Ck+1)^4\,2^m\le 2^{2m}\le 2^{\lfloor k/D\rfloor}$.
The induction works in $\PA$ with $C,D$ as parameters, including
nonstandard ones.
\end{proof}

\begin{theorem}[A finite obstruction at each scale]\label{obstruction}
There are standard positive integers $A_*,D_*,T_0,j_1,j_2$ with the
following property. Set $t_1=100$, $t_2=10000$ and
\begin{equation}\label{testwidths}
       k_{i,r}(T)=2^{\,1+12r+(t_i+1)T-j_i}.
\end{equation}
The exponents are positive for $T\ge T_0$, and, with the constants
represented by numerals,
\[
 \PA\vdash
 \forall T\ge T_0\quad
 \exists i\in\{1,2\}\ \exists r<T\qquad \neg F(A_*,D_*,k_{i,r}(T)).
\]
\end{theorem}

Appendices~\ref{replay}--\ref{diagproof} adapt the diagonal
argument of \Di. The $2T$ tests permit completely independent
answers. No algorithm for finding them is assumed.
The predicate \src{CrossingRule} of \Di{} ranges over ordinary
natural numbers. Its negation by itself gives neither a
$\PA$ derivation nor the two prescribed lists of widths.
The argument in the appendices is intended to establish both
features uniformly, including when $T$ is nonstandard.

\begin{corollary}[Arithmetic crossing obstruction]\label{arithnc}
In the notation above,
\[
    \PA\vdash \exists A,D\ge1\ \forall C,b\ge0\
              \exists k\ge\max(1,b)\quad\neg G(A,D,C,k).
\]
\end{corollary}
\begin{proof}
Use $A=A_*+1,D=2D_*$. If $G$ held beyond a threshold,
Lemma~\ref{normalcrop} would give $F(A_*,D_*,k)$ there eventually.
Both initial widths in \eqref{testwidths} eventually exceed any
such threshold, contradicting Theorem~\ref{obstruction}.
\end{proof}

\Topic{templates}{Exact blocks at the test widths}
\begin{proposition}\label{exists-plane}
There exists a blocked spectral plane in $(\MM,\Def(\MM))$.
\end{proposition}
\begin{proof}
Put $A=A_*,D=D_*$ and take the least power of two $b\ge4D$.
By Proposition~\ref{fourth} it suffices to refute
$X^b\preceq Y^b\oplus Z^b$. Assume this comparison and use
singleton seeds, rate one and accuracy $c=b(A+1)$ in
\Sref{preorder}. Every sufficiently large test width
\eqref{testwidths} is a power of two divisible by $b$.
Write it as $k=bn$.

Each of at most $2^n$ terms splits into $2^n$ words by the
direct sum tags. Restricting the maps to each word's columns
gives integral maps on $Y^uZ^v$ with $u+v=k$. The count is at
most $2^{2n}\le2^{\lfloor k/(2D)\rfloor}$ and $cn=(A+1)k$.
Each map entry is a product of at most $n$ entries from a fixed
finite library. Write the scalar as $m2^{-C_0n}$,
$|m|\le2^{2C_0n}$, and absorb $m$ into the first table.
This gives $G(A+1,2D,C,k)$ with one $C$ in $\MM$ independent
of the width. Lemma~\ref{normalcrop} gives $F(A,D,k)$ for
all these widths once $T$ is sufficiently large in $\MM$,
contradicting Theorem~\ref{obstruction}.
\end{proof}
\Sec{width}{The minimal plane and the width we need}{Width and minimality}

\begin{proposition}\label{width-law}
There is a pointwise minimal blocked plane value $\HH$. It is
translation invariant and positively homogeneous in the positions.
Write $w(S)=\HH(D_S(2))/\log2$ for its width on a nonempty
finite set. For a triangle its width is half its perimeter.
\end{proposition}
\begin{proof}
Present the blocked planes on rational tuples by the finite
spectral rules and Euclidean distances. This presentation is
nonempty by Proposition~\ref{exists-plane}. The diameter and
spanning tree bounds, and transport of individual legs, give the
coordinate bounds and continuous extension. Choose a pointwise
minimal member by the single weighted objective of \Sref{choices}.
A tensor value along a common translation line is convex and
bounded above by transport to one of the sites. It is constant.
For rational $0<t<1$, rescaling to
$t^{-1}\HH(T;tx)$ again gives a blocked plane. By convexity from
the coincident placement it is dominated by $\HH$. Minimality
forces equality on all rational tests. Use inverses and continuity
for the other scale factors and positions.

\entry{One shared edge}
We will use the following elementary rule. Give each local map
entry an integer degree. If every contributing product has
nonnegative total degree, keeping just degree zero cannot increase
the value of the input tensor. Multiply the entries by the
corresponding powers of a nonzero rational parameter. On the $n$th
tensor power, interpolation at $O(n)$ parameters extracts the
constant coefficient since the resulting polynomial has degree
$O(n)$. Divide the logarithmic sum bound by $n$ and let $n$ grow.

Suppose $T$ displays the same label $h$ of size $q$ at $a,b$.
Let $T'$ also display it at $z$. We claim
\[
           \HH(T')+|ab|\log q
              \le\HH(T)+w(\{a,b,z\})\log q .
\]
Append indices $i,j,g$ at $a,b,z$ respectively, all indices
starting at zero and below $q$. Impose $h+i=j+g$ by adjoining
a common diagonal of size $4q$ at the three sites. Indeed extract
degree $2(q-1)$ from local monomials of degrees $h+i,q-1-j,q-1-g$
by interpolation. The common diagonal selects the evaluation
point, with the interpolation coefficient at one site.
Now retain just $g=h$ by the degree rule, since on this support
\[
             (g-h)^2=(-h^2-2hi)+2hj+g^2 .
\]
The three terms are local. What remains is $T'I_q(a,b)$ since
$i=j$ and each such pair occurs once. Apply this to $T^m$ with alphabet $q^m$ and divide by $m$
to remove the constant overhead of the factor four.

\entry{A strip of triangles}
Write $P=\{0,u,v\}$. Start with a common bit on $0,u$ and attach
$v$ along this edge, then $u+v$ along $u,v$. These are translates
of $P$ and $-P$. Repeat from the new edge $v,u+v$. After $m$
steps the shared bit reaches $mv$. The preceding inequality gives
\[
   m|v|\le |u|+m\big(w(P)+w(-P)-|u|-|u-v|\big).
\]
Thus $w(P)+w(-P)$ is at least the perimeter. For the reverse
estimate put three wires around $P$, with labels $0\le i,j<q$
and $0\le k<2q$. Retain $k=i+j$ by the degree rule, since
$(i+j-k)^2$ is a sum of functions of the three incident pairs.
Each pair then determines $(i,j)$, giving a diagonal of size $q^2$.
Divide by $\log q$ and let $q$ grow. This gives
$2w(P)\le |u|+|v|+|u-v|$ and likewise for $-P$, forcing equality.
\end{proof}
\clearpage
\Sec{edges}{Height control on a square}{Power heights}
\Topic{height-thm}{The power height estimate}
Fix the minimal blocked plane $\HH$ of Proposition~\ref{width-law}.
Use the Euclidean entry norm $F_\infty$ and the maximum
$p$-adic entry norm $F_p$, normalized by $|p|_p=p^{-1}$.
These norms multiply on products. Set $\log 0=-\infty$.
\begin{theorem}[Power height estimate]\label{height}
Let $T_0\ne0$ be a rational placed tensor. Let $\Sigma$ be a finite
set of places containing $\infty,2$ and the denominator primes of
$T_0$. For $\delta>0$ and $\sum_{v\in\Sigma}a_v<0$, there is a threshold beyond which no simultaneous
rational decompositions of the following kind exist
\[
 T_0^m=E_v+Z_v,\qquad
 \HH(Z_v)\le m(\HH(T_0)-\delta),\qquad \log F_v(E_v)\le ma_v .\tag{H}
\]
The components are rational, in the same placed format as the power.
\end{theorem}
We adapt \Ad, Lemmas A.6--A.8 and Corollary A.9. Minimality controls the cost
of small translates on a grid. In \Sref{heightproof} this
forces a blocked comparison of two boundary tensors with values
in the wrong order.

\entry{One fixed tensor}
Suppose witnesses exist at arbitrarily large $m$.
If $\HH(T_0)=0$ all $Z_v$ vanish, and the product formula on
a nonzero entry gives a contradiction since it is integral outside
$\Sigma$. Assume positive value. Perturb the sites to rational
positions. Moving every leg by at most $\epsilon$ changes
either value by at most $m\epsilon$ times the sum of the
original log leg dimensions. Thus we can retain a positive gap
by reducing $\delta$. Translate and dilate to an integral pattern
$S$ containing the origin, scaling the gap by the dilation.
The norms are unchanged.
Let $W_*=1+4l$ for a spanning tree length $l$ on $S$.
Set $2\eta=-\sum a_v/|\Sigma|$. Scale the entire identity by a
rational number $u$ supported at the finite primes in $\Sigma$.
Choose its integer powers of these primes by rounding the desired
finite log absolute values $-m(a_p+2\eta)$ in units of $\log p$.
The product formula gives the same estimate at infinity up to
$O(1)$. Thus the scaled $E_v$ have log norm at most $-\eta m$,
and the scaled $Z_v$ at most $O(m)$ by subtraction. Nonzero scalar multiplication
preserves the spectral value.

Choose a small rational $0<\alpha<1$ so that a fraction
$\alpha$ of terms with this $O(m)$ norm bound still leaves
a negative linear exponent among the scaled $E_v$. Then fix one sufficiently large
$m$, and write $T=uT_0^m$, retaining $E_v,Z_v$ for the scaled
summands. The triangle inequality for norms and the ordinary sum
bound $\HH(E_v)\le\HH(T)+w(S)\log2$ give
\begin{align*}
 (1-t)\log F_v(E_v)+t\log F_v(Z_v)&\le-100
                                   &&(0\le t\le\alpha),\\
 (1-t)\HH(E_v)+t\HH(Z_v)&\le \HH(T)-100W_*
                                   &&(\alpha\le t\le1).
\end{align*}
Only terms of positive weight are used. If a positive-weight factor
is zero the corresponding product can be omitted. Hereafter $T$
and all these data stay fixed.

\Topic{short}{Short steps in a nearly isometric image}

On the lattice $\Lambda=J^{-1}\Z^2$ in an open square let $g=g_J$
map into complete geodesic spectral spaces with Lipschitz bound
$1+o(1)$. Write $p_J$ for their values. Assume that on each
closed interior square the values on placements of each fixed
rational array converge uniformly to $\HH$ at the same placements,
in particular for distances. It suffices to check this at lattice
approximations to fixed dyadic positions by transport and finite
nets. Take $x$ uniformly on the lattice in one such square $Q$
of positive side length. All offsets $w$ below are integral.

\entry{Telescoping}
Fix an offset $w$ and take $M=\lfloor\beta J\rfloor$ with
$\beta>0$ small enough to stay interior for all translates below.
Use the same $M$ for the given finite list of offsets. For $0\le j<M/2$
set $k=M-j$, $y=g(x+kw/J)$ and
\[
 \begin{split}
 K&=(1+o(1))|w|,\quad F=Jd(g(x),y),\\
 D&=J\big(d(g(x),y)-d(g(x+w/J),y)\big)\le K .
 \end{split}
\]
Take $K$ from the Lipschitz bound. Uniformly $F/k=|w|+o(1)$.
Averaged over $x,j$, $K-D$ tends to zero. To see it, change
variables to $a=x-jw/J$ and sum on a slightly larger fixed
lattice box containing all these starting points and with all
length-$M$ paths still interior. Enlarge the $j$ range to
$0,\ldots,M-1$, using nonnegativity. On each path the endpoint
$g(a+Mw/J)$ is fixed and the sum telescopes to
\[
                  MK-Jd(g(a),g(a+Mw/J))=o(M).
\]
The larger box has only a bounded factor more points. This
uses convergence at displacements of order one, with no rate
required at individual edges.

\entry{Interpolation}
With $p=[g(x),y]_{1/k}$, \eqref{eq:cn} gives
\[
 J^2d(g(x+w/J),p)^2
 \le (1-1/k)K^2+(F-D)^2/k-(1-1/k)F^2/k
 \le (K-F/k)^2+2(F/k)(K-D).
\]
The last step uses $|D|\le K$. Thus the scaled displacement tends
to zero in mean by Cauchy--Schwarz. Also the scaled step length
converges to $|w|$ in mean since it lies between $D$ and $K$.
For pairs of offsets apply the same proof to their difference with
shifted starting points in a slightly larger square.

For a fixed tensor $L$ on the offsets $w_i$ take the same $j$ for
all legs. The interpolated configuration starts at a single site.
By joint convexity, its value times $J$ is at most
\[
                (J/k)\,p_J(L;g(x+kw_i/J))=\HH(L;w_i)+o(1).
\]
Here $k/J$ is bounded below. By transport, the positive excess
of $Jp_J(L;g(x+w_i/J))$ over $\HH(L;w_i)$ tends to zero in
mean over $x$, since the actual excess is independent of $j$.

\entry{A finite test for the lower bound}
Fix nonzero $T$ at integer offsets and rational $\eta>0$. We claim that
some finite offset set $I$ containing these offsets and $0$,
some finite list $\mathcal L$ of nonzero tensor tests on $I$ and
some rational $\tau>0$ force $p(T)\ge\HH(T)-\eta$ for every
blocked configuration $p$ on $I$ satisfying
\[
  \bigl|d_p(a,b)-|a-b|\bigr|\le\tau\quad(a,b\in I),\qquad
  p(L)\le\HH(L)+\tau\quad(L\in\mathcal L).
\]
Otherwise impose these conditions on all integer offsets at
every positive rational tolerance, together with
$p(T)\le\HH(T)-\eta$. Include all midpoint expressions with
their distance equations. Bound the distance of each $a$ from
$0$ by $|a|+1$ and bound midpoint distances recursively by
the triangle inequality. Every finite selection is feasible
by taking the minimum of one and all its tolerances and adjoining
midpoints by \Sref{extend}, preserving old values. Compactness
as in \Sref{completion} gives the exact Euclidean lattice with
all values dominated by $\HH$ and the fixed deficit.

To get the whole rational plane send $a/l$ to $z_a=[0,a]_{1/l}$
for integer $a$ and positive integer $l$. This is consistent as
the denominator changes, by uniqueness on each ray. At a common
denominator, convexity gives $d(z_a,z_b)\le |a-b|/l$. Both bounds
for $a,-a$ must be equalities, since $0$ is the midpoint of
$z_a,z_{-a}$ and
\eqref{eq:cn} gives
\[
  2(|a|^2+|b|^2)/l^2
   \le d(z_a,z_b)^2+d(z_{-a},z_b)^2
   \le (|a-b|^2+|a+b|^2)/l^2 .
\]
The outside terms agree. Joint convexity from the origin bounds
each value by $1/l$ times its integer value. Homogeneity of
$\HH$ preserves domination, contradicting minimality at $T$.

Now apply this test to $p_x$ at $g(x+a/J)$ scaled by $J$.
Let $D_x$ sum the absolute distance errors and positive tensor
excesses in the test. On failure $D_x>\tau$, so in all cases
\[
  (\HH(T)-p_x(T))_+\le\eta+\HH(T)D_x/\tau .
\]
The mean of $D_x$ tends to zero by the preceding estimates.
For a list of internal length $m$ take the maximum of the
thresholds for error $\epsilon/(m+1)$ using the given names.
Letting $\eta$ decrease proves convergence in mean from below.

\Topic{barycenter}{Finite barycenters}
For finitely many points with nonnegative weights summing to one
let $V(z)=\sum p_i d(z,z_i)^2$. Take its infimum on the dense
list. By \eqref{eq:cn} a minimizing sequence is Cauchy with a
specified modulus when the objective errors are specified.
Indeed, for two objective errors at most $\delta$ the squared
distance is at most $4\delta$ by applying the midpoint inequality
and the definition of the infimum. Its
limit $b$ satisfies $d(b,z)^2\le V(z)-V(b)$ by interpolation
toward $z$ and letting the fraction tend to zero.
For Jensen's inequality take $n$ independent samples and form
successive geodesic averages with fractions $1/j$. If $A_j$ is
the expected squared distance to $b$, conditioning on the previous
average and using both inequalities gives
\[
              A_j\le (1-1/j)^2A_{j-1}+V(b)/j^2\le V(b)/j .
\]
A Lipschitz geodesically convex function at each average is at most
its sample average. Take finite expectations, then the limit. The
same proof works on products with sum of squared distances. Thus
distance between barycenters is at most expected distance under
any coupling, and the same Jensen bound applies to each fixed
nonzero tensor value. All samples are finite words. To name all
partial averages simultaneously, approximate samples by dense
points and fractions by dyadics to error $\eta\le1$. For initial
diameter $D$, intermediate diameters are at most $D+2$ by convexity.
Induction bounds the difference of two such computations after
$n$ steps by $2\eta+2n(D+2)\eta$. Thus a single precision suffices
even for nonstandard $n$.

\Topic{smooth}{A finite smoothing calculation}
Let $\Lambda=J^{-1}\Z^2$. On a fixed square let $a(y)$ be
reference points for the sites of $\Lambda$ in the square.
Assume their distances are Euclidean
up to a uniform additive $o(1)$ and their tensor values converge
to $\HH$ as in \Sref{short}. Nearest anchors on refining meshes
have this property by finite nets when distances converge uniformly
and values converge on fixed dyadic placements. Let $f$ map the
lattice sites into the same spectral space and suppose
\[
             J^{-2}\sum_y d(f(y),a(y))=o(1).
\]
Choose a fixed small rational radius $r>0$. Give each lattice offset
$z$ weight
\[
 \rho(z)=\frac{(r^2-|z|^2)_+}{\sum_{u\in\Lambda}(r^2-|u|^2)_+}.
\]
The sum ranges over offsets in the full lattice, independently of
the center. Only those in $[-r,r]^2$ need be listed. The denominator
is bounded below by $c_r J^2$ for some $c_r>0$, by the square
$[-r/3,r/3]^2$. At lattice centers $x$ with the $r$-disc interior
let $g(x)$ be the barycenter of $f(x+z)$ with these rational weights.

\entry{Macroscopic error}
First take $f=a$. A candidate center is $a(x)$, with objective
$\sum_z |z|^2\rho(z)+o(1)$ uniformly. For any other point, the
average of its squared distances to $a(x+z),a(x-z)$ is at least
one quarter of their squared mutual distance, hence at least
$|z|^2-o(1)$. Sum by symmetry and use the variance inequality.
Thus $d(g(x),a(x))=o(1)$. For general $f$ the additional error
is at most $O_r(J^{-2})\sum_y d(f(y),a(y))$ by the coupling
inequality. This proves macroscopic convergence by transport.

\entry{Lipschitz bound}
For a nonzero lattice displacement $h$ match the common mass of
$\rho(y-x)$ and $\rho(y-x-h)$ at each $y$. On each coset of
$\Z h$ the two sequences are $p_i=\rho(y_0+ih-x)$ and $p_{i-1}$,
padded by zeros. Squared distance is quadratic along this line,
so $p_i$ is unimodal. All surpluses $p_i-p_{i-1}>0$ precede
all deficits. Match them in order. Every residual displacement
is a positive multiple of $h$, also for nonprimitive $h$.

The mean displacement is $h$, so the mean length is exactly
$|h|$. At each location the residual mass is at most
$2r|h|/(c_rJ^2)$, by the Lipschitz bound of the numerator.
Across a matched pair $y,y'$ the cost is at most
\[
 |y-y'|+o(1)+d(f(y),a(y))+d(f(y'),a(y')) .
\]
Charge the last three terms only to residual mass. There are
$O(J^2)$ sites, so their total contribution is $o(1)|h|$,
uniformly even for the shortest shifts. The coupling inequality
gives $\lip(g)\le1+o(1)$ on the lattice. This proof uses finite
tables only, including for the couplings.

\Topic{meshes}{Two estimates for the same square}
Retain a dyadic mesh $B$ of the whole unit square as the
boundary for tensor comparison, including its interior anchors.
Add separate hidden sites on the grid of step $1/J$. A tile is
a fitting translate of $S/J$ on the grid carrying a copy of $T$.
Form $G_J$ from all tiles and the following shared labels.
Append nearest anchors to both ends of each row and column.
Divide each line into pieces of order $\sqrt J$ steps sharing
successive endpoints. Give each piece a common label of size $q$.
This scaffold has $O(J^{3/2})$ labels, of which $O(J)$ touch $B$.
There are $J^2+O(J)$ tiles.

Put $A=\log q$ and $N=2A+\HH(T)$. Normalize the log values $p$
to width $w(B)$ on the retained sites. Each extension must agree
there with all boundary values when the hidden legs are trivial.
Its full width may be larger.

\begin{lemma}[Square comparison]\label{square}
For some $A$ large, $B$ fine and an open neighborhood $U$ of
$\HH|_B$ in the ordinary boundary spectrum, the following hold
for all large $J$.
\begin{enumerate}
\item Every blocked extension of a point in $U$ has
$p(G_J)\ge(N-1)J$.
\item Each ordinary point in $U$ has an ordinary extension with
scaffold cost at most $(2A+1)J$, width at most $W_*/J$ on every
tile, and at tile origins $x$
\[
       Jp(L;x+S/J)\le\HH(L;S)+e_x,\qquad
             e_x\ge0,\quad\avg_x e_x\le1
\]
for all nonzero $L$ among the $E_v,Z_v$.
\end{enumerate}
\end{lemma}

\begin{proof}
\entry{Uniform choices}
Refine $B$ and take $U$ given by strict tests on all mesh
distances and increasingly many dyadic tensor values with
shrinking errors. If the scaffold costs at most $R$, each piece
has diameter at most $R/A$. Connect the retained sites by a tree
and each row to its anchor. For $v$ vertices the full width is
at most $v(w(B)+R/A)$. Use $R=(N-1)J$ for a lower failure and
$R=(2A+1)J$ for an upper witness.

For the upper conditions take $e_x$ to be the maximum positive
excess and project the resulting compact presentation onto the
boundary. A failure in $U$ is witnessed by a closed rational box
in $U$ missing this projection but meeting the boundary spectrum.
For a lower failure impose a positive rational gap. These are
arithmetic feasibility tests, so failures with unbounded indices
can be selected simultaneously by \Sref{definable}.

\entry{Upper estimate}
At fixed $A$ let the meshes refine and $J\to\infty$. Use the
ordinary midpoint extension of each boundary functional. On a
slightly enlarged square let $a(x)$ be the nearest anchor to the
image of $x$ by a homothety of fixed rational ratio $b<1$ about
the center. Multiply target scale by $1/b$. On this scale the
values of $a$ converge to $\HH$ by homogeneity, translation
invariance and transport. Smooth $f=a$ on the $1/J$ lattice with
radius small enough to leave the unit square interior. The upper
bound of \Sref{short} applies there. On restoring the original
scale we obtain mean upper bounds $b\HH(L)\le\HH(L)$ up to
vanishing positive excess. Take the sum of these excesses over
the fixed list of arrays to bound their maximum. There are
$J^2+O(J)$ fitting origins, so the same estimate holds on them.

Place the hidden sites at these smoothed values and keep the
anchors fixed. Transport along the tile tree gives the asserted
width. Each line costs at most $A$ times its length in the target,
at most $A(1+O(1-b)+o(1))$ including both jumps to anchors.
Choosing $b$ sufficiently close to one gives the upper estimate.
If this failed at arbitrarily fine meshes for arbitrarily large
$J$ on each, the selected sequence would contradict the estimate.
Thus each sufficiently fine mesh has a threshold in $J$.

\entry{Lower estimate}
If the lemma fails, take $A\to\infty$. At each $A$ select one
of the preceding meshes with covering radius and distance errors
$o(1/A)$ and a blocked lower failure beyond its upper threshold,
with $A/J\to0$. Let $\epsilon=o(1/A)$, $\epsilon<1$, bound the distance error
between nearest anchors relative to the original points, including
twice the covering radius. Each line costs at least $A$ times
the sum of its piece diameters, itself at least the endpoint
distance $D\ge1-\epsilon$. Thus the scaffold costs at least
$(2A-o(1))J$. Its upper bound $(N-1)J$ makes the mean excess
of the diameter sums over endpoint distances $o(1)$.

The triangle excess of a hidden point over its line endpoints
is at most that line excess plus its own piece diameter. The
latter averages $O(J^{-1/2})$ times the mean diameter sum since
a piece contains $O(\sqrt J)$ points. Let $\bar e=o(1)$ be the
larger of the row and column mean triangle excesses.

Write $y=f(u)$ for the hidden point at $u$ and $a(u)$ for its
nearest retained anchor in source coordinates. For distances
$l_1,l_2$ from $y$ to the endpoint anchors set $e=l_1+l_2-D$.
At fraction $s=l_1/(l_1+l_2)$ the point $P$ on their geodesic
satisfies, by \eqref{eq:cn},
\[
 d(y,P)^2\le l_1l_2\bigl(1-D^2/(l_1+l_2)^2\bigr)
          \le (2De+e^2)/4 .
\]
At the corresponding source point $u_s$, the anchor has endpoint
distances at most $s+\epsilon,1-s+\epsilon$. Another application
of \eqref{eq:cn} gives $d(a(u_s),P)^2\le4\epsilon$. Since $D\le2$,
we obtain $d(y,a(u_s))\le R(e)=\sqrt e+e/2+2\sqrt\epsilon$.
For the row and column points $u_h,u_v$,
$|u_h-u|\le|u_h-u_v|\le R(e_h)+R(e_v)+\epsilon$.
Going through $a(u_h)$ and using Cauchy--Schwarz gives
\[
 \avg_u d(f(u),a(u))\le
  3\sqrt{\bar e}+\tfrac32\bar e+6\sqrt\epsilon+2\epsilon=o(1).
\]

We may now smooth $f$ by \Sref{smooth}.
Choose an interior square $Q$ with $(1-|Q|)\HH(T)<1/2$, then fix
$r$ small enough that the translates by the kernel and the tile
offsets divided by $J$ stay interior for large $J$. Apply the
blocked lower bound of \Sref{short} on $Q$. By Jensen each
smoothed tile value is at most the $\rho$-average of the original
values at common translations by $z$. For fixed $z$ translation
injects the origins in $Q$ into the fitting origins of the grid.
All costs are nonnegative. Since there are $(|Q|+o(1))J^2$ grid
points in $Q$ and the short-step values were multiplied by $J$,
\[
 |Q|\HH(T)+o(1)\le J^{-1}\sum_{\text{tiles}}p(T;x+S/J).
\]
Together with the scaffold bound this contradicts the assumed
failure and proves the lemma.
\end{proof}

\Sec{heightproof}{From the square to an integral contradiction}{Two error bounds}
We continue the proof of Theorem~\ref{height}. Constants
independent of $J$ may depend on the scaled tensor and other
fixed data in \Sref{height-thm}.

\Topic{boundary}{Boundary tensors with opposite inequalities}

Fix the choices of Lemma~\ref{square}. We now construct nonzero integral
tensors $C,D,Y$ on $B$ and $m_0\ge1$ independent of $J$. These
letters are local to the height proof. Set
\[
                        R=G_J^{m_0}C^J .
\]
We need $\HH(Y)<\HH(D)$, $D^J\preceq R$, and the following strict
comparison. At a place $v$, in $R^\ell$ replace each tile factor's
$\ell$th power by the sum of the words having a prescribed count
$i$ of $Z_v$ among the $\ell$ entries of $E_v+Z_v$. The copies in each of the $m_0$ repetitions of a tile
are treated separately. Call the resulting array a chunk, of length $\ell$ and weight $\sum_{\rm tiles}(i-\alpha\ell)$.
A closure of the chunk is any rational restriction leaving
only the retained sites. Each hidden site uses a single covector.
For every product of these closures at the same place with total
length $L>0$ and nonnegative total weight, its value must be
strictly below $JLp(Y)$ at every ordinary boundary point $p$.

Inside $U$ the upper extension bounds such a product by
$JL(p(C)+m_0(N-10))$. Indeed each tile type sum costs at most
$\ell(W_*/J)\log 2$ beyond the costs of its factors. Their total
fraction of $Z_v$ is at least $\alpha$. Use the margin $100W_*$
on average, mean excess at most one, the scaffold bound, and
$J^2+O(J)$ tiles. At arbitrary $p$ the product costs at most
$JL(p(C)+m_0M)$ for a fixed $M>N$. Contract the hidden sites
first. Apart from $C$ only $O(J)$ log dimensions per $G_J$
remain on $B$, since the only retained legs of $G_J$ are
the $O(J)$ anchor labels. Use expansion in coordinates on these
legs, then allow any maps on the retained factors. This proves
the claimed bound uniformly in the chosen closure.

\entry{A direct barrier}
Write $p_0=\HH|_B$. Pick a finite list of nonzero tensors $L_i$
and $\gamma>0$ such that
$\max_i|p(L_i)-p_0(L_i)|<\gamma$ implies $p\in U$. Distance tests
are binary wire tests. Use
\[
             b(p)=K\max_i|p(L_i)-p_0(L_i)|
\]
with $K\gamma>M+N+10$. Approximate $N-2-b(p)$ and $N-5+b(p)$
within $1/4$ by
\[
                    \frac{p(D)-p(C)}{m_0},\qquad
                    \frac{p(Y)-p(C)}{m_0}.
\]
Indeed differences divided by integers give rational linear
combinations using products, and approximate constants using the
full diagonal of value $w(B)\log2$. A maximum with a common
subtrahend is approximated by taking large equal powers of all
numerators and their direct sum, with error at most $w(B)$ times
the log list length divided by the power, before any other division.
Negation exchanges the two tensors. Products give a common
subtrahend after clearing denominators. Scale to integral entries.

At $p_0$ we have $\HH(Y)<\HH(D)$. At all ordinary points the
second approximation exceeds $N-10$, and outside $U$ it exceeds $M$,
as needed for the closures. At all blocked full points with
noncollapsed $B$ normalize on $B$. Inside $U$ use the lower square
estimate, outside use $p(D)<p(C)$. For collapsed $B$ the demand
has zero cost. Weak comparison gives $D^J\preceq R$.

\Topic{simu}{Simulating prescribed lists of closures}
For fixed $v,J$ take a finite list of chunk closures in the required
output formats. Multiply their weights to integers by a common
denominator, with magnitudes at most $B_0$. An indecomposable
nonempty multiset with nonnegative total has total at most $B_0$,
since otherwise a positive entry can be removed. Order the entries
by taking an opposite sign to the running sum when possible.
All partial sums lie in $[-B_0,B_0]$, using the bound on the final
sum when only one sign remains. A repeated sum gives a zero subsum,
which must be the whole list. Thus length in entries is at most
$2B_0+1$. There are finitely many generators. Every admissible multiset
is a union of them, by induction on its length.

For each generator use Lemma~\ref{strict} for ordinary comparison to supply all
powers by a bounded multiplicity of the matching power of $Y^J$.
Group repetitions in large fixed batches, treating a bounded
remainder separately. Expanding direct copies gives at most
$C_\tau e^{\tau L}$ ordinary terms at any requested $\tau>0$.
Blocks respect whole chunks and use a finite library of integral
maps after clearing denominators. Scalars have size $e^{O(L)}$ and
denominators dividing a fixed integer to power $O(L)$.

More precisely, if a nonzero generator is supplied at each power
by $K$ copies at the matching power of $Y^J$, take a batch size
$u$ with $\log K\le \tau u$. The sub-batches left over at the
end are bounded separately for each generator. Reordering chunks
uses permutations at the retained sites. Each batch acts on the
union of its chunks, so a partition subordinate to the chunks
remains subordinate to the new blocks. Zero generators need
no terms.

\Topic{tracelemma}{Rounding with a split real algebra}

Write $R^n=F^{(v)}+C^{(v)}$ for the sums of words of negative
and nonnegative total weight at $v$. The division depends only
on the total number of $Z_v$ occurrences, independently of any
subdivision into chunks. The first margin for $T$ gives
\[
                          F_v(F^{(v)})\le e^{-10J^2n}
\]
for large $J$. There are $(1+o(1))m_0J^2n$ tiles, the log cost per
tile for summing is at most $\log 2$, the log norm from the scaffold
is $O(J^{3/2})n$, and that from the retained factor is $O(J)n$.
All hidden points will be contracted. The aim is to preserve the
bound under maps whose archimedean sizes are not known in advance.

\begin{lemma}\label{rounding}
Given $B',\delta>0$, there is a finite free commutative $\Z$-algebra
$P$ with distinct real evaluations $\sigma_1,\ldots,\sigma_d$
giving an isomorphism after scalar extension to $\R$. For all large
$\ell$ any real $u$ can be randomly lifted to $a\in P$ with
\[
 |\sigma_1(a)-u|\le e^{-B'\ell},\qquad
 |\sigma_i(a)|\le e^{\delta\ell},\quad
 \mathbb E\sigma_i(a)=0\quad(2\le i\le d).
\]
The trace is the sum of evaluations and is integral on $P$.
When $|u|\le e^{O(\ell)}$ all integral coordinates are $e^{O(\ell)}$.
\end{lemma}
\begin{proof}
Take $d\ge4$ large and set
\[
             P=\Z[t]\big/\left(\prod_{i=0}^{d-1}(t-4i)-1\right).
\]
At either end of each interval $[4i-1,4i+1]$ the product has
opposite signs and absolute value greater than one. Thus there
is a distinct root in each interval. The root near zero has
absolute value at most $3^{1-d}$ and all roots have absolute value
at most $4d$. Multiplication by $t$ is unimodular by the constant
term. Evaluation is invertible by the Vandermonde determinant
and diagonalizes multiplication, proving the trace assertion.

Choose $d$ so large that some rational $\beta>0$ satisfies
$\beta(d-1)\log 3>B'$ and $\beta\log(4d)<\delta$.
Use the integral basis $t^{\lceil\beta\ell\rceil+j}$,
$0\le j<d$. In real coordinates of this basis round the coefficients
of $(u,0,\ldots,0)$ independently to adjacent integers preserving
their means. The sum of the absolute basis values in each evaluation
fits its tolerance eventually. In the fixed basis $1,\ldots,t^{d-1}$
the bound follows by the fixed inverse evaluation matrix.
\end{proof}

\Topic{extraction}{Choosing the lifts after the maps}

We will now prove $D\preceq Y$. This contradicts
$\HH(Y)<\HH(D)$, by the blocked monotonicity of $\HH$. Fix accuracy $c$ and rate
$0<\epsilon<1$ in binary units. Put $h=(c+4)J$ and
$\tau=\epsilon/100$. Choose $J$ sufficiently large throughout, in
particular $J^2>100h$ and the log number of entries of $D^J$ below
$J^2/100$. We seek tests in units of $J$ at accuracy $(c+1)J$
and with ample spare rate for the batching in Lemma~\ref{weak}. Fix an arbitrary seed
bound in units. Use $D^J\preceq R$ at accuracy $2h$ to write
\[
           (D^J)^n=P_0+G+L
\]
with $P_0$ a sum of at most $e^{\tau n}$ terms on $R^n$. Use
integral block maps and scalars of at most exponential size, absorbing
the clearing multiplier of $R$ into the scalar.

\entry{Order of constants}
Coarsen the blocks of each term to chunks of lengths
$\ell\in[b,3b]$ with $b$ exceeding the block bound. All map and
input magnitudes, dimensions and their products over the sites
on one chunk are at most $e^{C_0\ell}$ for a fixed $C_0$ independent
of $b$. Increase $C_0$ to include the rate for the scalar. Fix a
small $\theta>0$ and small $\delta>0$ for the second moment below,
then $B'$ large for the distinguished estimate, then the algebra $P$,
then $b$ sufficiently large for all counting and rounding estimates.
Only after those choices does $n$ tend to infinity.

\entry{The distinguished component}
Independently lift the local entries on each chunk by Lemma~\ref{rounding}. The object being lifted is the integral
matrix at a site on the entire chunk, with independent choices
for entries also at distinct occurrences of equal matrices.
Lift each original scalar at length $n$. After this scalar
replacement, write the product of the original site maps on a chunk
as the lifted product plus their difference. Expand across chunks,
retaining only terms using differences on total length at most
$\theta n$. Re-expand each retained difference into its two products.
This gives at most $3^{n/b}\le e^{\tau n}$ terms per original term.
They are maps over $P$ acting on rational inputs. Call the output
$P'$ in $P\otimes\Q$.

At $\sigma_1$ a difference on length $\ell$ has size at most
$e^{-B'\ell+O(\ell)}$ by telescoping the product over sites.
Discarded terms thus have factor $e^{-B'\theta n}$ and the scalar
error has factor $e^{-B'n}$. The losses from dimensions, magnitudes
and all term counts are $e^{O(n)}$ independently of $b,B'$.
Taking $B'$ large gives $|\sigma_1(P')-P_0|\le2^{-2hn}$ entrywise.

\Topic{secondmoment}{Bounding the other evaluations}

For an evaluation $\sigma_i$, $i>1$, replace $R^n$ in $P'$ by
$C^{(\infty)}$. On a single re-expanded term first contract the
unlifted chunks in $F^{(\infty)}$. The Euclidean norm increases by
at most $e^{C_1\theta n}$ by the dimension and entry bounds, with
$C_1$ fixed before choosing $\theta,\delta$. For each output entry
the remaining sum has zero cross terms in its second moment.
Distinct input multi-indices differ at some independently centered
lifted map entry. This uses fresh choices at different occurrences
even if their prescribed entries agree. If there are $s$ sites, each
entry of the difference has root mean square at most
\[
                  e^{-10J^2n+C_1\theta n+(s+1)\delta n}.
\]
Indeed, after the contractions on unlifted chunks, write
the entry as $\sum_I a_I\prod_j r_{j,I_j}$ times the scalar,
where $j$ runs over the remaining site maps on the remaining
chunks. When $I\ne I'$ an entry in one factor appears once in
the cross term and is centered and independent of all the others.
For the diagonal terms use the absolute bounds on the lifts and
$\sum_I a_I^2$. The scalar lift has the same absolute bound
with length $n$. Choose
$C_1\theta+(s+1)\delta<J^2$. The triangle inequality in mean square
over $e^{2\tau n}$ terms needs no independence across expansions.
The fraction of outcomes violating an error $e^{-3J^2n}$ at some
entry and some $i>1$ is less than one by the second moment and
union bounds, since there are at most $d e^{J^2n/100}$ tests.
Fix one simultaneous good choice. This is a finite probability
argument on products of two-point spaces.

\entry{The integral trace}
Set $U_0=\Tr(P')$ entrywise in the rational algebra. The trace is
integral on integral coordinates and uses no division by $d$.
Thus $U_0$ is integral outside $\Sigma$. At each finite $p\in\Sigma$
replace the input by $C^{(p)}$ in the same trace to get $V_p$.
The trace of multiplication by any product of integral coefficients
belongs to $\Z$, so each entry of $U_0-V_p$ has $p$-norm at most
$e^{-10J^2n}$. This does not require extending the valuation to $P$.
At infinity let $A_0$ be the sum of the components $i>1$ acting
on $C^{(\infty)}$. We have
\[
                     U_0=P_0+A_0+O(2^{-2hn})
\]
entrywise for large $n$. Only one copy of the large original maps
occurs in this formula.

\entry{Expanding the good inputs}
For each term use its own chunks to expand $C^{(v)}$ by counts of
$Z_v$. There are at most $(3b+1)^{a n/b}$ choices, where $a$ is
the fixed number of tiles in $R$. Express each chunk map at each
site in the fixed integral basis, with at most $d^{sn/b}$ choices.
Both factors are at most $e^{\tau n}$ by choosing $b$ last.
Products of basis elements go into the scalar before trace or
evaluation. What remains is a product of rational chunk closures
of nonnegative total weight.

For each place, the closures just used belong to a fixed finite
list. Chunk lengths are bounded, the original libraries are finite,
and bounded entries have finitely many lifts at fixed lengths.
The length-$n$ scalar goes into the external coefficient. Each
closure has trivial hidden legs and the output format on the
retained sites supplied by the extraction maps. Use the bounded
batch simulation on this list at rate $\tau$. We have now expressed
$V_p$ and $A_0$ by integral block maps on $Y^{Jn}$, with block
bounds independent of $n$ and respecting the original seeds.
All coefficients have archimedean size at most $e^{O(n)}$ by
the finite libraries and the fixed basis multiplication table.
The rational coefficients at finite places have denominators
dividing $M^{O(n)}$ for a fixed $M$, by clearing the batch maps.
There is no denominator cost from the integral trace itself.

\Topic{crt}{One rational expression}
For each coefficient of $V_p$ choose a rational replacement
congruent to it within $2^{-2hn}$ at $p$ and to zero within the
same tolerance at the other finite places in $\Sigma$. Require
integrality outside $\Sigma$. To do so take a common denominator
$M^{Kn}$ clearing all coefficients, impose on the numerators
the required congruences modulo the corresponding prime powers
in that denominator times $p^{\lceil2hn\log_p 2\rceil}$, and
impose divisibility by the remaining denominator factors. The
Chinese remainder theorem gives representatives of size $e^{O(n)}$.
Sum the replacements to obtain $V$. Inputs and maps are integral,
so the same accuracies hold for the outputs. Thus
\[
                     U_0-V\in 2^{hn}\Z
                        \qquad\text{entrywise}.
\]
Indeed it is integral at every prime and has the asserted valuation
at two. At infinity use
\[
                   P_0=(U_0-V)+(V-A_0)+O(2^{-2hn}).
\]
Round just the coefficients in $V-A_0$ to binary precision linear
in $n$ large enough to give a further error at most $2^{-hn}$ per
entry. Each term has at most exponential output magnitude. The
fixed lists and the count estimates give at most $e^{6\tau n}$
terms eventually, below $2^{\epsilon n/2}$.

Adding the two original errors yields the test in units of $J$
at accuracy $(c+1)J$. Group seeds of the same size in batches
of $J$ as in Lemma~\ref{weak}. We may choose $Y$ primitive
when scaling the barrier tensors to integral entries, since
nonzero rational rescaling preserves all the spectral inequalities.
The B\'ezout construction in that lemma supplies the bounded
remainder by sums of integral maps. Its constant losses are
absorbed by the accuracy and rate slack. This proves
$D\preceq Y$, a contradiction.

All constants, including the batch sizes, were fixed before
$n$ in the order of \Sref{extraction}. Finite sums over coded
lists of named weights suffice for the union bound, so the
selected outcome lies in the model even for nonstandard formats
and lists of places. This finishes the proof of
Theorem~\ref{height}.\hfill$\square$

\Sec{power}{A sum of local inequalities}{Local comparison}
Put $\log^+y=\max(0,\log y)$ for $y>0$ and $\log^+0=0$.
Fixed nonzero rational arrays have only finitely many nonzero
log norms. We construct a local cost with exact wire values.

\Topic{placewise}{Decompositions at individual primes}

Fix a finite point set $S$, $w=w(S)>0$ and a common parameter
$\lambda>0$. At each prime set
\[
 c_p(Y)=\HH(Y)+\lambda\log F_p(Y),\qquad
 r_p(Y)=\inf_{Y=\sum_i Y_i}\sft_w(c_p(Y_i)).
\]
Use nonzero summands. Decompositions are finite, rational and in the same format as $Y$.
Assign $-\infty$ at zero. For $Y\ne0$, one summand has norm at least
$F_p(Y)$, so $\lambda\log F_p(Y)\le r_p(Y)\le c_p(Y)$.
Multiplying two decompositions gives subadditivity for products.
The same is true with any larger choice of $w$.

\begin{lemma}\label{types}
Given a finite decomposition $Y=\sum_{i=1}^s Y_i$ of cost $b$,
each $Y^n$ has a decomposition into at most $(n+1)^s$ tensors
of $c_p$ at most $nb$.
\end{lemma}
\begin{proof}
Group the words by multiplicities. In a class of size $m$ the words
have identical $\HH$ and $F_p$. For their sum $\HH$ increases by at
most $w\log m$ over one word, and the norm does not increase.
For the common word cost $a$, $m\exp(a/w)\le\exp(nb/w)$ by expansion.
\end{proof}

\begin{proposition}
For every finite set of primes $P$ and rational $T\ne0$ on $S$,
\[
 \sum_{p\in P}\big(\HH(T)-r_p(T)\big)
 \le\lambda\left(\log F_\infty(T)+\sum_{p\notin P}\log F_p(T)\right).
                                                               \tag{P1}
\]
\end{proposition}
\begin{proof}
Enlarge $P$ to contain two and all primes with $F_p(T)\ne1$.
At an added prime $r_p(T)\le c_p(T)$, so the enlarged assertion
implies the original one. Suppose (P1) fails. Choose one decomposition
of cost $b_p$ at each included prime so that
$\log F_\infty(T)+\sum_{p\in P}(b_p-\HH(T)+2\delta)/\lambda<0$
for some $\delta>0$. All omitted terms vanish.

Using Lemma~\ref{types}, sum the terms of value $\HH$ at most
$n(\HH(T)-2\delta)$ into $Z_p$. Their number is polynomial in $n$,
so $\HH(Z_p)\le n(\HH(T)-\delta)$ eventually. For the other sum
$E_p$ the log norm is at most $n(b_p-\HH(T)+2\delta)/\lambda$.
Take $E_\infty=T^n$, $Z_\infty=0$ and apply (H).
\end{proof}

\Topic{wires}{A box of translated copies}
A wire product is a tensor product of identity matrices with
specified endpoints. Several wires can have the same endpoints.

\begin{theorem}\label{wirebox}
Fix $T\ne0$ on $S$ and a finite set $P$ of primes.
For each $p\in P$ take any wire product $W_p$ on $S$ and any finite
decomposition $TW_p=\sum_i Y_{pi}$ of cost
$b_p=\sft_w(c_p(Y_{pi}))$. Then
\[
 \sum_{p\in P}(\HH(T)+\HH(W_p)-b_p)
 \le\lambda\left(\log F_\infty(T)+\sum_{p\notin P}\log F_p(T)\right).
                                                               \tag{P2}
\]
\end{theorem}
\begin{proof}
Take $W=\prod_p W_p$. At each prime tensor every summand with the
remaining factors. The extra cost is exactly the corresponding wire
value, because the finite norms of identities are one. Thus assume
$W_p=W=\prod_{j=1}^s I_{q_j}(a_j,b_j)$, renaming $b_p$ accordingly.
Use $N=L^s$ copies of $TW$ indexed by $u\in\{0,\ldots,L-1\}^s$,
translated by $\sum_j u_j(b_j-a_j)$. For wire $j$ the right end at
$u$ coincides with the left end at $u+e_j$. Contract these legs by
the equality pairing whenever both copies occur.

The result $Z$ consists of $N$ translated copies of $T$, and $N/L$
wires of length $L|a_jb_j|$ for each $j$. For any given pair of
external indices there is exactly one compatible internal assignment
if they agree and none otherwise. Hence
\[
 \HH(Z)=N(\HH(T)+\HH(W)),\qquad F_p(Z)=F_p(T)^N,
\quad
 \log F_\infty(Z)=N\log F_\infty(T)+\frac{N}{2L}\sum_j\log q_j .
\]
If $s=0$ just use (P1).
Otherwise apply Lemma~\ref{types} first to $(TW)^n$ at each point of the
box. Then contract as above on each of the $n$ copies. The maps
are integral and the cost $c_p$ per resulting term is at most
$nN b_p$. The total number of terms is polynomial in $n$ for every
fixed $L$. In (P1) use $Z^n$ on the entire enlarged point set.
Its width is fixed while $n$ grows, so the cost of summing those
terms, divided by $nN$, tends to zero. Divide (P1) by $nN$. Let $n$
grow first and then $L$ grow, removing the last archimedean cost.
\end{proof}

\Topic{localrules}{Exact wire costs by an infimum}

Use one finite placement set $S$, including any endpoints required
in the calculation. Define, with the empty wire product allowed,
\[
 Q_p(T)=\inf_{\substack{n\ge1\\W\ \mathrm{wire\ product}}}
                   \frac{r_p(T^n W)-\HH(W)}{n}.
\]
All indices of this infimum, including the decompositions defining
$r_p$, can be coded by integers. First take the joint infimum over
these codes, bounding it below by (P2) at the singleton set of
primes, applied to the power and divided by its exponent.
No minimizer is required.

\begin{proposition}\label{localprop}
For $T\ne0$, $Q_p(T)$ is finite and
\[
 \sum_{p\in P}\big(\HH(T)-Q_p(T)\big)
 \le\lambda\left(\log F_\infty(T)+\sum_{p\notin P}\log F_p(T)\right).
                                                               \tag{P3}
\]
It has the following rules, with $Q=Q_p$ and $Q(0)=-\infty$.
\[
\begin{array}{ll}
 \lambda\log F_p(T)\le Q(T)\le c_p(T),&
 Q(TU)\le Q(T)+Q(U),\\
 Q(T^k)=kQ(T), & Q(TW)=Q(T)+\HH(W),\\
 Q(T+U)\le\sft_w(Q(T),Q(U)),&
 Q(LT)\le Q(T)\quad\text{for local maps integral at }p .
\end{array}
\]
\end{proposition}
\begin{proof}
A witness at power $n$ gives one of the same normalized bound at
any multiple, by tensoring. In (P2) use $T$ to a common multiple of
the finitely many powers. Divide by that multiple to get (P3) and
finiteness from below. In particular $Q(1)=0$ by (P3) and the upper
bound. Rational scalars change the value by $\lambda$ times their
$p$-adic log norm, directly from decompositions. Maps integral at $p$
can be applied to each term, and extracting a largest entry proves
the lower bound. Products are handled by taking a common power and
multiplying the witnesses. Restricting the infimum to multiples of
$k$ leaves it unchanged, proving the power rule. For the wire rule,
the upper bound follows by products. A witness for $TW$ is one for
$T$ with $W^n$ added to the auxiliary factors. This proves equality.

For the sum choose witnesses at a common power $k$ with respective
normalized costs $u,v$. For a word of length $n$ with $j$ occurrences
of $T$, use as many complete groups of $k$ like letters as possible.
Bound at most $2k$ residual letters by their individual $c_p$.
Pad its wire product to a common product for all words, using at most
$\lfloor n/k\rfloor$ copies of each witness product. Padding adds
exactly its wire value. Thus after subtraction of the common value,
each word costs at most $ju+(n-j)v+O_k(1)$. Concatenate the
decompositions and use the binomial theorem in the exponential.
Divide by $n$ and let $n$ grow, then take the infima.
\end{proof}

\Topic{copythree}{The cost of a third copy}

Suppose two legs at $a,b$ have equal labels in $\{1,\ldots,M\}$ on
the support of a rational tensor $X$. Write $X'$ for appending the
same label at $z$. In the notation of \Ab, Lemma 10.2,
\[
           Q_p(X')\le Q_p(X)+(|az|+|zb|-|ab|)\log M.           \tag{P4}
\]
Keep the original labels. Adjoin a wire $i$ of size $M$ on $az$
and a wire $j$ of size $2M$ on $zb$. At $a$ output $i$, at $z$
output $y=j-i$, and at $b$ output $j-x$ for the old label $x$.
Discard outputs outside $1,\ldots,M$. To retain $x=y$ assign the
integer
weights $x^2+2xi,y^2,-2xj$ to the entries at the three sites. They
sum to $(x-y)^2$. When $x=y$ the index at $b$ is $i$ and $j$ is
uniquely determined.

Group $k$ copies first, replacing $M$ by $M^k$, and take
$k$ copies of this construction. Restrict each local map by
its total weight and sum over triples of totals with sum zero.
The first two totals determine the third, giving at most
$(8kM^{2k}+1)^2$ choices. By the sum of integer squares
criterion we obtain $(X'I_M(a,b))^{k^2}$ exactly. All maps
are integral. By the sum, power and wire rules,
\[
 \begin{split}
 Q_p(X')-Q_p(X)
 &\le (|az|+|zb|-|ab|)\log M\\
 &\quad+\frac{|zb|\log2}{k}
        +\frac{2w}{k^2}\log(8kM^{2k}+1).
 \end{split}
\]
The last two terms tend to zero, proving (P4). The same rules
give (M) of \Sref{halving} for $Q_p$ since its maps are integral.
Thus the joint midpoint inequality holds on rational tensors for
placements in our set of sites.

\Topic{gain}{Two consequences in characteristic zero}

\entry{Local approximation}
On a fixed list of width $w>0$ choose one site $M$. Suppose
$Y\ne0$ and $U$ is its restriction at $M$. At each of $R$ primes
where $Y$ is integral let $V_p$ be obtained from $U$ by another
map at $M$ with $F_p(Y-V_p)\le e^{-a}$, $a>0$. Put
$\Lambda=\sum_v\log^+ F_v(Y)$, $u=\Lambda/(Ra)$.
Both $V_p$ and $Y-V_p$ are rational restrictions of $Y$ since
the difference of the two maps at $M$ is again a local map.
The tensor $V_p$ is integral at $p$ by subtraction even if
its producing map has denominators at $p$.
Thus $Q_p(V_p)\le\HH(V_p)\le\HH(U)$ and
$Q_p(Y-V_p)\le\HH(Y)-\lambda a$.
Writing $\Delta=\HH(Y)-\HH(U)$, with $e^{-\Delta/w}=0$
if $U=0$, the sum rule gives
\[
 Q_p(Y)-\HH(Y)\le w\log\big(e^{-\Delta/w}+e^{-\lambda a/w}\big).
\]
Apply (P3) on these primes, bounding its right side by $\lambda\Lambda$.
For $z=\lambda a/w$ this gives
$e^{-\Delta/w}\ge e^{-uz}-e^{-z}$. For $u<1$ the right side is
positive, proving $U\ne0$. Taking $z=\log(1/u)/(1-u)$
for $0<u<1$ yields
\[
       \Delta\le w\frac{-u\log u-(1-u)\log(1-u)}{1-u}.
\]
For $u=0$ let $z$ grow. This recovers \Vo, Lemma 5.1, over $\Q$.

\entry{Choosing the smaller probe}
The second estimate is independent of (P3). Suppose at each place
one uses one of finitely many decompositions $X=E_v+Y_v$, with
$E_v\ne0$, $\sigma>0$ and
\[
 \sum_v\log F_v(E_v)\le-\sigma h,\qquad
 \max\left(\sum_v\log^+ F_v(E_v),\sum_v\log^+ F_v(Y_v)\right)\le10h
\]
where $h>2\log(2)/\sigma$. Let $\alpha=\sigma/(2(\sigma+20))$ and
$u=\exp((\max_v\HH(Y_v)-\HH(X))/w)$, assuming $X\ne0$.
In $X^n$ the terms with at most $\alpha n$ copies of $Y_v$ together
have log norm per copy at most
$(1-\alpha)\log F_v(E_v)+\alpha\max(\log F_v(E_v),\log^+F_v(Y_v))
+1_{v=\infty}\log 2$. The sum of these bounds is negative.
Indeed the sum is at most
$-\sigma h+\alpha(\sigma+20)h+\log2<0$.
Use all primes where some nonzero norm of any of the arrays,
including $X$, differs from one, as well as two.
On words with $j>\alpha n$ copies of $Y_v$, insert the
majorant $2^{j-\alpha n}$. The normalized exponential
weight $\exp((\HH-\HH(X))/w)$ is at most $1+u$ for
$E_v=X-Y_v$ and $u$ for $Y_v$. Thus the remaining sum has
weight relative to $X^n$ at most $2^{-\alpha n}(1+u+2u)^n$.
By (H), $1+3u\ge2^\alpha$, as in \Ab, Proposition 9.3.

\Sec{special}{One tensor and a finite list of primes}{Rational lifts}
Fix a finite set $S$ of rational sites of width $w>0$. We will
keep all costs on rational tensors. Two observations suffice
to use residue-field identities.

\Topic{exceptions}{Counting primes}
Fix $\lambda>0$ and a nonzero rational tensor $T$ on $S$.
For primes with $F_p(T)=1$ put $\Delta_p=\HH(T)-Q_p(T)$.
All sufficiently large primes qualify. By Proposition~\ref{localprop}
the deficits are nonnegative and for any finite list $P$ of
distinct qualifying primes,
\begin{equation}\label{primecount}
     \sum_{p\in P}\Delta_p\le\lambda h_F(T),\qquad
                   h_F(T)=\sum_v\log F_v(T).
\end{equation}
Indeed, for every $p\in P$ we have $\log F_p(T)=0$, so adding
these terms to the right of (P3) gives the full height.
Thus any list on which each deficit is at least one has length
at most $\lambda h_F(T)$.

\Topic{quotient}{Comparing two lifts}
Take an integer $d_*\ge1$ and $\lambda>wd_*$. If rational arrays
$R,R'$ on $S$ are integral at $p$, have the same \emph{nonzero}
reduction and have at most $p^{d_*}$ entries each in the same format, then
\begin{equation}\label{liftloss}
                    |Q_p(R)-Q_p(R')|\le w\log2 .
\end{equation}
Both costs are nonnegative by a unit entry. If $D=R-R'\ne0$,
write $D$ as a sum of coordinate tensors of value $\HH=0$.
Then $Q_p(D)\le\HH(D)+\lambda\log F_p(D)
\le(wd_*-\lambda)\log p\le0$. Use the sum rule in both directions.

For a nonzero residue array on a rectangle of sides $\ell,t$,
let $r_h,r_v$ be the left-right and bottom-top ranks. For any
integral lift $R$ within this size bound,
\begin{equation}\label{rectlift}
                 Q_p(R)\le\ell\log r_h+t\log r_v+w\log2 .
\end{equation}
Place each corner $(x,y)$ midway between $(2x,0)$ and $(0,2y)$,
including all placements in $S$. At the first placement factor
the residue matrix through a wire of rank $r_h$ and lift the
two maps by integers. This gives a congruent array of cost at
most $2\ell\log r_h$. At the second placement the corresponding
bound is $2t\log r_v$. Apply \eqref{liftloss} at both endpoints
and the joint midpoint inequality of \Sref{copythree} to the
\emph{same} $R$. Averaging pays only one $w\log2$. No bound on
the formats of the intermediate maps is needed.
\Sec{test}{One marked position among many copies}{The matrix obstruction}
We adapt the test of \Vo, Sections 3--5. A \emph{stack} is
a sum with the summand index recorded at just one site, using
consecutive blocks of the leg there. In a direct sum every site
would carry the index.

\Topic{specmatrix}{Integer and rational data}
Fix standard positive rational numbers $\zeta,\lambda_0,\beta_0$
less than one and standard bounds $C_{\rm mask}, C_{\rm dim}\ge1$,
which we take rational. Put $\kappa=10^4/\beta_0$. We will take
a large standard integer $B$, then a large standard integer $n$.
Set $X=nB$. In $\MM$ take $H'$ larger than every standard integer
and set $T=H'$ and $Z_H=TH'$. All formats are internal.

For a rational matrix or family of matrices $\mathcal A$ write
$\|\mathcal A\|_v$ for the largest entry norm at $v$ and
$h(\mathcal A)=\sum_v\log^+\|\mathcal A\|_v$. We reserve $F_v$
for the norms used in (H), with the Euclidean norm at infinity.
Consider the following data.

\begin{enumerate}
\item Two full column rank integral matrices $S_1,S_2$ with $r_0$
rows, $d$ columns and disjoint row supports, called probes. Require
\[
  \log r_0\le H',\quad \log(r_0/d)\le n,\quad
  \max_i\log^+\|S_i\|_\infty\le 3Z_H,\quad
  \sum_v\min_i\log\|S_i\|_v\le-\zeta Z_H .
\]
\item A set of distinct simulation primes $\ell$ of cardinality
between $e^{900X}$ and $e^{999X}$. Each has an integral helper
matrix $D_\ell$ of the same format as the probes. For one positive
integer $b_{\rm sim}$ require
\[
 \begin{split}
 D_\ell&\equiv S_1-S_2\pmod{\ell^{b_{\rm sim}}},\\
 b_{\rm sim}\log\ell&\ge \tfrac12 e^{-410X}Z_H,\qquad
 \max_\ell\log^+\|D_\ell\|_\infty\le e^{-150X}Z_H .
 \end{split}
\]
\item One label $*$ for the target and one for each helper, denoted
by its prime. For each label $i$ and channel $1\le j\le n$, an
invertible rational matrix $R_{ij}$ of order $D$ with $\log D\le H'$.
They are all integral at all simulation primes and satisfy
\[
 \begin{split}
 R_{\ell j}&\equiv R_{*j}\pmod{\ell^{b_{\rm sim}}},\\
 \sum_j h(R_{*j})&\le\zeta Z_H/4,\qquad
 \sum_j h(\{R_{\ell j}\}_{\ell})\le e^{-200X} Z_H .
 \end{split}
\]
The column indices have input symbols, called masks, taken uniformly
from a list of size $m_-$, and the row indices have output masks
uniformly from a list of size $m_+$. The assignments are common
to all matrices. Require $\log m_-\le B$ and
$\log m_+\le C_{\rm mask}B$. Each mask occurs the same number
of times in its respective assignment.
\end{enumerate}

\Topic{specrank}{What is required over the residue field}
Fix a positive integer $D'$ in $\MM$ independently of $p$.
Over $k=\Fp$ we suppress reduction bars on the rational data in computations
over $k$. A space $V$ of dimension $d_V$ has a projection
$\pi:V\to k^b$ with $1\le b\le d_V\le C_{\rm dim}b$.
Assume $d_V\le p^{D'}$. For each input
mask take a section of $\pi$, and for each output mask take a section
for each $i,j$. Assemble the sections along the index lists into
block diagonal maps $F^-$ and $F^+_{ij}$ from $k^D\otimes k^b$
to $k^D\otimes V$. In a fixed channel the input sections are common
to all labels. Put
\[
 \Delta_{ij}=(R_{ij}\otimes I_V)F^- -
                F^+_{ij}(R_{ij}\otimes I_b).
\]
We require decompositions and two estimates
\begin{equation}\label{errsplit}
 \Delta_{ij}=E_{ij}+E'_{ij},\quad
 \codim\bigcap_i\ker E_{ij}\le e^{-\lambda_0 B}Db,\qquad
 \rank E'_{ij}\le e^{-\kappa B}Db .
\end{equation}
Here the intersection includes every label. The first bound controls
a whole stack at once.

For each tuple $\delta$ of output masks suppose there is a linear map
\[
 \operatorname{Dec}_{\delta}:
    V^{\otimes n}\otimes k^{r_0}\longrightarrow
        (k^b)^{\otimes n}\otimes k^d .
\]
For a given $i$ let $v=\bigotimes_j v_j$ with $v_j$ in the image
of the indicated output section for $i,j,\delta_j$ except at most
$\beta_0 n$ unrestricted factors. Require, for all $x\in k^d$,
\begin{equation}\label{decoder}
 \operatorname{Dec}_\delta(v\otimes D_i x)=0\quad(i\ne *),\qquad
 \operatorname{Dec}_\delta(v\otimes S_1 x)=
        \pi^{\otimes n}(v)\otimes x\quad(i=*) .
\end{equation}
Each formula is required on its own specified products. The decoder
can read $\delta$ but cannot read the label.

\begin{theorem}[Matrix obstruction]\label{forbid}
For the stated fixed constants, for all sufficiently large standard
$B$ and then all sufficiently large standard $n$, fix any data of
\Sref{specmatrix} and any $D'$. For all sufficiently large primes
in $\MM$ there are no data satisfying \Sref{specrank}.
\end{theorem}
We prove the theorem in the rest of this section.

\Topic{four}{Four sites}
Put
\[
 \ellh=1/100,\quad G=2C_{\rm mask},\quad
 c_0=\ellh\beta_0\lambda_0/100,\quad
 t=\frac{c_0}{100(1000+C_{\rm mask}+5)} .
\]
Use the four points
\[
 A=(-1,0),\qquad L=(0,t),\qquad M=(\ellh,t),\qquad
 T_0=(\ellh+G,0).
\]
Write $s_A=|AT_0|$ and $w_0=w(\{A,L,M,T_0\})$. Set
$g=(|AL|-1)/2$ and $W=s_A+t^2+t$. The triangle $A,L,T_0$
gives a lower bound by Proposition~\ref{width-law}, since
$|LT_0|\ge G+\ellh$. The path $A,L,M,T_0$ gives the upper bound
\[
           s_A+g\le w_0\le s_A+t^2 .
\]
We have
\begin{equation}\label{smallgap}
 \begin{split}
 t^2/6\le g&\le t^2/2,\\
 (|AL|-1)+C_{\rm mask}(|MT_0|-G)&\le5g,\qquad
       |AL|+\ellh-|AM|\le g/10 .
 \end{split}
\end{equation}
Indeed $\sqrt{v^2+t^2}-v$ is between $t^2/(3v)$ and
$t^2/(2v)$ for $v\ge1$, and its decrease between $1$ and
$1+\ellh$ is at most $\ellh t^2/2$ by rationalizing.

For the input and output mask tuples $a(v),c(u)$ write
\[
 W_i=\sum_{u,v}
     \left(\bigotimes_j R_{ij}\right)_{u,v}
      e_{a(v)}^A\otimes e_v^L\otimes e_u^M\otimes e_{c(u)}^{T_0}.
\]
In a product of $W_i$ with a probe or helper, place the matrix
column at $M$ and its row at $T_0$. Stack the products $W_\ell
D_\ell$ at $M$ to form $U$, then append the single block
$W_*(S_1-S_2)$ to obtain $U'$. The latter is nonzero.
A map at $M$ retaining the old blocks and duplicating the one
with label $\ell$ into the last block recovers $U'$ modulo
$\ell^{b_{\rm sim}}$.

\Topic{stackbounds}{Two characteristic-zero estimates}
Let $m$ be a standard integer in $[e^{100X},2e^{100X}]$.
The construction gives
\[
 \sum_v\log^+ F_v(U')\le5Z_H,\qquad
 \sum_v\log^+ F_v(U)\le e^{-140X} Z_H .
\]
For the entry norm the target product costs at most
$3Z_H+\log2+\zeta Z_H/4$. For the helpers use their joint bound
at each place, giving at most $(e^{-150X}+e^{-200X})Z_H$.
The log entry count is $O_X(H')$ by the format bounds. Its
contribution at infinity is less than any standard positive
multiple of $Z_H$. The same observation will apply to all
$m$-fold products used here.

Apply the first estimate of \Sref{gain} at the simulation primes
with $a=e^{-410X}Z_H/2$. The ratio $u$ there is at most
$10e^{-490X}$. Since $w_0\le e^X$ and
$-u\log u-(1-u)\log(1-u)\le u(1-\log u)$, we get
\begin{equation}\label{stack1}
         U\ne0,\qquad m(\HH(U')-\HH(U))<1 .
\end{equation}
Set $H_0=\HH(U)$ and
\[
 P_0=|AL|n\log m_-+\ellh n\log D
          +|MT_0|n\log m_+ + |MT_0|\log d .
\]
We claim
\begin{equation}\label{stack2}
 H_0\le P_0+|MT_0|n,\qquad
     \HH(W_*)+|MT_0|\log d\ge P_0-5gX .
\end{equation}
For the first use a $D^n$-wire on $LM$. From the common input
index produce the input mask at $L$, and choose the label, output
index and probe entries at $M$ by one local map there. Send the
two masks and the probe row to their outer sites. The excess is
at most $|MT_0|\log(r_0/d)$.

For the other bound vary the common ordinate of $L,M$ to $v$.
The first three terms of $P_0$ with this ordinate give an upper
bound $u(v)$ on the convex cost $f(v)$ of $W_*$ by the same
construction. At zero send also the within-mask-fibre indices from
$L,M$ to their respective outer points. With the masks they
recover the full invertible matrix of dimension $D^n$ at $A,T_0$.
Consequently
\[
 f(0)+n\log(D/m_-)+Gn\log(D/m_+)
           \ \ge\ s_A n\log D .
\]
Thus $f(0)=u(0)$. Since $u'(0)=0$, left secants of $f$ at zero
force $f(t)\ge f(0)$. Now use \eqref{smallgap} to bound the
increase of $u$ by $5gX$.

\entry{Marking the target}
In $j$ copies of $U$, replace a single factor by $W_*S_1$ with
a fixed block tag, and stack the $j$ resulting words by that
position at $M$. Write $X_j$ for this tensor. At every place
use the probe of smaller entry norm in that factor and call
the resulting stack $E_v$. The difference $Y_v=X_j-E_v$ is
zero or a restriction of $(U')^j$ by selecting the words with
exactly one new block. That selection requires only the leg at $M$.

For $1\le j\le m$ we have $\sum_v\log F_v(E_v)\le-\zeta Z_H/2$.
In fact the saving from the probe is $\zeta Z_H$, its transport
costs at most $\zeta Z_H/4$, the helpers in all other positions
cost at most $m e^{-140X}Z_H<\zeta Z_H/8$, and the Euclidean
entry-count correction is below $\zeta Z_H/8$. Positive log
sums for both pieces are below $10Z_H$ by the same bounds,
using both probes together for their difference. All $E_v$
are nonzero by the position tags and \eqref{stack1}.
The second estimate of \Sref{gain} gives
\begin{equation}\label{stack3}
  \HH(X_j)\le j H_0+L_c,\qquad
  L_c=1+W\log(3/(2^\alpha-1)),\quad
  \alpha=\frac{\zeta/2}{2(\zeta/2+20)} .
\end{equation}
Here we used $\HH(Y_v)\le j\HH(U')$ and \eqref{stack1}.
In particular $L_c$ is fixed before $B$.

\Topic{position}{Testing a position over the residue field}
Enlarge the four sites by $(0,0),(\ellh,0),(2\ellh,0),(0,2t)$
for the rectangle and its collapsed placements. The three
points on $AT_0$ cost nothing. Moving a further copy of the
shared label from an endpoint to any intermediate point is free
by convexity, since at both endpoints it is already present.
Send one more copy from $L$ to $(0,2t)$ on a wire. Thus
\[
             w_0\le w\le w_0+t\le W,\qquad 100(W-s_A)\le c_0 .
\]
These sites include the collapsed placements of the rectangle
with corners $(0,0),(\ellh,0),L,M$. Fix the rational tensor
\[
 T_\circ=D_{\{A,L,M,T_0\}}(m)\ U^{m-1}W_* I_d(M,T_0).
\]
It is nonzero by \eqref{stack1} and invertibility of the target
matrices. We use \eqref{primecount} only for $T_\circ$.

Take $d_*=1+2nD'$ and an integer $\lambda>Wd_*$. The only
formats requiring \eqref{liftloss} are the rectangle and the
final output. Their entry counts are at most $C(bd_V)^n$ and
$Cb^{2n}$ respectively, since all other dimensions are fixed.
Thus $p>C$ gives the required bound $p^{d_*}$. Take $p$ large
enough also that the fixed rational data are integral at $p$
and $F_p(T_\circ)=1$. Suppose the residue data exist there.
Write $Q=Q_p$ and $\Delta_p=\HH(T_\circ)-Q(T_\circ)$.

The leg at $M$ of $X_m$ records the position $k_0$ carrying the
target. Independently supply a common test position $j$ at $A,T_0$
by an $m$-wire. Supply one more wire there of dimension $d_V^n$.
At $A$ use the input mask of position $j$ to apply the transposed
input sections to that end of this wire, producing a $b^n$ index.
At $T_0$ use the output mask of that position to apply the decoder
to the other end and to the corresponding matrix row. Keep the
masks, the tags and both copies of $j$. Denote the output by $Y$.
In the ideal tensor $Y_*$ keep just the words with $j=k_0$ and,
in that position, $W_*$ with fixed block tag together with the
two wires of sizes $d,b^n$ on $MT_0,AT_0$, respectively.

To see the source of the difference, fix the indices and expand
the tested factor over channels $j'=1,\ldots,n$ by
\[
   (R_{ij'}\otimes I_V)F^- =
        F^+_{ij'}(R_{ij'}\otimes I_b)+\Delta_{ij'}.
\]
Products with at most $\beta_0 n$ discrepancies vanish for helpers
by \eqref{decoder}. At the target $\pi$ applied to a discrepancy
is zero, since both sections split $\pi$. Consequently among
these products only the zero-discrepancy target product survives,
giving exactly $Y_*$. The remaining products, with more discrepancies,
give $Y-Y_*$.

\Topic{ideal}{The ideal and actual outputs}
Put
\[
 P_{\rm id}=P_0+s_A n\log b,\qquad
 Z=(m-1)H_0+P_{\rm id}+s_A\log m.
\]
Construct a rational lift $Y^\circ$ of $Y_*$ directly from
its ideal formula, keeping the exact support $j=k_0$.
By (P4) and \eqref{smallgap}, copying the common index from
$A,M$ to $L$ costs at most $(g/10)\log m$. All four sites can
now move the tested position first by local permutations,
preserving the order of the others. The result is exactly
$T_\circ I_{b^n}(A,T_0)$ up to trivial indices. In particular
$Y_*\ne0$. The wire rule gives
\begin{equation}\label{lowerideal}
 \begin{split}
 Q(Y^\circ)&\ge Q(T_\circ)+s_A n\log b-(g/10)\log m\\
 &\ge Z-5gX+.9g\log m-\Delta_p
 \ge Z+85gX-\Delta_p .
 \end{split}
\end{equation}
Here $\HH$ is additive on the factors of $T_\circ$, the shared
label costs $w_0\log m$ with $w_0\ge s_A+g$, and we used
\eqref{stack2}. Only the wire needs exact additivity for $Q$.

Independently lift $Y$ to $\widetilde Y$ by applying integer
lifts of the local maps to $X_m$ with its two supplied wires.
Since $Q(X_m)\le\HH(X_m)$, \eqref{stack2}--\eqref{stack3}
and $d_V/b\le C_{\rm dim}$ give
\begin{equation}\label{upperactual}
 Q(\widetilde Y)\le Z+L_c+n\Phi,\qquad
 \Phi=|MT_0|+s_A\log C_{\rm dim}.
\end{equation}

\Topic{cuts}{Two cuts of the same error array}
Before applying the decoder, omit the probes and the two copied
masks. For a single label consider the map
\[
  \sum_{\substack{J\subseteq\{1,\ldots,n\}\\ |J|>\beta_0 n}}
           \bigotimes_{j=1}^n B_{ij}(J),\qquad
 B_{ij}(J)=
 \begin{cases}
  \Delta_{ij},&j\in J,\\
  F^+_{ij}(R_{ij}\otimes I_b),&j\notin J.
 \end{cases}
\]
Place the input and output transport indices at $L,M$, the $b^n$
index below $L$ and the $V^{\otimes n}$ index below $M$.
Use this array for the target, and a single stack of these arrays
at $M$ for the helpers. We bound both by the same calculation.
There are at most $N=2e^{1000X}$ labels in either calculation.

For the left-right rank split each discrepancy by \eqref{errsplit}.
A pattern with $u$ common-kernel and $v$ other discrepancies
contributes rank at most
\[
      (Db)^n e^{-\lambda_0 B u}\min(1,N e^{-\kappa Bv}).
\]
Indeed the inputs in the $u$ common factors pass through the same
quotients for the entire stack. Alternatively add the individual
rank bounds using both kinds of discrepancies. At least one of
$u,v$ exceeds $\beta_0 n/2$. In the second case the log loss
$\kappa Bv$ is at least $5000X$, paying also for $\log N$.
There are at most $3^n$ patterns, giving
\[
       \log r_h\le n\log(Db)-\beta_0\lambda_0 X/4
\]
for sufficiently large $B$.

For the bottom-top rank use the unsplit expression. For fixed
transport input and output indices each slice in a channel
is a linear combination of an input and an output section as
a matrix $k^b\to V$. The span for one label is therefore of
dimension at most $m_-+m_+$ in that channel. Taking products of
these spans, and then the sum over labels, gives
\[
  r_v\le N(m_-+m_+)^n,\qquad t\log r_v\le c_0 X .
\]
Omit zero rectangles. For each other rectangle choose an
integral lift. By \eqref{rectlift} its cost is at most
$\ellh n\log(Db)-20c_0X+w\log2$, since the horizontal saving
is $25c_0X$. Move the lower indices to $A,T_0$ at respective
costs $n\log b,Gn\log d_V$. Copy the masks on $AL,MT_0$,
insert the label-dependent matrix at $M$, send its row on an
$r_0$-wire to $T_0$ and apply the decoder there. Use integer
lifts of all local maps. Since $\log(r_0/d)\le n$, this lifts
one tested position's error at cost at most
\[
 P_{\rm id}-20c_0X+n(G\log C_{\rm dim}+|MT_0|)+w\log2
 \le P_{\rm id}-c_0X+w\log2
\]
for sufficiently large standard $B$.

\entry{End of the proof of Theorem~\ref{forbid}}
For each test position tensor the matched error lift with
$U^{m-1}$ and the mismatched error lift with $X_{m-1}$,
restoring the position indices at $M$. The sum $\widetilde E$
lifts $Y-Y_*$. By \eqref{stack3}, the product rule and the sum
bound on at most $2m$ pieces,
\[
 \begin{split}
 Q(\widetilde E)&\le Z+L_c-c_0X+(w-s_A)\log m+2w\log2\\
                &\le Z+L_c+(3w-s_A)\log2 .
 \end{split}
\]
Here $\log m\le100X+\log2$ and $100(w-s_A)\le c_0$.
By \eqref{upperactual}, subtracting this lift from $\widetilde Y$
gives a lift of $Y_*$ of cost at most
$Z+L_c+n\Phi+(4w-s_A)\log2$. It may lack exact support on
$j=k_0$, so we compare it with $Y^\circ$ by \eqref{liftloss}.
Using \eqref{lowerideal} and cancelling $Z$ gives
\[
 \Delta_p\ge85gnB-L_c-n\Phi-(5W-s_A)\log2>1
\]
for sufficiently large standard $B$, since $g>0$ and
$L_c,\Phi,W,s_A$ are fixed before $B$.

By \eqref{primecount}, a list of distinct such primes has length
at most $\lambda h_F(T_\circ)$. If primes admitting residue data
were unbounded in $\MM$, number induction would give an increasing
list longer than this bound. Indeed, existence of the data in
\Sref{specrank} is arithmetic in their finite codes and the given
real names. We need no induction on standardness or choice of
a sequence of real witnesses.\hfill$\square$

\Sec{witt}{Contact conditions from a Fermat solution}{Witt polynomials}
To construct the data prohibited by Theorem~\ref{forbid} we
build two polynomials with the same local expansions. One has
low degree and one is divisible by a large power. Coefficient
extraction gives the two probes. In polynomial expressions $X$
denotes variables. In numerical estimates $X=nB$.

\Topic{contact}{A fixed range of contact exponents}

Let $\MM$ contain a putative primitive solution
\[
                 a+b=c,\qquad (a,b,c)=(x^r,y^r,z^r),
               \quad x,y,z>0,\quad r\ge4 .
\]
Assume $h=\lceil\log_2 c\rceil$ exceeds all standard integers.
Put $H=h\log 2$ and
\[
             j=\max(1,\lfloor r/8\rfloor),\qquad
             e=\lfloor r/j\rfloor,\quad
             (g_1,g_2,g_3)=(x^j,y^j,z^j).
\]
Even for nonstandard $r$, $4\le e\le15$ and
$j(e-1)\ge3r/4$. The loss $r-j(e-1)$ is one for $r<8$
and less than $2j\le r/4$ otherwise. Since $a,b\le c$,
\[
       (e-1)\sum_i\log g_i
          \ge \log a+\log b+\tfrac14\log c .
\]
Each $g_i^e$ divides its term.

Let $\epsilon=10^{-4}$ and put
\[
  w_u=\frac1h\lceil\log_2\max(1,|u|)\rceil,\qquad
  0\le Hw_u-\log\max(1,|u|)<1 .
\] For a standard $A\ge1000$ put
$b_e=\lfloor(e-1-\epsilon)A\rfloor$ and
$D_d=b_e\sum_i w_{g_i}$. For any positive
$\mu\le2^{\lfloor\epsilon h\rfloor}$,
\begin{equation}\label{eq:gain}
      (1+\epsilon)A(w_{\mu a}+w_{\mu b})+A/5
                    \le D_d\le4A .
\end{equation}
In fact after division by $A$, replacing $\log c/H$
by one and using ceilings in the two scaled terms
costs at most $5/h$. The multiplier, exponent loss
and prefactor together cost at most
$8\epsilon+3/A$. These errors are less than $1/20$.
The upper bound follows from $e\sum_i\log g_i\le3H$.
For such a multiplier the three linear forms
$M_1=X_1,M_2=X_2,M_3=X_1+X_2$ evaluated at
$X_*=(\mu a,\mu b)$ are divisible respectively by
$g_\nu^e$. The three $g_\nu$ are pairwise coprime.

\Topic{wittlaws}{Truncated Witt arithmetic}
We use two kinds of polynomial. A Witt ring polynomial uses
ring operations on whole vectors. A slot polynomial is an ordinary
polynomial in the individual coordinates over $\Fp$. Witt ring
polynomials have a slot polynomial for each output coordinate.
All calculations in this section concern formal polynomials
at sufficiently large primes $p$ in $\MM$.

For a fixed standard length $s\ge2$ write $P=p^{s-1}$.
Work in $s$ slots of weights $p^i$, $0\le i<s$, with the Witt
ring laws. The base is the first slot. We recall the finite
algebra of \Ab, \S2.3. Ghost polynomials are
$w_j(X)=\sum_{i\le j}p^i X_i^{p^{j-i}}$. For each of addition,
negation and multiplication take the operation on the ghost
coordinates to obtain $C_j$. Solve for output slots $F_j$ by
\[
                   p^j F_j=C_j-\sum_{i<j}p^iF_i^{p^{j-i}} .
\]
If $\varphi$ raises variables to the $p$th power and fixes integers,
$C_j\equiv\varphi(C_{j-1})\pmod{p^j}$. For integral $F_i$,
$\varphi(F_i)\equiv F_i^p\pmod p$, and taking a $p$th power
improves the modulus by a factor $p$ by binomial expansion.
This proves exact divisibility inductively. Verify identities
over the rationals by triangularity, then reduce modulo $p$.

\entry{Degree and energy}
The degree of a slot polynomial is its maximum weighted monomial
degree. Energy uses weights $i p^i$. Addition is homogeneous
in each output weight, multiplication bihomogeneous in its two
arguments. Substitution of Witt ring polynomials of ordinary
degree $k\ge1$ therefore multiplies the degree bound by at most
$k$. It preserves every energy upper bound. For the latter write
$[u]=(u,0,\ldots,0)$ and let $V$ shift slots up one. Over
characteristic $p$ one has
\[
 X=\sum_i V^i[X_i],\qquad
 V^i[u]V^j[v]=V^{i+j}[u^{p^j}v^{p^i}],
 \qquad pX=V((X_i^p)_i).
\]
The product vanishes for $i+j\ge s$. These identities follow
from the ghosts, where agreement through modulus $p^{j+1}$ at
index $j$ suffices for agreement of slots modulo $p$. Addition
uses slots at most the output index. In the product the two
input energies sum to $(i+j)p^{i+j}$, which proves the bound
by expansion. The zero-base ideal has $s$th power zero and
the integer map identifies $\Z/p^s\Z$ with the Witt vectors over
$\Fp$, by the order of one and cardinality.

\entry{Jets}
A jet through weight $u$ at $z$ is the polynomial in the slots
of $\xi$ given by $f(z+\xi)$ modulo monomials of weight $>u$.
Here $+$ is Witt addition. Equality of jets is a ring
congruence, since the discarded monomials form an ideal in
the increment variables. The index of a polynomial in increments
is the least weight of a nonzero monomial, or infinity at zero. A Witt
polynomial difference $F(z+\xi)-F(z)$ has index at least $p^i$
in slot $i$. Expand in the Witt ring first, since every term
then has an increment factor. More explicitly, in a pure-slot
product each increment input at a slot $j$ contributes weight
$p^j p^{i-j}=p^i$ to a term at slot $i$. Combining terms by
addition preserves this lower bound, by weighted homogeneity.
The difference must be taken in the Witt ring.

\Topic{slotcount}{A concentration count for positive slots}
In this subsection alone $D$ denotes the polynomial degree scale.
It is unrelated to the size of the transport matrices.

Set $\tau=\epsilon/100$, $m=s-1$, $d=2m+1$,
$u=\sum_{i=1}^m1/i$, and $\Lambda=d/u$.
We construct a nonzero polynomial in two Witt variables over
$\Fp$ with total degree at most $(2+\tau)D$, $D=AP$, and
energy at most $\Lambda D$. First choose $s$ sufficiently large,
then a sufficiently large $A$ that is a multiple of fixed
integers depending on $s$. Both are independent of $p$. Separate the base slots from the
slots with positive index. The positive degree for each Witt variable
is the sum of the degree contributions from its positive slots.

\entry{An exact common block}
Let $B_0=m!P$, $R=\Lambda D/B_0$, choosing $A$ to make $R$
integral. For each of the $2m$ positive slots of index $i$
divide its exponent into a block number $k_i$ and a remainder
in a block of size $B_0/(ip^i)$, an integer. The number of
remainders is identical for every list of block numbers.
All positive parts of allowed energy have $\sum k_i\le R$,
and all blocks with $\sum k_i\le R-2m$ are fully allowed.
The ratio of the two block counts
$\binom{R+2m}{2m}/\binom R{2m}$ is at most two for large $A$.
These counts and their ratio hold for every $p$.

\entry{Concentration}
On the full upper set of blocks, add a slack coordinate and
use uniform weak compositions of $R$ into $d$ parts. For one
variable set $Z=(B_0/D)\sum_{i=1}^m k_i/i$ using its slots.
Then
\[
        \mathbb E Z=1,\qquad
 \operatorname{Var} Z=
 \frac{R+d}{R}\,
       \frac{d\sum i^{-2}-u^2}{(d+1)u^2}\le\frac4{u^2}.
\]
Indeed $\mathbb E k_i=R/d$,
$\mathbb E k_i(k_i-1)=2R(R-1)/(d(d+1))$ and
$\mathbb E k_i k_j=R(R-1)/(d(d+1))$ for distinct slots.
These identities follow by coefficient extraction in
$(1-z)^{-d}$, or by marking one or two objects in the parts.
Use $R\ge d$ and $\sum i^{-2}\le2$. The actual positive degree
divided by $D$ differs from $Z$ by at most $uB_0/D<\tau/16$.
Consequently the fraction of energy-allowed positive parts for
which either normalized positive degree differs from one by more
than $\tau/8$ is at most
$16(16/\tau)^2/u^2$, by the two variance estimates and the
block ratio. Call this fraction $\gamma$. It can be made
arbitrarily small by the choice of $s$ since $u$ diverges by
grouping consecutive powers of two.

\entry{Imposing the conditions}

Use the three coordinate systems
$(X_1,X_2),(X_2,X_1),(X_1+X_2,X_2)$, with first entry $U$.
Impose the following conditions on our polynomial $f$. In each
coordinate system, and also after substitution $U=G^e$ for each
$4\le e\le15$, set to zero all coefficients with an atypical
positive part in the preceding count. Here and below a coordinate
change means expressing the original polynomial by the inverse
linear change in the Witt ring. There are at most $39$
expressions. Energy is preserved and all have degree at most $45D$.

If there are $N_+$ positive parts in the energy bound, each
expression costs at most $\gamma N_+(46D)^2$ linear equations.
The initial vector space has dimension at least
$\tfrac12 N_+(\tau D/4)^2$, since a typical part admits both
base exponents independently through $\tau D/4$. Choose $s$
so that $39\cdot46^2\gamma<\tau^2/32$, then $A$ as above.
Row reduction gives a nonzero solution over $\Fp$. In every
original coordinate system each degree is at least $(1-\tau)D$
monomial by monomial, hence at most $(1+2\tau)D$ by the total
bound. After the substitution every surviving monomial has
$G$-degree at least $e(1-\tau)D$ by homogeneity. At most
$(1+\tau/8)D$ of it is in positive slots. The exponent of $G_0$
is therefore at least $(e-1-\epsilon/2)D$.

\entry{Restoring the multiplier}
The same divisibility holds with $U=G^eY$ for a free Witt
variable $Y$. Substitute $Y=V^e$ for a fresh Witt variable $V$.
The known identity at $(GV)^e$ gives divisibility by the same
base power. For $p>15$ this substitution is injective on the
polynomial ring in the slots of $Y$, even with other free
variables. Indeed its base is $V_0^e$. In slot $j>0$ the expression
has leading term $eV_0^{(e-1)p^j}V_j$ and the remaining terms use
lower slots only, by the pure-slot formula. Successive leading
coefficients therefore preserve nonzero polynomials. Apply this
to every coefficient of a power of $G_0$ below the bound.
After adjoining the multiplier there are three Witt variables
(the factor $G$, the multiplier, and the complementary coordinate),
hence $3s$ slots. The argument uses formal polynomials of degree
$O(P)$, so coincidences as functions on $\Fp$ are immaterial.

\Topic{differentials}{Differentiation and a free increment}

Write $\partial^{[\alpha]}f(X)=[\Xi^\alpha]f(X+\Xi)$ using
Witt addition. These operators preserve upper bounds on degree
in each variable. Their products are linear combinations of
operators of the sum of the two weights, by homogeneity of addition
on two increments. They obey the coefficient form of the product
rule. For $4\le e\le15$ set $b_e=\lfloor(e-1-\epsilon)A\rfloor$.
We need the following strengthened assertion.
\begin{lemma}\label{diffcond}
For $\wgt(\alpha)\le4sP$ express $\partial^{[\alpha]}f$ in one
of the three systems and put $U=G^eY+\Delta$. Every coefficient
of increment weight at most $P$ in $\Delta$ is divisible by
$G_0^{b_eP}$.
\end{lemma}
\begin{proof}
Put $c_1=[G_0]^{15+s}$. Then $c_1=G^e W$ for a polynomial Witt
vector $W$. Indeed expand $[G_0]^{15+s}$ as $(G-N)^{15+s}$
with $N=G-[G_0]$ and $N^s=0$. Scale both $\Xi$ and $\Delta$
by $c_1$ before coefficient extraction. In the first coordinate
the result inside $f$ is
\[
             G^e\big(Y+W(\Delta+M_\nu(\Xi))\big).
\]
The other coordinate is unrestricted. Hence the scaled expression
is divisible by $G_0$ to order at least $(e-1-\epsilon/2)AP$
by the preceding calculation. Teichm\"uller multiplication scales
slot $j$ by $G_0^{(15+s)p^j}$. Removing the scaling from any
required coefficient loses at most $(15+s)(4s+1)P$ in order.
Take $A$ large enough that this is at most $\epsilon AP/2$.
\end{proof}

The $\Xi$ increment gives a nonzero equation on the base slots.
The $\Delta$ increment reserves a separate allowance for varying
the label away from its center.

\Topic{elimination}{Eliminating all but the base slots}
We need the following form of \Vo, Lemma 6.3. All constants
in this paragraph can be chosen before $p$.

\begin{lemma}\label{eliminate}
There is a standard integer $L$ depending only on $s,A$ such that at all
sufficiently large primes
\begin{equation}
  B_{\rm el}(X_0^P)=
       \sum_{\wgt(\alpha)\le4sP} R_\alpha(X)\partial^{[\alpha]}f(X),
 \quad 0\ne B_{\rm el},\quad
 \deg B_{\rm el}\le L,\quad \deg R_\alpha\le LP .
 \label{eq:el}
\end{equation}
Here $X_0$ denotes the two bases and powers are componentwise.

\end{lemma}
\begin{proof}

Start with degree bound $aP$, $a=3A$. When removing one last
slot $Y$ let $D'$ extract the linear coefficient in the penultimate
slot of that vector's increment. This is a translation-invariant derivation
and $(D')^p=\partial_Y$. Indeed its $p$th power is a derivation
by the binomial theorem in characteristic $p$. At the origin one
can restrict the translations to the last two slots $z,Y$, where
$D'=\partial_z-z^{p-1}\partial_Y$ by the second Witt addition law.
The $p$th iterate sends $Y$ to $-(p-1)!=1$ in the field and the
other generators to zero, using Wilson's identity
obtained by pairing units with their inverses. The subspace
with earlier slots zero is stable under that translation, so the
calculation there gives the values of the iterate at the origin. Translation invariance gives the identity
of derivations everywhere, as a polynomial identity by using a
formal translating point.

\entry{Eliminating $Y$}
For the current nonzero polynomial $F$ let $d=\deg_Y F\le a<p$.
Over the rational function field in the other slots, the coefficient
rows of $F,D'F,\ldots,(D')^d F$ in $1,Y,\ldots,Y^d$ are independent.
A first dependence would make the earlier span stable under $D'$,
since it preserves the coefficient field. It would contain all
$\partial_Y^i F$, $0\le i\le d$, which have distinct degrees.
The determinant is therefore nonzero. Add the positive columns
times the corresponding powers of $Y$ to the first, then expand
there. This expresses the determinant without $Y$ in terms of
the displayed derivatives. The determinant and its cofactors
have degree at most $a(1+a)P$. Replace $a$ by $a(1+a)$ at each
elimination. The two last-slot eliminations together cost at most
$P$ in derivative weight for large $p$ since each iteration
costs $P/p$.

\entry{Returning to scale $P/p$}
Write the resulting polynomial in the shorter slots $U$ as
$\sum_{0\le I_j<p} U^I H_I(U)^p$, grouping exponents by their
remainders. Translate $U$ by formal Witt increments $\Theta$
modulo the individual $\Theta_j^p$. In this quotient $H_I^p$
does not change. Both $\Theta^I$ and $(U+\Theta)^I$ form bases
over $\Fp[U]$ in the indicated range. The change to ordinary
slot differences is unitriangular in the slots and preserves
the ideal by Frobenius, and the final constant shift is triangular
on monomials. Both bases respect joint weight at most $2(P-1)$,
so each $H_I^p$ is a combination of derivatives and multipliers
of weights at most $2P$. To see the bound on the inverse, each change of
increment variables and its triangular inverse is homogeneous
in the joint grading. The coefficient from a monomial of weight
$v$ to one of weight $u$ has weight $v-u$ in the parameters.
Choose a nonzero $H_I$, apply the
shorter assertion and take its $p$th power, using
$(\partial^{[\beta]}H_I)^p=\partial^{[p\beta]}(H_I^p)$.
At length one use the polynomial itself. For the inductive step
the shorter derivative cost is multiplied by $p$. The two
eliminations and the extraction together add at most $3P$.
When applying a derivative to the existing identity use the
coefficient product rule and combine successive tests by
homogeneity of Witt addition. This proves the total bound $4sP$.

For clarity one can use the following generous standard
recursion for the elimination bound. At length one take
$L(1,a)=3a+10$. At length $s>1$ put $a_1=a(1+a)$,
$a_2=a_1(1+a_1)$ and take
\[
             L(s,a)=L(s-1,a_2)+10(a_2+1).
\]
The two cofactor degrees cost at most $(a_1+a_2)P$
and inversion costs at most $2P$. Coefficient testing
does not increase weighted degree. The shorter
multipliers have degree at most $L(s-1,a_2)P$ after
their $p$th powers. This gives the integer $L$ needed
for \eqref{eq:el}, uniformly over all primes exceeding the
bounds used in the finitely many eliminations.
\end{proof}

\Sec{labels}{Integer labels and equal jets}{Integer labels}
We choose labels in $\MM$ using only the standard degree bounds
of \Sref{witt}. The coefficients of the test may depend on $p$.

\Topic{shortrows}{A set of short integer rows}

We need an integer vector of short coefficients detecting any
possible equation \eqref{eq:el} over a later prime. Set
$l=\binom{L+2}{2}$ and fix a rational $0<\sigma<\epsilon/(100l)$.
Take $M=4L+10$ and allow the digit parameter $K$ to be any
sufficiently large standard integer. The letters $M,t$ are local
to the label calculation. Put
\[
             \theta=2^{\lceil h/K\rceil},\qquad t=\theta^{KM}.
\]
Thus $MH\le\log t\le MH+KM$. Choose the scalar $\mu$ of
\Sref{contact} so that no nonzero polynomial of degree at most $L$
and integer coefficients of magnitude at most $2^{4\sigma h}$
vanishes at $X_*=\mu(a,b)$. Its restriction to the line is
nonzero. Otherwise a nonzero homogeneous part vanishes at $(a,b)$,
and dehomogenizing, removing zero constant powers, and using
coprimality would imply $\max(a,b)\le 2^{4\sigma h}$ by the
rational root theorem. But $\max(a,b)\ge c/2$.
Thus at most
$L(3\cdot 2^{4\sigma h})^l<2^{\lfloor\epsilon h\rfloor}$ scalars
are excluded for large $h$. The tested values have magnitude
less than $t$ by the choice of $M$, so even vanishing modulo
$t$ is excluded.

\begin{lemma}
If the nonzero dual vectors of a rational Euclidean lattice of
rank $d$ have lengths at least $m_0>0$ in its span, it has $d$
independent vectors of length at most $2^{d-1}/m_0$.
\end{lemma}
\begin{proof}
In dimension one the minimum and dual minimum are reciprocals.
Otherwise take a shortest nonzero vector $v$ and project onto
its perpendicular in the span. The projection is a rational lattice
and every dual vector there is dual to the original lattice.
Lift any nonzero projection $w$ by reducing the component along
$v$ to length at most $|v|/2$. Shortestness gives
$|v|^2\le |w|^2+|v|^2/4$, so both $v$ and that lift have length
at most $2|w|$. Apply induction to the projected lattice.
\end{proof}
For $\mathcal L=\Z(X_*^\beta)_{|\beta|\le L}+t\Z^l$ the dual
consists of $b'/t$ with $b'$ integral and
$\sum b'_\beta X_*^\beta\equiv0\bmod t$. Take
$m_0=2^{4\sigma h}/t$. There are $l$ independent rows
\begin{equation}
 v_\beta=uX_*^\beta+t w'_\beta,\qquad 0\le u<t,\qquad
                   |v_\beta|\le t2^{-2\sigma h}.
 \label{eq:short}
\end{equation}
Each row has its own $u$. Here $2^{l-1}<2^{2\sigma h}$
since $l$ is standard. This leaves the displayed slack and the
determinant of the rows is nonzero.

The projection proof can be read as bounded searches in fixed
dimension. A shortest vector need only be sought up to the
length of a nonzero generator after clearing rational denominators.
To check membership, choose a maximal independent subset of the
generators and a nonzero coordinate minor. Multiplying any
remaining generator by its cleared determinant puts it in their
integer span. Enumerate coefficients of the remaining generators
modulo the determinant, then solve the independent system.
This also gives lifts. The number of projections is fixed before
$h$. Hence the argument supplies the rows in $\MM$.

\Topic{digits}{Equations for the digit variables}
Put $b_\nu=b_e$ and $e_\nu=e$ for the three forms.
At the target take $\theta$, both entries of $X_*$, the three
$g_\nu$ and the quotients $Y_\nu$ from
$M_\nu(X_*)=g_\nu^{e_\nu}Y_\nu$, all data from \eqref{eq:short},
and coefficients $q_\nu$ such that
\[
                  \sum_\nu q_\nu\prod_{\mu\ne\nu}g_\mu^{b_\mu}=1.
\]
Use two successive B\'ezout identities since the complementary
products have gcd one. Apart from $\theta$ give each entry $u'$
its own digit variables, encoding it by a polynomial
$\sum_{j=0}^{n_{u'}-1} d_j\theta^j$. Use signed digits of
magnitude below $\theta$ and
$n_{u'}\le K w_{u'}+2$ at the target, with one digit for zero.
The number of entries is fixed and their log sizes are $O(H)$
with constants independent of $K$ for $h$ large after $K$.
For instance $|w'_\beta|\le1+|X_*^\beta|$. The total number
$f_{\rm lab}$ of coordinates including $\theta$ is at most $C_1K$
with $C_1$ fixed independently of $K$.

Write $z_*$ for these integers. An integer label $z$ need only
satisfy the form equations, the B\'ezout identity and the row
equalities after digit substitution. It can have unrestricted
digits. Regard $X,g_\nu,Y_\nu,v_\beta,u,w'_\beta,q_\nu$ as
the resulting polynomials. Put
\[
 d_0=\prod_\nu g_\nu^{b_\nu},\qquad m_0=t d_0,\qquad D_0=M+D_d .
\]
Then
\[
 \deg m_0\le KD_0+O(1),\qquad
       \log |m_0(z_*)|\ge D_0 H-O(1),\qquad
       \deg v_\beta\le K(M-\sigma)+2
\]
for large $h$. The last bound follows from \eqref{eq:short}.
Each factor of $m_0$ has a highest-degree term
with coefficient one and the factors use disjoint lists of
digits. Thus reduction preserves the degree. We will also
use $\deg m_0\le K(C-1)$ for an integer $C>M+4A+2$ and
sufficiently large $K$.
The constants in the first two bounds can be chosen independently
of $K$.

\Topic{tworeps}{Two representatives of the same expansions}
The following is the point where it matters that the bounds
on degrees and energies be independent of the digit parameter
except for an explicit factor of $K$.

Take $p$ larger than the fixed elimination
thresholds, the absolute value of the nonzero row determinant
and $|m_0(z_*)|$. All integer labels under consideration are
read as Witt vectors by the map $\Z\to W_s(\Fp)$ of
\Sref{wittlaws}. Use Witt variables $Z$
for the label coordinates and put $U=Z_0^P$ componentwise.
Write $\equiv$ for agreement through weight $P/2$ at every integer
label. It suffices to test the finitely many labels used below.
On such jets $U=\bar z+\xi_0^P\equiv\bar z$, so ordinary label
equalities hold at $U$. In expressions such as $X(Z)$ evaluate
digit polynomials in the Witt ring. Then $X(Z)_0^P=X(U)$.

For $f_\alpha=(\partial^{[\alpha]}f)(X(Z))$ in \eqref{eq:el},
the substitution degree bound and \eqref{eq:gain} give
\[
 \deg f_\alpha\le (1+\epsilon)AP
       \big(K(w_{\mu a}+w_{\mu b})+4\big)\le K(D_d-1)P
\]
when $A$ and then $K$ are large. We also have
\begin{equation}
           f_\alpha\equiv d_0(U)L_\alpha,\qquad
        \deg L_\alpha=O(KP),\qquad \text{energy}(L_\alpha)=O(P).
 \label{eq:quot}
\end{equation}
Indeed, for form $\nu$ use Lemma~\ref{diffcond} with
$G,Y,\Delta$, retain terms through $\Delta$-weight $P$, and
divide out $G_0^{b_\nu P}$ before substitution. Substitute the
three Witt ring expressions
\[
  g_\nu(Z),\qquad Y_\nu(Z),\qquad
         M_\nu(X(Z))-g_\nu(Z)^{e_\nu}Y_\nu(Z)
\]
and the unchanged complementary coordinate. The last difference
vanishes at each label and its slot $i$ has index at least $p^i$.
The discarded terms have index greater than $P$. The quotient
before substitution has degree and energy $O(P)$, and each
substitution uses a ring polynomial of degree $O(K)$. Denoting
the resulting quotient by $L_{\alpha\nu}$ gives
$f_\alpha\equiv g_\nu(U)^{b_\nu}L_{\alpha\nu}$.
Combine these congruences by the B\'ezout identity at $U$ to
obtain \eqref{eq:quot} with $L_\alpha=\sum q_\nu(U)L_{\alpha\nu}$.

\entry{First case}
If any $f_\alpha$ is nonzero at $z_*$, take
$F_a=t(U)f_\alpha$ and $F_b=m_0(U)L_\alpha$.
Then $F_a\equiv F_b$, both are nonzero at the target, the first
degree is at most $K(D_0-1)P$, and the second has the required
factor. We still need the case where all derivatives vanish at
the chosen target.

\entry{Second case}

Assume now that all tested derivatives vanish at the target.
Write $B_{\rm el}(Y)=\sum_\beta\lambda_\beta Y^\beta$.
Choose a row of
\eqref{eq:short} whose dot product with $\lambda$ is nonzero
modulo $p$, possible by the determinant condition. Write
$V=\sum\lambda_\beta v_\beta$ and $W=\sum\lambda_\beta w'_\beta$
for that row. The equation on jets gives
\[
 d_0(U)V(U)-m_0(U)W(U)
 \equiv \sum_\alpha T_\alpha f_\alpha,\qquad
 T_\alpha=d_0(U)u(U) R_\alpha(X(Z)).
\]
Separate the terms in each multiplier according to the base slot
of $\theta$, writing
\[
 T_\alpha=A_\alpha+t(U)C_\alpha,\quad
      t(U)=\theta_0^{KMP},\qquad \deg_{\theta_0}A_\alpha<KMP .
\]
Before digit substitution the weighted degrees are at most
$C'P$ for $C'$ depending only on $s,A,L$. The form substitutions
have ring degree at most $16$, and division by a base power
and truncation only decrease monomial bounds. Thus energy is
at most $(s-1)C'P$. Digit substitution has ring degree $O(K)$
and does not increase energy by \Sref{wittlaws}. This gives
degree $O(KP)$ and energy $O(P)$ for the multipliers.

With $\theta$ fixed, $X(Z)$ is Witt linear in the other digits
and $d_0(U)u(U)$ has degree at most $(1+\sum b_\nu)P$ in them.
These digits therefore cost $O(P)$ in degree, as do the positive
slots of $\theta$ by the energy bound. Hence
$\deg A_\alpha\le KMP+O(P)$.

Now take
\[
 F_a=d_0(U)V(U)-\sum_\alpha A_\alpha f_\alpha,\qquad
 F_b=m_0(U)\left(W(U)+\sum_\alpha C_\alpha L_\alpha\right).
\]
Use \eqref{eq:quot} to see $F_a\equiv F_b$. The subtracted
terms vanish at the target, so the common value is nonzero. The
first term of $F_a$ has degree at most $K(D_0-\sigma)P+O(P)$,
and all other terms have degree at most $K(D_0-1)P+O(P)$.
Hence in both cases, with fixed $\delta=\sigma/2$ and some
fixed integer $C>M+4A+2$ independent of $K$,
\begin{gather*}
 F_a\equiv F_b,\quad F_a(z_*)\ne0,\quad m_0(U)\mid F_b,\qquad
                     \deg F_a\le K(D_0-\delta)P,\\
 \deg F_a,\deg F_b\le CKP,\qquad
       \text{energies of } F_a,F_b\le CP .
\end{gather*}
Degree and energy use maxima over monomials, also for internally
long lists. One $C$ works for all twelve contact exponents.
The labels, bounds and equations are independent of $p$. The same
identities apply at every helper label below for all sufficiently
large $p$.

\Sec{probes}{Matrices from the two representatives}{Probes and helpers}

\Topic{choices2}{Numerical choices}
We pass from equal jets to the integral data of \Sref{specmatrix}.
Here and in the transport estimates, an exponential such as
$e^{-10X}$ uses Euler's number. The small integer contact
exponent occurs only in the label equations.

The constants through $C,\delta$ are independent of $K$. Fix
small positive rational $\rho,\zeta$ with
\[
  \rho<1/4,\qquad 3\rho C<\delta/16,\qquad
                   2(C+1)\zeta<\delta/16 .
\]

Set $C_*=C+4$, $c_*=10^{-4}$ and fix
\[
 \gamma=\frac{c_*}{4C_*},\qquad
 a_0=\tfrac14\min(1,\rho\gamma),\qquad L_0=4s^2,\qquad
 W_0=\binom{s+2}{3},\qquad \beta_0=a_0/L_0,
\]
\[
 C_{\rm dim}=(2L_0/a_0)^{W_0},\quad
 \kappa=10^4/\beta_0,\quad\lambda_0=1/(128sW_0),\quad
 r_0'=1+1/(8s).
\]
Let $C_{\rm mask}$ be the least nonnegative integer power of
$r_0'$ satisfying $\lambda_0 C_{\rm mask}\ge\kappa+1$.
These are the fixed parameters of Theorem~\ref{forbid}.
Take $B$ sufficiently large, then $K$ sufficiently large with
$2/K<\delta/16$. Take a standard power of two $Q\ge\max(2,C_1K)$
and a sufficiently large standard multiple $n$ of $Q^2$ and $2^Q$.
Write $X=nB$ in the estimates below. All requirements on these
parameters will be inequalities eventual in this order.

\entry{Height and simulation}
Use
\[
  H'=(C+1)h,\quad T=H',\quad
  J=\lfloor\rho T\rfloor,\quad j_0=\lfloor J/2\rfloor,\quad
  d_a=D_0-\delta/2,\quad d_b=C .
\]
Thus $H'$ is integral and $H'/H=(C+1)/\log2$
is between $C+1$ and $2(C+1)$. Use simulation precision
$b_{\rm sim}=\lfloor\chi T\rfloor$ with a fixed rational
$e^{-10X}<\chi<2e^{-10X}$. Write
\[
      q=\left\lfloor T/(\gamma n)\right\rfloor,\qquad Z_H=TH' .
\]
Then $q$ exceeds every standard integer and
$\gamma nq\le T\le 2\gamma nq$. Only $h$,
the actual input and data computed from them vary. In particular
the $d_a$ used here is an explicitly computed rational, bounded
away from zero.

\Topic{probematrices}{Two row blocks at the target}
In ordinary variables $Z'$ put
\[
 h_a=1,\quad h_b=m_0^{T-2J},\qquad
        L_i=\lceil Kd_iT\rceil+J-\deg h_i\quad(i=a,b).
\]
Since $\deg m_0\le K(C-1)$, both $L_i\ge J$. For each label $z$
define two integral matrices $S_{z,i}$, each zero on the opposite
row block, by
\[
   S_{z,i}[(i,I),R]=[v^R]\big(h_i(z+v)(z+v)^I\big),
               \qquad |I|\le L_i,\quad |R|\le J.
\]
Use ordinary translation here. Restrict at $z_*$ to $|R|\le j_0$
to obtain $S_1,S_2$, of disjoint row supports. Both have full
column rank. Translated monomials span the indicated quotient,
and multiplication by $h_i$ is invertible there over $\Q$ because
its target constant term is nonzero.

With $f=f_{\rm lab}$, the row count $r_0$ and restricted column
count $d$ satisfy
\[
 r_0=\sum_{i=a,b}\binom{L_i+f}{f},\qquad d=\binom{j_0+f}{f},
 \qquad\log r_0\le H',\qquad\log(r_0/d)\le n .
\]
Indeed $j_0\ge\rho T/3$ for large $h$, $L_i=O_K(T)$, and
$f\le Q$. Compare corresponding factors in the binomial products.
The ratio bound can therefore be met by choosing $n$ before $h$.

\entry{Norms}
The sum of absolute coefficients of $m_0$ is bounded in terms
of $K$ since the number of digits is bounded. Expansion of the
translations gives, with maximum entry norm,
\[
   \log^+\|S_{z,i}\|_\infty
      \le T(Kd_i+1)\log^+\|z\|_\infty+O_K(T).
\]
At the target $\log\theta\le H/K+1$, so $\log\|S_i\|_\infty$
is at most $3TH'$ for either probe and the first costs
at most $(d_a+2/K)TH$ for large $h$. Each entry of $S_2$ contains
the factor $m_0(z_*)^{T-3J}$ since at most $j_0$ of its copies
can contribute a nonconstant term. Taking the first probe at
infinity and the second at every finite prime gives
\[
 \sum_v\min_i\log\|S_i\|_v
   \le TH\big(d_a+2/K-(1-3\rho)D_0+O(1/H)\big)
   \le-\zeta TH'.
\]
The last inequality uses $D_0\le C$ and the strict choices of
$\rho,\zeta,K$. The finite-prime saving is just the product
formula for the single nonzero integer $m_0(z_*)$.

\Topic{helpers}{Lifting the helper labels}
Choose a fixed integer number of primes between $e^{900X}$ and
$e^{999X}$ in cardinality, with
\[
        e^{-400X}H'\le\log\ell\le e^{-399X}H'
\]
and none dividing $g_1g_2g_3$. For example take a fixed count
strictly between $e^{901X}$ and $2e^{901X}$. At most a fixed
number are excluded by $\sum\log g_\nu\le3H$.

For this purpose let $l$ be an arbitrary sufficiently large integer. Write $P(l)$ for the product of primes at most $l$. On a
dyadic interval $(m,2m]$ each prime divides $\binom{2m}{m}$,
so $P(l)\le2^{4l}$ by rounding up and multiplying over dyadic
intervals. If there were no prime in $(l,16l]$, then
$\binom{16l}{8l}\le(16l)^{\lceil\sqrt{16l}\rceil}P(l)$.
Indeed for each prime the valuation is at most the number of its
powers at most $16l$ by the floor formula for factorials. Powers
above the first are possible only for the small primes. This is
incompatible with $2^{16l}/(16l+1)$ for large $l$. Apply this
argument to consecutive intervals of ratio sixteen strictly
inside the helper range.

Use integer powers of two with a fixed rational multiple of
$H'$ in the exponent, rounded down, to start the intervals.
Their total permitted log length exceeds every standard integer.
Thus we obtain the stated number of primes in $\MM$ after
exclusions. At all of them $b_{\rm sim}\log\ell\ge
e^{-410X}Z_H/2$.

Fix a simulation prime $\ell$. Lift each $g_\nu$ to a positive
integer with its prescribed residue modulo $\ell^s$, also requiring
residue one modulo the product of the earlier lifts. Use the Chinese
remainder theorem, since the lifts are units modulo $\ell$. Lift
both coordinates of $X_*$ to multiples of the fifteenth power
of the product of the new $g_\nu$. All three quotients $Y_\nu$
then exist and have the correct residues. The complementary
products $P_\nu=\prod_{\mu\ne\nu}g_\mu^{b_\mu}$ of the lifted
entries have gcd one. Choose a B\'ezout vector $c_\nu$ for them.
For small residue representatives $q_\nu^0$ of the target
coefficients take the lifts
\[
          q_\nu^0+\left(1-\sum_\mu P_\mu q_\mu^0\right)c_\nu .
\]
This preserves the residues and makes the equality exact. Lift
$\theta$, each row scalar $u$ and the $w'_\beta$ to small
representatives and define $v_\beta$ by the row equation. Finally
lift all digits above the units digit arbitrarily to small
representatives, setting each units digit to give its desired
entry. These operations produce an integer label
$z_\ell\equiv z_*\bmod\ell^s$, with
$\log^+\|z_\ell\|_\infty=O_K(\log\ell)$. Indeed all moduli
can be multiplied, two-term B\'ezout coefficients are bounded
by their inputs, and there are only fixed powers and a bounded
number of products independently of $n$.

\entry{Column translation}
For $|R|\le J$ and $|\alpha|\le j_0$ use the least nonnegative
residue modulo $\ell^{b_{\rm sim}}$ of
\[
        \binom{R}{\alpha}(z_*-z_\ell)^{R-\alpha}
\]
as the entry of $M_\ell$, with zero unless $R\ge\alpha$.
Then
\[
       D_\ell=(S_{z_\ell,a}-S_{z_\ell,b})M_\ell
           \equiv S_1-S_2\pmod{\ell^{b_{\rm sim}}}.
\]
Indeed the omitted Taylor terms have order at least
$s(J+1-j_0)$ in $\ell$, greater than $b_{\rm sim}$.
The norm estimate gives $\log^+\|D_\ell\|_\infty=O_K(T\log\ell)$.
By enlarging $n$ before choosing $h$ these bounds are at most
$e^{-390X}H'$ for the label log and
$e^{-150X}TH'$ for the probe log.
There is no dependence on the certificate prime. This is the
one-helper case of the simulation of \Vo, \S7.5.

\Topic{certificate}{A polynomial decoder before splitting into channels}

We use the polynomial representatives of \Sref{tworeps} to make
a matrix $G_{\rm cert}$ with $d$ rows and $r_0$ columns in
the Witt slot polynomial ring over $\Fp$. Its degree
will be at most $C_*TP$. For each label, congruence in the
following display means equality of jets through $\rho TP$
in the Witt increment at the indicated label.
\begin{equation}\label{certificate-eq}
    G_{\rm cert}S_1\equiv I_d \quad(z_*),\qquad
    G_{\rm cert}D_\ell\equiv0 \quad(z_\ell).
\end{equation}
The same matrix must work at all labels.

First replace $F_a,F_b$ by
\[
  \Phi_b=F_b^T,\qquad
  \Phi_a=\sum_{j=0}^{\lfloor2\rho T\rfloor}
               \binom Tj F_a^{T-j}(F_b-F_a)^j .
\]
The omitted terms have index greater than $\rho TP$ at each label,
since $F_b-F_a$ has index greater than $P/2$. Both energies
are at most $CTP$ and their degrees at most $Kd_iTP$ in block
$i$, using $2\rho C<\delta/2$. Also $m_0(U)^T\mid\Phi_b$.

\entry{Two independent increments}
Work on the product of Witt jets through $\rho TP$ in $\xi$
and ordinary jets through $J$ in $v$, at $Z=z+\xi$ in the Witt
ring and $Z'=\bar z+v$ in ordinary slots. Separate each polynomial
into terms $m(Z)Q_0(U)$ by dividing base exponents by $P$ with
remainder, first setting aside and then restoring the factor
$m_0(U)^T$ in $Q_0$ for block $b$. We have
$\deg m\le CTP+f(P-1)\le(C+1)TP$ by energy and $f<T$,
and $\deg Q_0\le Kd_iT$. Indeed the degree of the product
with the factor set aside is the sum of degrees, by multiplying
the top homogeneous parts in a polynomial domain. The energy of
that factor is zero, so extracting it does not change the energy
of a nonzero polynomial. In $m$, each positive slot costs its
weight or more in energy, and each base exponent is less than $P$.
Expand $Q_0(Z'+w)=\sum Q_\alpha(Z')w^\alpha$ and substitute
$w=U-Z'$, retaining only $|\alpha|\le2J$. Indeed on the product
jet $U-Z'=\xi_0^P-v$, allowing at most $J$ factors of each kind.
The resulting $\Psi_i$ have common product jets, nonzero constant
at the target, Witt degree at most $(C+2)TP$, ordinary degree
at most $Kd_iT$, and $h_i(Z')\mid\Psi_i$ since at most $2J$
factors were differentiated.

\entry{Pairing}
Let $\Omega$ be the common target jet. It is a unit by its constant.
Divide $v^\alpha$ by it in the finite jet ring for each $|\alpha|\le j_0$
and translate back to a polynomial $V_\alpha(Z,Z')$ by the two
subtractions from the target. Its two degree bounds are $\rho TP,J$. Here inversion uses
the finite geometric series since a positive-order element is
nilpotent in the product jet ring.
Set
\[
         G_{\rm cert}[\alpha,(i,I)]=[(Z')^I](V_\alpha\Psi_i/h_i).
\]
All coefficients are included since
$\deg_{Z'}(V_\alpha\Psi_i/h_i)\le J+Kd_iT-\deg h_i\le L_i$.
The Witt degree of the matrix is at most $C_*TP$. Multiplying by $S_{z,i}$ extracts
the ordinary coefficient of $V_\alpha\Psi_i$ at that label,
independent of the block on the required jets. At the target it
extracts the coefficient of $v^\alpha$.

This gives the first identity in \eqref{certificate-eq}.
At a helper the jet of $G_{\rm cert}(S_{z_\ell,a}-S_{z_\ell,b})$
vanishes, so it still vanishes on multiplication by the fixed
column map $M_\ell$. This proves the second identity.

\Sec{polar}{Splitting the test into channels}{Channel spaces}

Over $k=\Fp$ we need \eqref{certificate-eq} for unrelated
increments in $n$ channels. The test may depend on $p$, while
the rational matrices transporting it must be fixed in advance.

\Topic{extmap}{The translation identity}

For a length-$f$ label, use all $2^f$ sign rows equally often
in $A_0$, possible since $2^Q\mid n$. This removes the need
for a small sample space. For its rows $a_i$, expansion gives
\[
 \sum (a_i v)^2=n\|v\|^2,\qquad
 \sum(a_i v)^4=n(3\|v\|^4-2\sum v_j^4)\le3n\|v\|^4 .
\]
Thus for nonnegative weights of squared sum at most $c_*n$
one has $\sum\lambda_i(a_i v)^2\le\sqrt{3c_*}\,n\|v\|^2$.
All the tests may be done over rational vectors.

\entry{The linear map}
We use the proof of \Ab, Lemmas 5.1--5.4. Through weighted
degree $D_1=\lfloor c_*nqP\rfloor$ there is a graded linear
map $\mathcal E$ extending polynomials on $f$ Witt variables into $n$ channel variables
with degree at most $sqP$ per channel, preserving constants, with
\[
          (\mathcal E f)(X+A_0 Z)=\mathcal E(f(\,\cdot+Z))(X).
\]
Consequently the jet identities persist even for arbitrary
increments at $A_0 z$. Take graded duals of polynomial spaces,
multiplying coefficient tests by dualizing Witt addition.
Write $R$ for the input algebra and $B_1$ for the channel algebra
modulo channel degrees above $sqP$. The pushforward makes $B_1$
a graded $R$-module. Freeness through degree $D_1$ suffices.
Project to the summand generated by $1$ in this range. Its
transpose gives the extension, since $R$-linearity tested on
each coefficient of the translating variable gives the equation.
All algebras can be truncated above the degrees tested.

More precisely, a homogeneous basis through $D_1$ means a list
of homogeneous vectors $v_i$ such that in degree $a\le D_1$
the map $\bigoplus_i R_{a-\deg v_i}\to(B_1)_a$ given by
multiplication by the respective $v_i$ and addition is an isomorphism.
Negative degrees mean the zero space. We choose $1$ in degree zero.
The channel caps are ideals in the dual multiplication by homogeneity
of Witt addition. All bases, including monomial coefficient tests,
can be coded by finite lists in $\MM$.

\entry{Two triangular changes}
We reduce freeness to a calculation with linear forms by ordering
the coefficient tests within each weight. Write down, in order,
the energy of the tested monomial and the sum of the base-$p$
digits of its exponents. Order these pairs lexicographically.
In multiplication and in the map from the input to the channels,
only terms at or above the input pair (added for products) occur.

Indeed, in an output slot $i$ of Witt addition or of the sign
map, the linear part uses slot $i$ and every other term uses
earlier slots, of energy at most $(i-1)p^i$. Dualizing reverses
this direction. At equal energy the calculation is therefore
that of independent additive slots. In one such slot coefficient
tests multiply by
\[
                  e_a e_b=\binom{a+b}{a}e_{a+b}.
\]
Comparing coefficients in the Frobenius expansion of $(1+z)^{a+b}$
shows that a carry gives zero. The generators $e_{p^u}$ have
$p$th powers zero and a product according to the digits gives
the corresponding test times the product of digit factorials.
Thus nonzero products add digit sums. Under the sign map a
generator in input $j$ has terms of digit sum one precisely
$\sum_i a_{ij}e_{i,p^u}$ in the matching slot, since
$a_{ij}^{p^u}=a_{ij}$. All other terms at that energy have
larger digit sum. The channel caps merely discard tests.

It suffices to prove freeness for the resulting linear forms
in these truncated polynomial algebras. To see this, choose a
basis in that calculation homogeneous in both additional gradings.
This is possible once freeness is known. Take homogeneous lifts
of a basis modulo the positive input degrees. They generate by
degree induction, and freeness gives the dimension count making
the maps square in each degree through $D_1$. Now use the very
same vectors in the coefficient bases of the Witt problem. The
matrix of products in each degree is block triangular in the
ordered pairs, with the invertible blocks of the linear calculation
on its diagonal. This proves the reduction by finite row operations.

\Topic{cap}{Freeness for the linear forms}
Take $p>\max(sq,c_*nq)$. For slot $j$ the largest digit generator
that can enter has weight $P$, since the next would have weight
$pP$. The lesser digits in that slot contribute at most $P-p^j$
when all their exponents are $p-1$. Temporarily impose the
additional relations $x_i^q=0$ on the weight-$P$ digit of each
slot in each channel $i$. With these relations the separate caps
already imply the channel degree bound $sqP$.

To recover the original channel algebra we can filter the kernel
of imposing these relations by degree tails, in one channel at a
time. This kernel starts at $qP$. Each fixed-degree quotient of
it is annihilated by all positive degree actions in that channel.
Filtering the product gives pieces consisting of shifted copies
of the capped products on surviving rows $I$. Through $D_1$ at
most $c_*n$ rows can have been deleted. If the submodule and the
quotient have bases through the cutoff, a basis for the former
and lifts of one for the latter give a basis of the middle module
there. Reduce a relation modulo the submodule to see independence,
and subtract lifts for generation. This argument iterates over
the coded filtration.

On the surviving rows the lower digits give free modules by
completing the columns of the restricted $A_0$ to a basis. Indeed
the bound of \Sref{extmap} for the deleted-row indicator proves
independence over $\Q$, which persists by a nonzero minor. Changes
of basis preserve the $p$th-power ideal. For the remaining digit
in each slot we verify freeness separately.

\entry{The top digit over the rationals}
On a surviving row set $I$ put $S=\Q[x_i:i\in I]/(x_i^q)$
and $E_j=\sum_{i\in I}a_{ij}x_i$. Through total degree
$\lfloor c_*nq\rfloor$ no input $p$th-power relation is active.
Use the finite Koszul differential $\partial=\sum E_j\iota_j$
on $S\otimes\bigwedge\Q^f$ with $\iota_j$ signed deletion.
Give $x^d$ squared norm $\prod_i d_i!(q-1)!/(q-1-d_i)!$ and
make the monomials orthogonal. The adjoint of $x_i$ lowers $d_i$
with coefficient $d_i(q-d_i)$, so
\[
 \partial\partial^*+\partial^*\partial
  =\sum_j E_j E_j^*+\sum_{l,j}[E_l^*,E_j]\,\iota_l^*\iota_j .
\]
On each monomial the matrix of commutators is
$\sum_{i\in I}(q-1-2d_i)a_i^{\rm t}a_i$.
Apply the moment bound to the missing row indicator and to $d_i/q$,
whose squares sum to at most $c_*n$. This gives a lower bound
$n(q-1)(1-5\sqrt{3c_*})I_f>0$. In positive exterior degree $r$
the sum of the squared deletion norms is $r$ times the squared
norm. Thus no nonzero cycle orthogonal to the boundaries exists.
This uses rational orthogonal projection by row operations.

In total degree $j$ the term of exterior degree $i$ has internal
degree $j-i$. Exactness gives
\[
  \dim(S/(E))_j=\sum_i(-1)^i\binom fi\dim S_{j-i}.
\]
Thus through the cutoff, multiplying the quotient dimension
series by $(1-z)^{-f}$ recovers that of $S$. Homogeneous
quotient lifts generate, hence freely by this count. Products of
bases give the required freeness. In the positivity estimate
we used $(q-1)+2q\le5(q-1)$ for $q\ge2$ to cover the missing
rows and occupied degrees, as in \Ab, \S5.5. The rational
matrices are fixed before $p$. Bounding the numerators and
denominators of their nonzero minors gives one threshold for
all $I$, even for an internally long list. Now apply the
triangular argument of \Sref{extmap}.

Apply $\mathcal E$ entrywise to $G_{\rm cert}$. The degree fits since
\[
     C_*TP\le 2C_*\gamma n q P\le c_* n q P .
\]
The translation identity follows by testing separately the
coefficient in $X$ and that in $Z$ in the module projection.
In particular, at each fixed integer label $z$, agreement through weight
$\rho TP$ is preserved at $A_0z$ for arbitrary channel increments,
since $\mathcal E$ is graded and preserves constants. Integer
combinations in $A_0z$ can equally be taken in $\MM$ and then
reduced to the Witt ring.

\Topic{pack}{Coefficient tests in the unitriangular group}
The masks in \Sref{specmatrix} will be upper unitriangular matrices
of order $s+1$ over $\Z$. Act on a channel by their images over
$W_s(k)$. We describe the space and the sections before choosing
the finite lists of masks.

Call $j-i$ the step of an entry $(i,j)$ above the diagonal. In
slot $u$ at step $w$ use the small weight $p^u$ for increments
and the graded weight $wp^u$ for polynomials. Let $H_0$ here be
the subgroup of matrices whose first $w$ slots vanish at every
step $w$. Closure follows from the pure-slot product rule of
\Sref{wittlaws} and the finite triangular inverse formula. In a
normal matrix only those first $w$ slots may be nonzero.
Any matrix $g$ in the group factors uniquely as $N(g)h_0$, with
$N(g)$ normal and $h_0\in H_0$. Subtract the cross terms of
smaller steps in increasing order and separate the first $w$
slots from the others. These disjoint slot vectors have no carry
between them, by their pure-slot expansion. In particular
$N(gh)=N(g)$ for $h\in H_0$ and $N(gN(g'))=N(gg')$.

Matrix multiplication and normalization respect graded degree.
In fact each product along a path has steps summing to the
output step and Witt multiplication is bihomogeneous in each
slot weight. The same homogeneity holds for the subtraction and
separation in normalization. There are exactly
$\sum_{w=1}^s w(s+1-w)=W_0$ normal slots.

Let $V$ be the dual space of polynomials of graded degree at most
$L_0qP$ on the normal slots. At a mask $g$ define the packet
$B_g(\alpha)$ to be the subspace of $V$ spanned by the tests
\[
        f\ \longmapsto\ [\Delta^I] f(N(g\Delta)),
                 \qquad \text{small weight}(I)\le\alpha qP,
\]
where $\Delta$ is a normal increment at the identity, with
indeterminates above the diagonal. The same span results from
allowing full increments. Indeed $N(\Delta)$ can be substituted
without changing the value. In a slot $u$ its monomials have
minimum small weight $p^u$, by the Witt increment rule and
induction on step. Conversely specialize the extra variables to
zero. Conjugation of a full increment by a constant is linear in
the matrix increments over the Witt ring and has the same minimum
property. Thus $B_{gh}(\alpha)=B_g(\alpha)$ for $h\in H_0$, by
conjugation and its inverse. Left translations act on $V$ by the
dual action on coefficient tests and translate the packets.

Let $\pi$ restrict a functional to the $b$ monomials of small
weight at most $a_0qP$. They all occur since $sa_0<L_0$.
Under fixed left translation a monomial is itself plus terms of
smaller graded degree. This follows by homogeneity with the
translating entries treated as variables first, then setting them
to the identity to read the top part. Thus the matching square
matrix of coefficient tests in the packet and these monomials
is triangular with diagonal one. It follows that
$\pi:B_g(a_0)\to k^b$ is an isomorphism. Use the inverse as
the section $F_g$.

\entry{Counting the monomials}
For integer weights $c_i>0$ the number $N(R)$ of nonnegative
lists with $\sum c_i x_i\le R$ satisfies
\[
  \frac{R^d}{d!}\le N(R)\prod_{i=1}^d c_i
                \le\frac{(R+\sum_i c_i)^d}{d!}.
\]
Adjoin residues $0\le r_i<c_i$ and count the vectors
$y_i=c_ix_i+r_i$. They include all lists of sum at most $R$
and lie among those of sum at most $R+\sum c_i-d$.
The bounds follow from the binomial count of weak compositions.
Apply this with $d=W_0$ slots and small weights summing to at most
$W_0 P$. The graded cutoff implies a small-weight cutoff with
the same numerical bound. Use $q>W_0/L_0$. Then
\[
   d_V/b\le C_{\rm dim},\qquad
   \dim B_g(a_0+\sigma)/b\le
                     (1+(\sigma+W_0/q)/a_0)^{W_0}.
\]
Here $d_V=\dim V\le(L_0qP+1)^{W_0}$. Thus $d_V,b$ are bounded
by $p^{D'}$ with $D'=sW_0$ since $p>L_0q+1$.

\Topic{decoding}{The decoder for a list of output masks}
Let $y_{ij}=(A_0z_i)_j$, where $i$ ranges over the target and
the helpers. Write $\tau_{ij}$ for the matrix inserting this
integer in the central entry $(1,s+1)$ of the identity. Use
$F_\alpha$ at an input mask $\alpha$ and $F_{\tau_{ij}\delta}$
at an output mask $\delta$ in channel $j$. For any output list
$\delta_1,\ldots,\delta_n$, take $\mathcal E G_{\rm cert}$ and
in channel $j$ substitute the central entry of
$N(\delta_j^{-1}L_j)$, for a normal matrix variable $L_j$.
Call the resulting matrix $G_\delta$. At
$L_j=N(\tau_{ij}\delta_j\Delta_j)$ the substituted entry is
the Witt sum of $y_{ij}$ and the central entry of $N(\Delta_j)$,
by centrality and the normal form identities. For normal
increments this is the central translation with a free increment.

For each product $M$ of the monomials defining the coordinates
of $\pi^{\otimes n}$ use $\langle v,M G_\delta\rangle$ on the
row index, pairing each entry with $v\in V^{\otimes n}$. More
explicitly, the $M$-component of the answer on $v\otimes x'$
is this $d$ by $r_0$ matrix applied to $x'\in k^{r_0}$. This
defines $\operatorname{Dec}_\delta$. Each channel uses graded
degree at most $(s^2+sa_0)qP\le L_0qP$.

Every functional of $V$ is a combination of increment tests at
any one mask through small weight $L_0qP$ by invertibility of
translation and domination by graded degree. With at most
$\beta_0 n$ unrestricted channels, the others in the prescribed
packets, the combined weight needed is at most
\[
           (a_0+\beta_0L_0)nqP=2a_0nqP<\rho TP .
\]
Thus \eqref{certificate-eq} applied after the extension and
substitution kills the helper products and gives the identity
times $M$ at the target. Multiplying by $M$ cannot decrease
the order of an error in the increment variables. This proves
\eqref{decoder} exactly, including its quantifier over the
unrestricted factors.

\Topic{shortline}{Lowering the degree along one line}
For a first-superdiagonal move $e(t)=I+tE_{i,i+1}$, the packet
at $ge(t)$ depends only on the base of $t$, by right invariance.
Fix $t\in k$ and a desired vector in $B_{ge([t])}(a_0)$.
Take its linear combination of increment tests at $ge([Y])$
with the same constant coefficients. This gives a vector
polynomial $v(Y)$ of degree at most $L_0qP$, by graded
homogeneity, with the prescribed value at $t$.

For $x\in k$, the coefficient of order $d'$ at $x$ belongs to
$B_{ge([x])}(a_0+d'/(qP))$. Indeed
$e([x+u])=e([x])e([u])h_u$ with $h_u\in H_0$ since the first
slot agrees. Conjugate the increment by $h_u$ before discarding
its right factor. Give $u$ weight one. Conjugation preserves the
minimum increment weight even with coefficients polynomial in $u$,
and the subsequent multiplication by $e([u])$ preserves the lower
bounds in the joint weights. Extracting order $d'$ therefore
adds at most $d'$ to the tested weight.

Put $A(Y)=(Y-t)^{P-1}v(Y)$ and
\[
             w(Y)=\sum_{h\ge0}[Y^{hP+P-1}]A(Y)\cdot Y^h .
\]
For $x\in k$ one has
\[
             [u^h]w(x+u)=[u^{hP+P-1}]A(x+u).
\]
Indeed a monomial of exponent $k'P+r$, $0\le r<P$, can
contribute on the right only when $r=P-1$ since
$(x+u)^P=x+u^P$. Thus $\deg w\le L_0q$, $w(t)=v(t)$, and
its order-$h$ coefficient at $x$ belongs to
$B_{ge([x])}(a_0+(h+1)/q)$. This is the extraction in
\Ab, Lemma 7.2. The resulting degree bound is independent of
the residue prime.

\Sec{transport}{Rational matrices for the channel translations}{Rational transports}

Following \Vo, \S4, we construct the rational $R_{ij}$ of
\Sref{specmatrix} before choosing $p$. We need \eqref{errsplit}
at all sufficiently large $p$ and a joint height bound for the
helpers.

\Topic{leakage}{Transport between two lists of masks}
For a list $\mathcal A$ of $D_0'$ masks use the direct sum of
the corresponding spaces $B_g(a_0)$ inside $k^{D_0'}\otimes V$.
Write $F_{\mathcal A}$ for the block diagonal list of sections.
For transport by an invertible rational matrix $R$ from $\mathcal A$
to a list $\mathcal C$ of the same length, set
\[
  \Delta(R)=(R\otimes I_V)F_{\mathcal A}
               -F_{\mathcal C}(R\otimes I_b),\qquad
  \operatorname{leak}(R)=\frac{\rank\Delta(R)}{D_0'b}.
\]
The rank is after reduction. For any fixed coded list of
nonsingular rational matrices, exceed the numerators and
denominators of the entries and nonzero determinants. This
preserves invertibility simultaneously throughout the list.

The complementary fraction $1-\operatorname{leak}(R)$ is the
dimension, divided by $D_0'b$, of the intersection of the
transported input space with the output space. Indeed projection
by $I\otimes\pi$ fixes the unique possible output coordinates.
Thus leakage is invariant under reversal by the inverse and under
simultaneous left translation of the masks, since the spaces are
equivariant even if the sections need not be. On direct sums
leakage averages with weights proportional to list lengths. It is
subadditive under composition, by
\begin{equation}\label{composition}
   \Delta(SR)=(S\otimes I_V)\Delta(R)+\Delta(S)(R\otimes I_b).
\end{equation}

For heights of products, at the real place use the maximum absolute
row sum, and at finite places the maximum entry norm. For a family
take the maximum of these norms at each place, then sum their
positive logarithms. We call this the joint row height. It bounds
$h(\cdot)$ of \Sref{specmatrix}, is subadditive on products, and
is unaffected by repeating blocks or permuting lists. Permutations
themselves cost zero in height. A permutation matching two lists
except on a fraction $\eta'$ has leakage at most $\eta'$ by the
intersection formula.

\Topic{sample}{Interpolation on a first-superdiagonal line}
Take a positive rational $\sigma$ with
$W_0/q\le\sigma\le\min(1/4,a_0/(2W_0))$ and put
\[
   \nu=\lfloor\sigma q\rfloor,\qquad
   m=\lceil L_0q/(\sigma\nu)\rceil .
\]
In this section $m$ counts interpolation nodes. Sample polynomials
of degree below $m\nu$ in ordinary Taylor coordinates at
$0,\ldots,m-1$ through order $\nu-1$. The inverse exists by the
Chinese remainder theorem for these relatively prime powers of
linear factors. It exists after reduction at primes greater than
$m$ as well. Translation $f(Y)\mapsto f(Y+t)$ by an integer
$t$ in sample coordinates gives a rational matrix $R_t$.
Its input and output lists consist of $ge(j)$ and $ge(t+j)$,
respectively, $0\le j<m$, repeated for the $\nu$ orders.
These masks reduce to those used in \Sref{shortline}, by right
invariance for equal base slots.

Use $r=\lceil L_0q/\nu\rceil$ reserved nodes. On the other
nodes take scalar Hermite polynomials of degree below
$(m-r)\nu$ realizing each coordinate separately. For
each nonreserved node and order multiply its scalar
polynomial by a vector polynomial of \Sref{shortline} for each
basis element of the packet at that node. The products
have degree below $m\nu$. At the other nonreserved nodes
all the low coefficients vanish. At the selected node
the prescribed order has the basis vector as coefficient,
all lower ones being zero. These $(m-r)\nu b$ samples
are independent. At input and output they belong to the
packet sums enlarged by $\sigma$ by the product rule and
the order bound of \Sref{shortline}.

Intersect this subspace first with the original input
packets and then with the inverse image of the original
output packets. Each step costs at most $m\nu$ times
the largest dimension increase per packet. Such an
intersection controls the discrepancy kernel because
$\pi$ fixes the unique possible coordinates at the output.
Now $r/m\le2\sigma$ and the increase relative to $b$
is at most
\[
  (1+2\sigma/a_0)^{W_0}-1\le 4W_0\sigma/a_0,
\]
by the binomial theorem and $2W_0\sigma/a_0\le1$.
This gives leakage at most $(2+8W_0/a_0)\sigma$.

\entry{Correction at a simulation prime}

At the helper for $\ell$, an old shift $t_*$ can be
replaced by $t\equiv t_*\bmod\ell$ using the corrected
operator
\[
  \widetilde R_t=\sum_{u<b_{\rm sim}}c_u[Z^u]R_{t+Z},
  \qquad 0\le c_u<\ell^{b_{\rm sim}},\quad
  c_u\equiv(t_*-t)^u\bmod\ell^{b_{\rm sim}} .
\]
Its polynomial entries are integral at every simulation
prime by the node bounds below. In monomial coordinates it
is triangular with diagonal one, since $c_0=1$ and every
positive derivative lowers degree. The congruence with
$R_{t_*}$ uses only Taylor expansion. At fixed node and
order $h_0$, the coefficient of order $u$ in the shift
has row $\binom{h_0+u}u$ times the row of order $h_0+u$
if the latter is below $\nu$. The output section is constant
at this node. The identical row relation therefore holds
in the discrepancy matrix. Only $b_{\rm sim}$ orders
per node may escape the original row span. The added
leakage is at most
\[
     C_{\rm dim} b_{\rm sim}/\nu
           \le 8 C_{\rm dim} n e^{-9X}\le e^{-8X}
\]
on the corrected layers with $\sigma\ge e^{-X}$.
Here $q\ge T/(2\gamma n)$ and $\gamma<1$.

For a reverse layer, write the \emph{uncorrected} inverse
as a forward translation by $-t_*$. Use the same rule
with this signed shift and starting masks in the reverse
direction. This gives the required congruence and leakage
without a height estimate for the inverse of an already
corrected matrix.

\entry{A common denominator}
For fixed $m,\nu$ a common denominator for all Taylor coefficients
of the matrix polynomials divides $(m!)^{2\nu}$. In fact start
the inverse sample polynomials at node $j$ with
\[
              P_j(Y)=\prod_{i\ne j}\left(\frac{Y-i}{j-i}\right)^\nu .
\]
Multiply by the polynomial in $Y-j$ obtained by truncating
$U^d/P_j(j+U)$ below order $\nu$ for sample order $d$. One
factor $(m!)^\nu$ suffices for $P_j$, since
$j!(m-1-j)!$ divides $m!$. A second clears the truncated
inverse by the negative binomial expansion, each term of order
$h$ using $h$ factors of divisors of $m!$ in the denominator.
The absolute coefficient sum of the truncated inverse in $U$
is at most $2^{O(m\nu)}$ by comparison with the initial
coefficients of $(1-U)^{-(m-1)\nu}$. Consequently substitution at
$j'+t+U+Z$ and row summation, for all shifts $|t|\le S$, give
joint row height
\[
                 O(m\nu\log(2+m+S)).
\]
For corrected shifts add at most
$b_{\rm sim} e^{-399X}H'+\log(1+b_{\rm sim})$ from the integer
coefficients $c_u$ and their number. The same denominator works
for any number of blocks and primes with common $m,\nu$. In
particular, the height cost does not scale with the number of
helpers. This is the estimate needed from \Vo, Lemma 4.2.

\Topic{path}{Expansion from one mask box to another}
For a positive scale $L$ let $\mathcal X_L$ be the box of integer
masks with each step-$w$ entry of absolute value at most $e^{wL}$.
Use the uniform law $\mu_L$. Each law below is an exact rational
frequency list. We can repeat lists to a common length and match
equal values by pairing their occurrences in order. Complete any
partial matching by a permutation on the residual indices.

We have $\log\#\mathcal X_L\le W_0L+s^2\log3$. Under left or
right multiplication by a fixed matrix with entries bounded by
$\xi e^{wL}$ above the diagonal, the fraction leaving the box is
at most $2s^3\xi$. Each entry moves by at most $s\xi e^{wL}$
by triangular multiplication. Count the two boundary strips and
sum over entries, using that displacements are integers. The
points retained are matched injectively.

\entry{One expansion step}
Recall $r_0'=1+1/(8s)$. For independent uniform masks $g,u$ at
$L,r_0'L$, move $g$ to $gu$ then match the latter law to
$\mu_{r_0' L}$. By the strip bound this last cost is at most
$2s^3 e^{-L/(8s)}$. Express $u$ as a bounded word of first-step
moves with shifts of magnitude at most $\lceil e^{r_0'L}\rceil$.
Multiply the one-entry matrices in decreasing row order, expand
each entry in the indicated base and realize a product of $w$
integers by consecutive commutators, using
$[I+xE_{ij},I+yE_{jk}]=I+xyE_{ik}$ for $i<j<k$.
Each step-$w$ entry uses at most $w+1$ products of $w$ shifts
by its base expansion, padding by ones as needed. The commutator
length obeys $l_1=1$, $l_w=2l_{w-1}+2$. Therefore at most
$U_s=3s^3 2^s$ moves suffice, including padding by zero shifts.
For a prefix $F$ insert the interpolation offsets by matching
$gF$ with $gFe(j)$, and remove them after the move. Conjugation
by $F$ leaves total step $w-1$ on either side of the matrix
unit. Thus for $m\le3L_0 e^{L/16}$ the relative size of a
conjugated offset at every step is $O_s(e^{-13L/16})$.
Indeed $F,F^{-1}$ have step-$w$ entries of magnitude at most
$(2U_s)^we^{wr_0'L}$ by expanding their products. After division
by $e^{wL}$ the offset contributes an exponential with exponent
at most $(1/16-1+(s-1)/(8s))L$. Thus the two permutations
incur only the stated order of error. Insert between them a
full layer of the interpolation matrices, using the same node
indices for each move. Conditioning on $u$ justifies the offset
matchings. Conditioning on $g$ gives the final one.

\entry{Parameters along a path}
Take $L_-$ between $B/(2W_0)$ and $.55B/W_0$, and set
$L_+=C_{\rm mask}L_-$. The input and output mask lists
will use $\mathcal X_{L_-}$ and $\mathcal X_{L_+}$ respectively.
The cardinality bounds of \Sref{specmatrix} hold for large $B$.

Write $r_0'=1+1/(8s)$ and use
$L=L_*(r_0')^i$ on the relevant subinterval of the grid
with $L_*=L_-$ or $L_+$. These two starting scales are
standard, with $L_-\ge B/(2W_0)$ and
$\lambda_0 L_+/L_-\ge\kappa+1$. At an end scale
$L_{\rm end}\le20H'$ use rational tolerances between
\[
   e^{-L/32}+e^{-L_*/32}\sqrt{L/L_{\rm end}}+\eta
\]
and twice this expression, with $\eta=0$ except for
at most $O_s(X)$ corrected steps using $\eta=e^{-X}$.
The lower bound by a fixed positive multiple of
$(H')^{-1/2}$ and $q\ge T/(2\gamma n)$ ensure
$\sigma q\ge W_0$. The upper requirements for $\sigma$
hold for sufficiently large $B$ and then $n$.
The number of interpolation nodes is at most
$3L_0/\sigma^2=O_{B,s}(H')$, below every simulation
prime. These inequalities are uniform over the path.

The length of a path is at most a standard multiple of
$1+\log H'$. For every prefix and every fixed
$d_0>0$ among the exponents in the leakage estimates,
\[
  \sum_{L<L_{\rm end}}e^{-d_0L}\le 2e^{-d_0 L_*},\qquad
  \sum_{L<L_{\rm end}}\sqrt{L/L_{\rm end}}
      \le\frac{1}{\sqrt{r_0'}-1}.
\]
For the first inequality successive ratios are at most
$e^{-d_0(r_0'-1)L_*}<1/2$. For the second sum from
the end. These are geometric sums by induction on the
prefix length. In particular
$\sum L/\sigma\le e^{L_*/32}L_{\rm end}/(\sqrt{r_0'}-1)$.

Since $m\le3L_0/\sigma^2\le3L_0 e^{L/16}$ and
$m\nu\le3L_0q/\sigma$, the preceding estimates for one step
apply. Summing them gives for the uncorrected path in either
direction
\begin{equation}\label{pathcost}
 \begin{split}
 \operatorname{leak}
  &\le O_{s,a_0}\big(e^{-L_*/(32s)}+Xe^{-X}\big)
                                      \le e^{-L_*/(64s)},\\
 \text{joint row height}
  &\le O_s\big(e^{L_*/32}q L_{\rm end}\big).
 \end{split}
\end{equation}
The height uses $O_s(qL/\sigma)$ per step. The term $Xe^{-X}$
only occurs on paths of $O_s(X)$ steps with the extra tolerance.
First take $B$ large, then $n$ sufficiently large. This suffices
even when $L_*=L_+$, by keeping $C_{\rm mask}$ fixed.

For the length use the product of
$\#\mathcal X_L\#\mathcal X_{r_0'L}m\nu$ over the steps, or
the starting box size for a path of length zero. This supplies
independent uniform masks, nodes and orders at every step
by repetition. The log length is
$O_s(L_{\rm end}+\log^2 H')$, since $\sum L=O_s(L_{\rm end})$
and $\log(m\nu)\le3\log H'$ at each of $O_s(\log H')$ scales.
The geometric sums and the transport inequalities used along
such a path are proved by induction over its coded prefixes.
No external induction over a nonstandard length is used.

\entry{Rational implementation}
Take $L_-$ a rational multiple of $\log 2$ in the open interval
specified above. Each box cutoff is a floor of $2^{a/b}$ with
positive integer $a,b$ and can be found by comparing $b$th powers.
The exponents in these rational scales have polynomially bounded
numerator and denominator in $h$ since the number of steps is
$O_s(\log h)$. The square roots and exponential tolerances can
be chosen by rational bounds with slack.

For example, approximate the displayed positive tolerance with
relative error below $1/8$ and multiply by $3/2$. This gives
the stated rational choice and works simultaneously at all
old indices by number induction.

\Topic{pathsold}{Numbering the lists and matching the ends}

Expand first from $L_-$ to $L_+$ by one common path $P_0$.
Its leakage is at most $e^{-\lambda_0 B}$. Choose three further
grid scales $L_s,L_b,L_e$ by rounding up respectively from
$e^{-388X}H',e^{-300X}H',10H'/K$. Fixed rational multiples of
$H'$ within a factor $1.01$ above these thresholds suffice.
Use the common grid starting at $L_+$ and compare against
rational multiples of $\log 2$ to do this rounding. For large
$n$ and then $h$, $L_+<L_s<L_b/2<L_e\le20H'$.
Here $L_s$ is a scale, unrelated to the length of a Witt vector.
The signed translations have log sizes at most $3H'/K$ for
the target and $e^{-389X}H'$ for the helpers. These estimates follow by summing $f$ signed
label coordinates, using $f\le C_1K$ and \Sref{helpers}.

\entry{Target}
In one channel expand from $L_s$ to $L_e$ with the extra
tolerance $e^{-X}$, match to the central translate and reverse
the expansion on that translate. There are $O_s(X)$ steps by
the scale ratio, and the central match costs at most
$e^{-(10s-3)H'/K}$. Repeat this middle path with every left
translation $h_b\in\mathcal X_{L_b}$. To enter it, expand from
$L_+$ to $L_b$ and match to the law of $h_b g$ for independent
$g$ uniform in $\mathcal X_{L_s}$. To exit, undo these two
operations on the central translate. The two matches cost
$O_s(e^{-L_b/2})$ since $L_s\le L_b/2$. These outside matrices
are common across labels when translated masks are indexed with
their central translation removed.

More explicitly, after $P_0$ we have to go in channel $j$ from
$\mu_{L_+}$ to $\tau_{ij}\mu_{L_+}$. Let $\omega$ be the law
of $h_b g$ just used. The order of the laws is
\[
  \mu_{L_+}\longrightarrow\mu_{L_b}\longrightarrow\omega
    \longrightarrow\tau_{ij}\omega
    \longrightarrow\tau_{ij}\mu_{L_b}
    \longrightarrow\tau_{ij}\mu_{L_+}.
\]
Only the middle arrow will change its matrix with the label.
In its unbuffered form the target middle path consists of
permutations alternating with full interpolation layers. It
begins and ends with permutations, after inserting identities
or composing consecutive permutations. Charge the sum of the
mismatch fractions when composing them. The buffered form
repeats this for each $h_b$, multiplying all masks on the left
by $h_b$. Left multiplication preserves leakage.

\Topic{repair}{Matching the helper matrices to the target}

\entry{At a helper}
Write every reverse block as the signed forward shift of
\Sref{sample}. In each interpolation layer of the middle path
reduce its starting mask entries and shifts modulo $\ell^s$
to the interval $[0,\ell^s)$ before buffering. Keep the same
nodes, orders and direction of the elementary matrices.
Use the Taylor correction toward the old shift, which costs at most $e^{-8X}$ extra leakage per
layer. At both ends of each block the new masks are congruent
to their old values modulo $\ell^s$. At the ends
keep the input list and change the central output by using the
helper translation, congruent modulo $\ell^s$. Keep the old
permutation edges between layers. Every previously exact edge
now joins masks $u,v$ congruent modulo $\ell^s$. Express
$u^{-1}v$ as a bounded word of elementary moves all with shifts
divisible by $\ell$. For a step-$w$ entry use $w-1$ factors
$\ell$ and its quotient by $\ell^{w-1}$, then the commutator
identity. All intermediate log sizes before buffering, including
the conjugated offsets below, are at most $e^{-370X}H'$ for
large $n,h$. Indeed the endpoints cost $O_s(e^{-388X}H')$,
the reduced data $O_s(e^{-399X}H')$, and the node offsets
$O_s(X)$ in log units. The number of products and inversions
for one repair is bounded in $s$.

For a move $u_0\to u_0e(t)$ in the repair repeat each buffer
index $m\nu$ times with tolerance in $[e^{-X},2e^{-X}]$.
Use the corrected interpolation toward shift zero.
Match the offset list at node $j$ to the unshifted list by
\[
                 h'_b=h_b u_0 e(j)u_0^{-1}
\]
whenever the result is in the box. Complete the matching by
any permutation, using its inverse at the output. This works at
both ends since $e(j)$ and $e(t)$ commute. The matrix of this
move is congruent to the identity modulo $\ell^{b_{\rm sim}}$,
even at the unmatched indices, since the two permutations cancel.
Each permutation costs $O_s(e^{-L_b/2})$ in leakage by the
box estimate, since the translating element has log size at
most $L_b/2$. Each repair thus adds
$O_{s,a_0}(e^{-X}+e^{-8X}+e^{-L_b/2})$. Originally unequal edges
can retain their original mismatch bound. Use the same repetition
size everywhere, including at the target. Composition gives the
required matrix congruence. This is the repair argument of \Vo,
\S4.6.

Here the same repetitions are reused throughout. Each original
permutation is replaced on its previously matched edges by the
direct sum of these repairs followed by the old reindexing. A
formerly mismatched edge can use the identity between its copies
with leakage bounded by one. Thus direct-sum averaging adds at
most the maximum repair cost to the old mismatch fraction, and
the entire layer is congruent to the old permutation on the
repeated lists. The rational denominators are prime to all
simulation primes since the node counts are smaller than each
of them.

\Topic{transbounds}{Ranks, dimensions and heights}

Write $R_{ij}=Q_{ij}P_0$. The part $Q_{ij}$ has leakage at most
\[
       4e^{-(\kappa+1)B}
       +O_{s,a_0}\big(Xe^{-X}+Xe^{-L_b/2}+e^{-(10s-3)H'/K}\big)
       \le e^{-\kappa B}.
\]
This uses two expansions and their reversals with starting
grid $L_+$, the matching costs, and $O_s(X)$ corrected layers
and repairs. Set $E_{ij}=(Q_{ij}\otimes I_V)\Delta(P_0)$ and
$E'_{ij}=\Delta(Q_{ij})(P_0\otimes I_b)$. By \eqref{composition}
their sum is $\Delta_{ij}$. The first matrices all vanish on
$\ker\Delta(P_0)$, of codimension at most $Db e^{-\lambda_0 B}$,
and the second matrices have ranks at most $Db e^{-\kappa B}$.
This proves \eqref{errsplit}. The
numbering of the repeated lists before and after the middle
piece is independent of the label after removing the central
translation. Use the same path lengths for all channels.
Take the product of the lengths for $P_0$, the outside and
middle expansions, the buffer size and the single repair
repetition length $m\nu$. This is a common multiple of every
length needed at a transition, including the independent box
products. Reversals can reuse the same lengths. The log of
the resulting common length $D$ is
$O_s(H'/K+L_b+L_++\log^2 H')\le H'$.

Since $nq\le T/\gamma$, the target row heights add to at most
$O_s(e^{L_+/32}T(L_++L_b+H'/K)/\gamma)$.
Take $K$ large after $B$, then $n$ and $h$ large in that order.
This is below $\zeta TH'/4$. The helpers use the same outside
paths, costing $O_s(e^{L_+/32}T(L_++L_b)/\gamma)$ in all
channels. In each corrected middle layer, including repairs, we have
$m\nu\le3L_0qe^X$, $\log m=O_s(X)$ and
$\log(2+S)\le e^{-370X}H'+O(1)$. The joint cost of each
such layer per channel is $O_s(qe^{-369X}H')$ by \Sref{sample}.
This also absorbs the correction term in the row height since
$b_{\rm sim}\le 2Te^{-10X}$ and $q\ge T/(2\gamma n)$. Align the layers and pad with identities
so the factorial denominators are common within a layer.
The sum over channels is then at most $e^{-200X}TH'$ for
large $n$ followed by large $h$. This completes the transport
requirements.

\Sec{finish}{Conclusion of the arithmetic argument}{Conclusion}

\begin{proof}[Proof of Theorem~\ref{uniform}]
Suppose a countable $\MM\models\PA$ has a primitive solution of
exponent at least four and nonstandard $h=h(z^r)$. First construct
the plane by Proposition~\ref{exists-plane}, using
Theorem~\ref{obstruction} proved in the appendices.
Theorem~\ref{height} and the local construction give
\eqref{primecount} and \eqref{rectlift} at the sites of
\Sref{four} and \Sref{position}. We specify the order of choices.

\begin{enumerate}
\item Choose the standard length $s$ and scale $A$ of \Sref{witt},
then the standard elimination bound $L$. The coefficient count
and degree bounds are uniform for the twelve contact exponents
$4,\ldots,15$ above fixed prime thresholds.
\item The row and digit bounds in \Sref{shortrows}--\Sref{tworeps}
give $C_1,C,\delta$ independently of $K$. Choose $\rho,\zeta$
and the parameters of \Sref{choices2}, hence the four sites and
gap $g$ of \Sref{four}, independently of $B,K,n$ and the input.
\item Take standard $B$ large enough for Theorem~\ref{forbid} and
the path estimates. Fix $L_-,L_+$, then standard $K$ large enough
for the digit estimates and the $1/K$ term in \Sref{transbounds}.
Choose $Q$ and finally standard $n$ sufficiently large and
divisible as in \Sref{choices2}. Such multiples are unbounded,
and all remaining conditions, including the exponential bounds
with $X=nB$, hold eventually.
\item Since $h$ exceeds every standard integer, the remaining
height bounds hold. Construct the labels, simulation primes,
probes, helpers and transports in $\MM$.
By \Sref{pack} take $D'=sW_0$ before choosing $p$.
The residue polynomials, coefficient functionals and rank
assertions are available at all sufficiently large primes in
$\MM$. The thresholds include bounds on the fixed rational
determinants and the minors of the capped algebras. A prime
factor of $N!+1$ for sufficiently large $N$ exceeds all these
bounds and the one in Theorem~\ref{forbid}.
\end{enumerate}

Thus \Sref{probematrices}, \Sref{helpers} and \Sref{transbounds}
give the integer and rational data of \Sref{specmatrix}.
\Sref{pack} supplies the spaces and sections, \Sref{decoding}
gives \eqref{decoder}, and \Sref{transbounds} gives \eqref{errsplit}.
This contradicts Theorem~\ref{forbid}. Compactness as in
\Sref{reduction} gives a standard bound provable in $\PA$.
\end{proof}

The descent and finite search of \Sref{logic} now give
Theorem~\ref{decision}, and Wiles's theorem gives
Corollary~\ref{main}. It remains to prove
Theorem~\ref{obstruction} for arbitrary internal tables.

\clearpage
\appendix
\Sec{replay}{The finite argument and its maps}{Finite maps}

\Topic{replaymethod}{Outline and arithmetic conventions}
Suppose all $2T$ tests of Theorem~\ref{obstruction} succeed at
one large scale. Following \Di, replace bounded networks by sums
of ordered trees, then compress a universal computation and
compress its description again. Each compression costs at most
$1/4$ in absolute error modulo two. On one input the universal
computation evaluates the second description plus one, forcing
an odd integer of absolute value at most $1/2$.

Work in any model of $\PA$. Finite objects are number codes.
Store tables as lists, multisets as sorted lists with repetition
and graphs by successor tables. Enumerate subsets by bit vectors
and maps by mixed radix counters. Reindex sums with multiplicities.
Induction on list length tabulates any fixed arithmetic predicate
and appends least witnesses wherever they exist, even without
a size bound. Thus we can choose local tables simultaneously
before specifying the inputs at which they will be evaluated.

Use integer arithmetic and exact dyadic rationals. Write
\[
        x\sim_\epsilon y \quad\Longleftrightarrow\quad
            \exists z\in\Z\quad |x-y-2z|\le\epsilon .
\]
Addition and transitivity add the errors, by adding the witnesses.
Unless explicitly indicated, a bound of $b$ bits on a natural number
means it is less than $2^b$. Signed words use a sign and magnitude,
with a unique zero. All padded fields have specified zero padding.

\entry{Scale}
For an integer $T$ let
\[
 B_i=2^{iT},\qquad p=10^{1000},\quad g=10^{900},\quad
 \ell=B_{10^6},\qquad N=2^\ell,\quad n=B_p,\quad D_s=N^2.
\]
Use binary logarithms for counts, taking floors and ceilings
by comparison with powers of two. All fixed constants here are
standard, as are thresholds for sufficiently large $T$.
In the notation of \src{Scale} in \Di, $B_iB_j=B_{i+j}$,
every fixed polynomial in $T$ is eventually below $B_1$,
and $B_i<N$ eventually for fixed $i$. These estimates follow
in $\PA$ from $2^t\ge \binom{t}{d+1}\ge(t/2)^{d+1}/(d+1)!$
for $t\ge2(d+1)$. Applying this after division by a positive
integer also gives the internal thresholds in \Sref{requests}.

\Topic{mapdef}{Maps and boundary order}
A map has four ports at each vertex, numbered $0,1,2,3$ in cyclic
order. A dart is a vertex and a port. An involution on darts pairs
the two ends of each edge, leaving fixed darts called stubs.
For counting purposes allow other degrees as well. Faces are the
cycles of the permutation taking a dart to its mate and then to
the next port at that vertex. Suppressing a stub just shortens
such a cycle. Count one face at an isolated vertex with no ports.
For $v$ vertices, $e$ edges, $f$ faces and $c$ components define
the genus $\gamma$ by
\[
                         2\gamma=2c-v+e-f .
\]
A panel with $b>0$ terminals is a connected genus-zero map with
$b$ distinct vertices marked $0,\ldots,b-1$. Their ports zero
are stubs, encountered on one face in the indicated cyclic order.

\begin{lemma}\label{mapmoves}
The following operations and bounds hold for these permutation tables.
\begin{enumerate}
\item The genus is nonnegative and cannot increase on deletion
or on contraction of a nonloop edge. Between any $s$ disjoint
connected vertex sets, the number of ordered pairs of distinct
sets joined by at least one edge is at most $200(s+\gamma)$.
\item In a panel choose disjoint connected terminal-free parts,
each having at least one dart leading outside its part.
For each one there is an order of its outgoing darts, determined
by that part alone, such that replacing it by any plane tree with
these boundary stubs in this order preserves the panel.
\item Joining two disjoint runs of consecutive marked stubs in
reverse order, one edge per pair, increases genus by at most one.
Here each run is consecutive among the marked stubs in a face.
The remaining runs stay consecutive if originally disjoint from
the two used.
\end{enumerate}
\end{lemma}
\begin{proof}
Pairing two stubs interchanges their successors in the face
permutation. This joins two cycles or splits one. Joining components
preserves the genus, and within a component the genus either stays
fixed or increases by one. Start from isolated vertices. Contract
a nonloop by splicing the two rotations at its two darts and omitting
those darts. Following the face cycles shows that they just lose the
omitted darts, with the isolated-edge case covered by our convention.
This proves the first assertion about genus. Contract a tree in each
of the $s$ sets, delete the other vertices, and discard loops and
parallel copies. In a simple connected component with at least three
vertices every face has length at least three after removing stubs.
A face of length two would require parallel edges or a whole
component consisting of one edge. Thus $3f\le 2e$ there. Substitution
gives $e\le 3v-6+6\gamma$. Including smaller components and doubling
for the orientations proves the claimed loose bound.

Contract a spanning tree in each chosen part, using the first tree
in a fixed ordering. Delete the remaining internal loops and suppress
the unused stubs. The resulting rotations give the required orders.
A loop deletion in a connected genus-zero map merges two faces, by
the genus formula. It preserves the cyclic order of the terminals on
their common face. The same holds for contractions in the chosen
parts since their vertices are unmarked. Inserting a plane tree in
the given order inverts a tree contraction, with the same effect on
terminal order. This also covers edges between two replaced parts.

Finally join the first stub of the first run to the last of the
other run. The two next stubs to be joined are on the same face,
since the segment following the first used stub and the segment
preceding the other now occur in the same cycle. Continue by
induction. Each subsequent pairing splits a face. No segment between
successive marks of a disjoint run is cut.
\end{proof}

\Topic{mapcert}{Local certificates}
A local test sees a label at a vertex and, at each port, the label
and port number at its mate. A certificate assigns extra labels
passing such tests at every vertex. Uniqueness will be needed to
count configurations without extra multiplicities.

\begin{lemma}\label{mapcheck}
A panel with at most $m$ vertices has a unique local certificate
of this fact with vertex names $<m$, using $O(\log(m+2))$ bits
per vertex. On any nonempty labeled map having at most one terminal
zero, passing implies that the map is such a panel, the terminal
list is correct and the names are injective.
\end{lemma}
\begin{proof}
Use distances to the vertex marked zero. Check that distance zero
is equivalent to this mark, that distances across an edge differ
by at most one, and that each positive distance has a neighbor
one closer. Every component contains a root. Choose the first
port to a closer neighbor as parent. These tests force the actual
distances and a tree. Store subtree sizes, obtained by adding one
to the sum at the child ports, and preorder numbers, starting at
zero and allocating successive child intervals in port order.
Require the root size to be at most $m$. The preorder numbers are forced
and distinct by induction. The same tree can certify any fixed
list of bounded sums by checking the subtree sums and broadcasting
the totals from the root.

For each face use the least dart in the order of name and port.
Store on each dart this same minimum and the forward distance to it,
checking agreement around the cycle, the lower bound on every
dart, and decrease to zero exactly at the claimed dart. This counts
each face once. Count edges at the smaller of their two darts and
check $v-e+f=2$ by tree sums. Require a marked port zero to be a
stub. For each dart store the forward distance and index of the
first marked port at or after it on its face, or absence. An unmarked
dart copies absence from its successor or adds one to the successor's
distance. A mark gives distance zero and its own index. Require its
successor to report the next index modulo $b$, where $1\le b\le m$
is the prescribed number of terminals. This forces any marked face
to visit all indices, hence to visit zero. There is only one zero,
so there is exactly one such face and each index occurs once.
All tests and labels are forced, using distances bounded by $4m$.
\end{proof}

\Topic{partitions}{A certified partition}
Call the number of darts pointing into a different part the cut
size. We use the weighted merging argument of the separator files
in \Di.

\begin{lemma}\label{partcert}
Suppose vertices have distinct initial names $<m$. For a positive
integer $a$ put
\[
 Q=2a,\qquad b=\lceil\log_2(4Q)\rceil,\qquad
 K=1025^{4096 b}(4Q+1).
\]
There is a unique passing local certificate for a partition into
connected parts, each named by a member, with size at most $K$.
Its cut size $d$ satisfies $ad\le v+K\gamma$. With
$u=1+\lceil\log_2(m+2)\rceil+\lceil\log_2(Q+2)\rceil$,
the certificate takes $O(bu)$ bits at a vertex and its local
checks have Boolean circuits of fan-in two and size $O(u^{10})$.
\end{lemma}
\begin{proof}
Begin with singleton parts. At one stage let $w_{ij}=w_{ji}$ count
edges between distinct parts and put $w_{ii}=0$. Write
\[
 d_i=\sum_j w_{ij},\qquad l_i=v_i+Qd_i,\qquad
                  x=Q\sum_i d_i
\]
where $v_i$ is the part size. Process the parts in decreasing order
of $l_i$, breaking ties by increasing name. A part joins an earlier
center $j$ if $1024 Qw_{ij}>l_i$ for some such center. Otherwise
it becomes a center. To specify the choice, sort the $d_i$ outgoing
darts by destination name. Try in order the destinations of the
darts of zero-based ranks $\lfloor r d_i/1024\rfloor$,
$0\le r<1024$, and use the first eligible one. If $d_i=0$ make
no choice. Every eligible block is longer than $d_i/1024$ and
is therefore sampled. Merge into stars, retaining the center names.
The new parts are connected. The load of a merged part is at most
the sum of the old loads in its star, at most
$l_j+1024Qd_j\le1025 l_j$. Thus during $4096b$ stages all loads
are at most $K$.

Let $\Delta=x-x'$ be the decrease at this stage. The edges to the
chosen centers have both orientations removed, so the sum of the
loads of joining parts is at most $512\Delta$. Edges incident to
such parts contribute at most $1024\Delta$ to $x$.
Between centers one has $1024Qw_{ij}\le\min(l_i,l_j)$ since the
later center did not join the earlier. For each level $1\le t\le K$
apply Lemma~\ref{mapmoves} to centers with load at least $t$.
Summing gives a bound $200(v+x+K\gamma)$ for the sum of
$\min(l_i,l_j)$ over ordered adjacent centers. Consequently
\[
 x\le 1024\Delta+\tfrac14(v+x+K\gamma)
       \quad\Longrightarrow\quad
 x\le 4096\Delta+v+K\gamma .
\]
The positive part of $x-v-K\gamma$ therefore at least halves in
$4096$ stages, by summing the inequality if it stays positive
and using monotonicity. Initially $x\le4Qv\le2^b v$.
After $4096b$ stages $x\le2v+K\gamma$. Since $Q=2a$, this suffices.

\entry{Checking the computation}
Store the successive names and one center bit per stage at each
vertex. Within each current part use the distance and tree checks
above restricted to that part, rooted at the member whose initial
name is the current name. This determines sizes and boundary counts.
For each of the 1024 trials store a common proposed destination and
certify by tree sums the counts of darts to smaller names and to
that exact name. These fix the destination by the rank inequalities.
Store its load and center bit, checking them at every incident
edge to it. Use fixed dummy fields for parts with no outgoing darts.
Agreement within a part is checked along its edges. The local rule
now checks the first eligible trial, the center decision and the
next part name. The decisions are forced by induction on the
order of loads and names, since only earlier decisions enter an
eligibility test. This proves existence and uniqueness by induction
on the stages.

Only a constant number of counts and names of $O(u)$ bits per
stage are used, since loads are at most $(4Q+1)m$. Use fixed
binary fields, canonical padding, and the same bounds on values
in every check. Comparisons, sums and products of $O(u)$-bit
integers use $O(u^2)$ elementary Boolean gates by the digit
algorithms. Checking all stages, including equalities and lookups
among the four neighbors and the constant list of trials, fits
the stated bound.
\end{proof}

\Sec{localpatch}{Replacing a patch at a prescribed width}{Local expansion}

We use the uncrossing and signed decoding of \Di. One crossing
test suffices at every depth. Its precision is fixed by bounding
the accumulated exponent before expanding the next node.

\Topic{patchdef}{Networks with an ordered boundary}
Use the maps of \Sref{mapdef}. A list of $s$ distinct stubs is the
boundary. A local rule has a set of states, each with a weight in
$\{-1,0,1\}$ and a pair of nonnegative integers at each port.
Width $U$ means at most $2^U$ states and both entries less than $2^U$.
Off the boundary, paired messages must be reversals of one another,
including at fixed ports. On the boundary they must equal the
specified messages. The value is the sum, over satisfying states,
of the products of the vertex weights.

An ordered tree is a connected tree whose boundary stubs occur in the
prescribed order in its unique face. Additional unused stubs are allowed.

\begin{lemma}[One width]\label{onelocal}
Fix standard integers $K\ge1$, $M=12000K+3$ and $L,H>2M$.
Put $P=4K$, $J=2^j$ the least power of two at least $P^2$, and
\[
 h=32P^4 J+1,\qquad C=K+4h,\qquad d=2h.
\]
Set
\begin{equation}\label{precisionchain}
             a=L+H,\qquad R=J(2a+C+1).
\end{equation}
For all sufficiently large $U$ divisible by $J$, assume
$F(R,d,U/J)$. Every width-$U$ map with at most $K$ vertices
and $s>0$ boundary stubs is equal, as a function of all boundary
messages, to a sum of at most $2^{2U}$ terms $2^e V$ where
\begin{enumerate}
\item $V$ is the value of an ordered tree with the given boundary and at most $3s$ vertices,
\item $-LU\le e\le(H+M)U$,
\item the local width is at most $1000(K+1)U$, and at most $1000U$
when $(-L+M)U<e<HU$.
\end{enumerate}
The assertion with the indicated constants holds in $\PA$.
\end{lemma}

\begin{proof}
We first work on legal boundary messages, pairs of $U$-bit words.
Use $P$ positions in cyclic order, placing the $s\le P$ boundary
variables at the first $s$ positions, and the original vertices
injectively at positions of the same polygon. A position may carry
both. Each position has a private state and a ternary weight,
and can compute functions of its state and its own boundary variable
if present. An edge tests equality of two such local words. Concatenate
parallel tests, and enforce tests at one position by a zero weight on
failure. The port reversals and the boundary conditions are tests of
this form. Even testing each nonboundary port in both directions
uses at most $16U$ incident bits per position, and testing the boundary
adds at most $10U$. We use the bound $32U$. The product of the
state counts is at most $2^{KU}$. A zero state count gives the zero
function and can always be dealt with by the empty sum.

\entry{Removing a crossing}
Write $k=U/J$. Give each bit on a chord of cyclic separation $l$
energy $l(P-l)$ and add over all bits. The initial energy is at most
$32P^4 U<hk$. If two chords with alternating ends have at least
$k$ bits each, choose $k$ bits of each test. The two selected
equalities give the left side of \eqref{crossclose}. Fix one
answer to $F(R,d,k)$ and use it at every substitution.

For each summand add the two incident side labels as private state
at each of the four positions. Test equality along each new side
and multiply the local weight by the corresponding table entry in
\eqref{squareterm}, keeping the power of two outside. Summing the
new labels gives exactly the contraction in that formula. Each
involved position loses $k$ incident bits and gains $u+v\le k$.
The new state product increases by at most $2^{4k}$.
For consecutive positive gaps $\alpha,\beta,\gamma,\delta$ around
the four positions the energy of the two diagonals, one bit each,
exceeds the energies of the two opposite-side pairings by
$2\beta\delta$ and $2\alpha\gamma$. This follows by expanding
$l(P-l)$. The energy drops by at least $k$ even if $u+v<k$.
Thus there are at most $h$ steps on a path, and the product of
the state counts anywhere is at most $2^{CU}$.

\entry{Decoding when large chords no longer cross}
We give the exact construction at any terminal node of this
recursion. Use positions $0,\ldots,P-1$ and one extra end $P$.
Complete the noncrossing chords of width at least $k$ to a
triangulation of the polygon $0,\ldots,P$. This can be done by
splitting along prescribed diagonals and then triangulating the
remaining polygons by fans. The triangle at $[0,P]$ splits the
half-open interval $[0,P)$ into two intervals, and similarly down
to singletons. For every interval $[a,b)$ of this binary tree a
large chord leaving the interval must touch $a$ or $b$, since
otherwise it would cross the triangulation edge $ab$. At most
\[
                       64U+P^2 k\le65U
\]
bits leave the interval, counting all smaller chords as well.
At the extra end $P$ the incident cost is zero.

Fix an interval and its boundary variables $x$.
For every choice of the outgoing bits, sum the weights of internal
assignments satisfying the internal tests and emitting exactly
those bits. The resulting integer vector $v(x)$ has length at most
$2^{65U}$ and entries of modulus at most $2^{CU}$. Here every
state set is nonempty, so the state count on the interval is bounded
by the count on the entire polygon. The full value, with the other
boundary variables fixed, is a linear function of $v(x)$, by summing
over the matching outgoing bits.

We claim that at most $2^{100U}$ representative assignments suffice
to express every $v(x)$ as a ternary combination of their vectors.
Choose a maximal subfamily with distinct subset sums. It cannot
contain $m=2^{100U}$ members, since for that many members
the number of possible subset sums is at most
\[
           (2m\,2^{CU}+1)^{2^{65U}}<2^m
\]
for large $U$. Adding any remaining vector must cause a collision
between a sum using it and one omitting it. Subtraction expresses
that vector with coefficients $0,\pm1$. Representatives use
unit coefficients. This proves the
claim, including the case of zero vectors, by finite search.

Prune the interval tree to the $s$ boundary variables and suppress
vertices with only one child. For each retained subtree $I$
the preceding claim, applied to its original interval, gives
representatives $r_{I,q}$ and ternary coefficients $c_I(x_I,q)$.
For the full value $V$ it gives the identity
\[
 V(x_I,y)=\sum_q c_I(x_I,q)V(r_{I,q},y)
\]
for all assignments $y$ outside $I$. If a subfamily is empty one
may insert a representative with coefficient zero.
At a leaf use the table $c_I(x_I,q)$. At a fork with children
$I_1,I_2$ use
\[
          c_I\big((r_{I_1,q_1},r_{I_2,q_2}),q\big).
\]
At the top use the table $V(r_{\mathrm{root},q})$.
Substitution from the leaves upwards proves exact contraction of
these tables. Write the last table in signed binary, making at
most $CU+1$ copies of the tree with the digit powers outside.

This is a network of the required kind. Each entry is one state
with its ternary weight. An internal edge carries $(q,q)$, a
leaf stub the actual boundary message, and unused stubs $(0,0)$.
Use port order consistent with the ordered tree. The top table
adds one vertex to the $2s-1$ of the tree. Each local state set
has size at most $2^{3(100U)+2U}$, and the message and state
bounds are within width $1000U$. The same construction without
any span estimate represents \emph{any} integer table bounded by
$2^{MU}$ on legal boundary messages by $MU+1$ such digit terms
of width at most $1000(K+1)U$. Simply use every assignment as its
own representative, with at most $2Us$ bits per index.

\entry{One precision for the entire tree}
Let $2^z$ be the accumulated coefficient on a path, initially
one. The unexpanded value at its node is an integer of modulus
at most $2^{CU}$ since all local weights are ternary. Discard
the entire node if $z\ge aU$ or $z<-(a+C+1)U$. In the first
case its contribution lies in $2^{aU}\Z$, and in the second
its modulus is at most $2^{-(a+1)U}$.

At any remaining crossing, sum \eqref{crossclose} over at most
$2^{CU}$ old assignments, each weighted by a sign or zero, and
multiply by $2^z$. By \eqref{precisionchain},
\[
 Rk+z\ge aU,\qquad Rk-CU-z\ge(a+1)U .
\]
Thus the substitution incurs a multiple of $2^{aU}$ plus an
error of modulus at most $2^{-(a+1)U}$. Pass $z+e$ to the child
of exponent $e$. All choices are independent of the boundary input.

There are at most $(h+1)2^{h\lfloor k/d\rfloor}\le2^U$ nodes
since $d=2h$ and $k\ge2h$ eventually. Summing the node identities
cancels the internal terms. The root error therefore belongs to
$2^{aU}\Z+[-2^{-aU},2^{-aU}]$. Decoding the surviving terminals
gives at most $2^{h\lfloor k/d\rfloor}(CU+1)\le2^U$ digit terms
for large $U$. These are finite tree sums in $\PA$.

\entry{Restoring equality}
Keep the terms with $-LU\le e\le HU$ in a middle sum $S_0$.
Put the lower terms and the small error together in $S_-$ and
the higher terms and the multiple of $2^{(L+H)U}$ together in
$S_+$. The original value $V$ is integral. Thus
\[
 S_+\in 2^{HU}\Z,\qquad
 S_-=V-S_0-S_+\in 2^{-LU}\Z.
\]
Every unscaled narrow tree is bounded by $2^{12000KU}$, from
$3s\le12K$ and the state bound. Hence
\[
 |S_-|\le 2^{-LU+12000KU+U+1},\qquad
 |S_+|\le 2^{HU+12000KU+U+2},
\]
the second inequality following from $S_+=V-S_0-S_-$ and
$|V|\le2^{KU}$. Both $2^{LU}S_-$ and $2^{-HU}S_+$ are therefore
integer tables bounded by $2^{MU}$. Apply the unrestricted digit
construction to them and restore their prefactors. All their
exponents lie in $[-LU,(-L+M)U]$ or $[HU,(H+M)U]$, respectively.
The count is at most $2^U+2(MU+1)\le2^{2U}$. Only legal boundary
messages occur in the leaf tables, so the equality also holds
on every illegal input, where both sides vanish. This proves
the lemma.
\end{proof}

\Sec{grain}{Compression of a finite library}{Simultaneous compression}

The next argument uses the multiset description and two levels of
labels from the grammar construction of \Di. Separating the state
at a vertex from the information visible to its neighbors lets us
use one replacement list for all possible values at the boundary.

\Topic{kits}{Records and configurations}
A slab is a panel with local rules, as in \Sref{patchdef}, with no
exposed messages. At each terminal a specified bit of the local
state is read. Its value $S(x)$ is the signed count with those bits
prescribed by $x$. A kit is a finite list of records for a specified
number $b>0$ of terminals. Each record has
\begin{itemize}
\item a terminal index or no index, and a bit to display if marked,
\item four sockets, each an ordered pair of labels,
\item a weight in $\{-1,0,1\}$, a vector of integer charges, and
a nonnegative integer $h$ called its temperature.
\end{itemize}
A multiset of records is balanced if the total number of occurrences
of each socket equals the number of occurrences of its reverse.
This is equivalent to being able to match the ports into a map.
Pair opposite lists in order and leave self-reversing ports fixed.
A root is a record marked zero. We require the following property of the kit.
\begin{quote}
In every nonempty balanced multiset with at most one root, all
directed sockets are distinct and the resulting map is a panel
with the specified terminals.
\end{quote}
In particular the map is unique, each record occurs at most once,
and there is one root. A configuration on $x$ is such a multiset
displaying $x$. No choice of a tabulation is counted.

A finite library has a kit for each slab and one common gate.
For an ordered bundle of members, repetitions allowed, choose
one configuration for each occurrence. Write $c$ for the sum of
all charges, $\omega$ for the product of all weights and $j\le0$
for an external integer. The gate accepts if
\[
 c_d+\sigma_d j\le l_d\quad\text{for all }d,\qquad
                   E=j+c_\tau\le0 ,
\]
where the slopes are $0,\pm1$. The last test can be one of the
listed inequalities. Its bundle value is the sum of $2^E\omega$
over accepted choices. For a fixed integer $q\ge1$ define the
volume to be the sum of $q^h$ over all the records chosen, with
multiplicity across the bundle.

\begin{lemma}[Compression]\label{compress}
Fix standard positive $m,z,t$, $t\ge100$. Put $Y=N B_z$.
There are standard $A,D,j_0>0$ such that the following holds for
all sufficiently large $T$ in arithmetic. Assume
\[
 F(A,D,2^{1+12r+(t+1)T-j_0})\quad(0\le r<T).
\]
For any finite library of slabs with at most $B_m$ vertices and
width at most $B_t$ there are kits and a common gate such that
for every bundle with at most $Y$ terminals in all, for every
assignment of their bits and every $j\le0$,
\begin{equation}\label{compnear}
            \text{bundle value}\ \sim_{2^{-YB_1}}\
                     2^j\prod_i S_i(x_i).
\end{equation}
Every accepted choice uses at most $YB_1$ records and has
$-D_s\le E\le0$. There are at most $B_1$ charge coordinates,
$|l_d|\le D_s$, and $|c_d|\le 2^{B_1}$ for an individual record.
Record identifiers and socket labels each use at most $B_{t+100}$
bits.
\end{lemma}

\begin{proof}
\entry{Parameters}
Put $a=2^{m+1}$. Use Lemma~\ref{partcert} for cut parameter
$12a$ and call the resulting part bound $K$. Write
\[
\begin{aligned}
 q&=4a(K+1),& B&=96aKq^K,& F_0&=1000(K+1),\\
 C_0&=12KF_0+2F_0+4,& M&=12000K+3,\\
 L&=\max\{8B(C_0+2),2M+1\},& H&=2BL .
\end{aligned}
\]
Use Lemma~\ref{onelocal} with these data, taking
$(A,D,j_0)=(R,d,j)$ from \eqref{precisionchain} and the preceding
definitions in that lemma.
In round $r$, $0\le r\le T$, set
\begin{equation}\label{sched}
\begin{aligned}
 W_r&=4096^r B_{t+1},& n_r&=12^r B_m,\\
 Z_r&=(K+2)^r B_{t+50},& V_r&=a^{T-r}YB_1 .
\end{aligned}
\end{equation}
The induction assertion is existence of the kits and gate with
the following properties.
\begin{enumerate}
\item Every configuration has at most $n_r$ records.
Temperatures are at most $K$ and the number of available records of
temperature at most $h$ is at most $2^{(h+1)W_r}$.
Individual charges are bounded by $Z_r$ in absolute value.
\item The gate has $1+4r$ coordinates with $|l_d|\le D_s$.
For any bundle as in the lemma, accepted volume is at most $V_r$
and $E\le0$, also $E\ge-D_s$ when $r>0$.
\item For every such bundle the assertion \eqref{compnear} holds
with error $2^{-V_r}$.
\end{enumerate}

Initially use a record for each vertex and local state, with
temperature and charge zero. At a port use the ordered pair of
its own dart and its mate, componentwise paired with the local
message. A matching must have equal multiplicities at adjacent
vertices by projection onto dart names. Connectedness and the
root condition force one copy of each vertex when nonempty.
Thus the configurations are exactly the matched state assignments.
Use $E=j\le0$ as sole test. The record count is at most
$B_m 2^{B_t}\le2^{W_0}$, and the total size is at most $Y B_m\le V_0$.

\entry{Uniform estimates}
In a step let $W=W_r$, $U=2W$, $V=V_r$. The assumed crossing
width is exactly $U/2^{j_0}$, an integer for large $T$.
All the hypotheses on large widths in Lemma~\ref{onelocal} hold
already at $r=0$. We will use
\[
 4aK Y\le V,\qquad 2LUV\le D_s,\qquad
 Kq^K+B+(H+M)U\le Z_r .
\]
Indeed $W_T=B_{t+13}$, $V_0=N B_{z+m+2}$, $D_s=N^2$ and
$Z_r\ge B_{t+50}$. The logarithms of $n_r,Z_r$ are $O(T)$
with constants depending on the fixed data. In particular any
fixed number of lists of $O(T)$ such integers use $O(T^2)$
bits, eventually fewer than $W$. Every such comparison is uniform
for $0\le r\le T$.

\Topic{reset}{Separating structure from numerical states}
For one old kit retain at a vertex only its terminal and bit,
temperature and charge vector. Add the certificate of
Lemma~\ref{mapcheck} with bound $n_r$, and the cut certificate
of Lemma~\ref{partcert} for the resulting names. Call this the
vertex label. A structural record consists of this label and its
entire local environment, satisfying the local checks. Its socket
at a port is
\[
 (\text{own label and port},\ \text{specified neighbor label and port}).
\]
In a matched assembly the environments are therefore genuine.
A nonempty balanced multiset with at most one root is a panel
of size at most $n_r$. Its names are distinct, hence so are its
directed sockets. The connected parts of the certified partition
are determined even in the absence of any numerical realization.

At a structural vertex the numerical state is an old record with
the retained data, carrying its old weight and communicating its
old sockets as messages. Number the old socket labels by first
listing the ones used by records of temperature zero. There are
at most eight times as many such labels as those records. Thus
all messages can be sent in $2(K+1)W$ bits per component and
those of temperature zero in $2W$ bits. Equalities of labels
and reversals are unchanged. The number of states at temperature
$h$ is at most $2^{(h+1)W}$.

With these state choices and the matching equations we have
exactly the old configurations, once each. In one direction
project onto the old records. Their sockets force the very map
used for the structural records. In the other direction the old
map uniquely determines the certificates and the environments.
The gate and volumes are unchanged. This argument also explains
why the certificates have to be unique. For a structural assembly
with no states satisfying its equations the numerical value is zero.

\entry{Lists fixed before evaluation}
Describe a part by its structural records in increasing name order,
with internal wiring and the ordered list of outgoing darts, i.e.,
darts to other parts. The order for replacement is the one obtained
by the tree contraction in Lemma~\ref{mapmoves}, with a fixed
ordering for finding the tree. Each description uses $O(KT^2)$
bits. Use the finite list of descriptions occurring in structural
configurations on any bits. They can be found by enumerating lists
of at most $n_r$ structural records. In particular the list is
independent of the eventual assignment, of the bundle, and of $j$.
The common part name is the name of a vertex in the part.

For each description choose the following list of alternatives,
whose values are functions of messages on the outgoing darts.
\begin{itemize}
\item If the part has a terminal or a vertex of positive temperature,
retain it with exponent increment $e=0$ and reduce each positive
temperature by one.
\item Otherwise there is at least one outgoing dart. Indeed the
panel is connected and has a terminal elsewhere. Open the part at
all those darts, making them stubs, and apply Lemma~\ref{onelocal}
at width $U$. The exponent of a term is its increment $e$.
Call it low if $2e\le-LU$, high if $e\ge HU$. Give every vertex
temperature $K$ in these two cases and zero otherwise.
\end{itemize}
For each part the sum of its alternative values times $2^e$ equals
the old part value at every boundary assignment. There are at most
$2^{2U}$ alternatives. They have at most $12K$ vertices, at most
twelve times the old number. All numerical rules have width at most
$F_0U$. At intermediate exponents the new rules have width $1000U$
because $L>2M$.

\Topic{reglue}{Recovering whole parts from records}
For each alternative use one new record per vertex and numerical
state. It carries the description, the alternative index, the vertex
index and the state index. Retain the terminal data on parts left
in place. The numerical state supplies the weight and the two
components of each message. Form new sockets by pairing the two
components with the following structural sockets, using disjoint
tags for the two cases.
\begin{enumerate}
\item On internal ports, including unused stubs, give the two
dart identifiers in order, each prefixed by the part description
and alternative index. The mate is determined by the alternative.
\item On each outgoing port use exactly the old \emph{structural}
socket of the corresponding outgoing dart.
\end{enumerate}

We prove the counting assertion in both directions. In a balanced
multiset of the new records first ignore messages. For fixed
description and alternative, multiplicities at the ends of each
internal edge agree. By connectedness we have a whole number of
copies of that alternative. Collapse each copy to the structural
records of the original part. Internal structural sockets balance
within the part, and external ones balance by construction.
The number of roots is unchanged. For a nonempty multiset with
at most one root this gives a genuine structural panel. Its part
names, connectivity and outgoing sockets are exactly those of
the collapsed pieces. In detail, internal edges join the same
part name and external edges join different part names, as can
be read from both labels of each structural socket. Every copy
with a given part name contains the leader with that name.
Uniqueness of vertex names therefore excludes two copies, even
with different alternatives. In particular there was no ambiguity
in grouping the new vertices into copies. All internal directed
sockets are distinct by the prefixed dart identifiers, and the
external directed sockets are distinct by the structural names.
Restoring messages preserves distinctness. The resulting map is
a panel by Lemma~\ref{mapmoves}, with the same displayed terminal
bits as the collapsed panel.

Conversely, from a structural configuration choose one alternative
per part and any matching numerical states on this glued map. The
records just specified form a balanced multiset. The recovery
above gives back all the choices, since the state indices are
stored and the map is forced. No permutations of repeated entries
are counted. The same description may occur in multiple members
of a bundle, with separate choices at those occurrences.

The size bound is now $12n_r=n_{r+1}$. The description and vertex
index use at most $W$ bits together for large $T$, and the alternative
index at most $2U$ bits. For temperature $h'$ the local state needs
at most $1000(h'+1)U$ bits. For a retained vertex this follows
from the old bound with $h\le h'+1$, and for a new one from the
two widths in Lemma~\ref{onelocal}. Using fixed fields, the records
with $h'\le h$ therefore number at most
$2^{(h+1)4096W}$. The fields determine the sockets, weight, and
all charges described next, so there is no separate factor for
these data.

\Topic{gate}{Keeping the two ends of the exponent interval sparse}
For a part with old aggregate charge $c$, old volume $m'$ and
chosen increment $e$, put on its first new vertex the charges
\[
           (c,\ m',\ -c_\tau,\ B{\bf1}_{\rm low},\ c_\tau+e)
\]
and put zeros on the others. They are bounded by
$KZ_r+Kq^K+B+(H+M)U\le Z_{r+1}$. Retain the old tests, writing
$E$ for the old exponent. On the four additional coordinates
impose respectively
\begin{equation}\label{fourchecks}
 \text{old volume}\le V,\qquad -E\le LUV,\qquad
 B\,\#\{\text{low parts}\}\le V,\qquad
              E'=E+\sum e\le0 .
\end{equation}
The new exponent coordinate is the last one. The second and last
checks have slopes $-1,1$ on $j$. All limits obey the required
bound. Every accepted choice has at most $V$ old parts, since
each has volume at least one. Hence $E'\ge-2LUV\ge-D_s$.
Moreover
\[
             HU\,\#\{\text{high parts}\}\le 2LUV
\]
since all other increments are at least $-LU$. Thus each exceptional
class has at most $V/B$ members.

The new volume is at most $V/a=V_{r+1}$. Here are the four
contributions, with old volume always computed before cooling.
\begin{enumerate}
\item In a part with a positive temperature, cooling costs at
most $(K+1)/q$ of its old volume. Positive temperatures contribute
their old volume divided by $q$, and the at most $K$ remaining
vertices cost at most $K/q$ times the old volume.
\item The other retained parts cost at most $KY\le V/(4a)$.
\item In an ordinary replacement the cost is at most three times
the number of outgoing darts. Their total is at most $V/(12a)$
by Lemma~\ref{partcert} for the genus-zero panels.
\item Exceptional replacements together cost at most
$12Kq^K\cdot 2V/B=V/(4a)$.
\end{enumerate}
Each contribution is therefore at most $V/(4a)$.

\Topic{clipping}{Error for a whole bundle}
Fix the bundle, displayed bits and $j$. Sum first over tuples of
structural configurations. Rejected tuples for the old gate
contribute on neither side. An accepted structural tuple of old
volume greater than $V$ has no simultaneous numerical realization,
since that would give an accepted old tuple of the same volume.
It contributes zero originally and is excluded by \eqref{fourchecks}.
This deals also with structural configurations introduced by the
certificates which have no numerical realization.

For an old accepted structural tuple of volume at most $V$, fix
matching messages at all interfaces between parts. Use the common
range of $F_0U$ bits per component, extending smaller rules by zero.
There are at most $2^{2F_0UV}$ assignments since the number of
outgoing darts is at most $V$. Write $P_i$ for the old signed sum
in part $i$ and $P_{i,t}$ for the sum in alternative $t$. For these
fixed messages the old contribution is
\begin{equation}\label{partfactor}
   2^E\prod_i P_i
    =2^E\prod_i\left(\sum_t 2^{e_{i,t}}P_{i,t}\right).
\end{equation}
This is an identity of finite sums, including when a factor vanishes.
The new contribution is the expansion on the right restricted by
\eqref{fourchecks}, by the bijection of \Sref{reglue}. The messages
are determined by states, so summing over them introduces no factor.
With $G=12KF_0$ all $|P_i|,|P_{i,t}|$ are at most $2^{GU}$ by
counting states.

If $E<-LUV$ the entire left side has modulus at most
$2^{(G-L)UV}$. Otherwise group the expansion by the subset of
parts using low alternatives. The low sum for each part is bounded
in modulus by $2^{(G+2-L/2)U}$. Its complement is $P_i$ minus
that low sum and has modulus at most $2^{(G+1)U}$. This subtraction
is essential because large positive increments may occur in the
complement. The total discarded for subsets larger than $V/B$
is bounded by
\[
  2^V\,2^{(G+2)UV-(L/2)UV/B}
           \le 2^{(G+3-L/(2B))UV}.
\]
This bound covers the preceding case of very negative $E$ too.
In the remaining terms, fully expand before discarding $E'>0$.
These terms are even integers and cost nothing modulo two.

For the specified bundle there are at most $2^{2UV}$ structural
tuples to consider. Encode at most $V$ structural records in sorted
lists with at most $Y\le V$ end markers, padded to $2V$ positions
of $U$ bits. The structural alphabet uses $O(T^2)$ bits per
record. Including all interface assignments, the error is at most
\[
 2^{(G+5+2F_0-L/(2B))UV}\le 2^{-2UV}.
\]
Adding the preceding error $2^{-V}$ gives at most $2^{-V/a}$.
This proves the induction step.

\entry{End of the induction}
At each round the same four gate coordinates are added for
every slab. All local lists are fixed before evaluating any bundle.
The induction predicate concerns one code for the record library
and gate. Its correctness tests quantify over finite maps, at most
$Y$ occurrences, assignments, balanced multisets and $j\le0$.
This fixed arithmetic formula permits induction through round $T$.

At that round $V_T=YB_1$ and volume dominates record count.
We have $1+4T\le B_1$, $Z_T\le2^{B_1}$ and
$(K+1)W_T+3\le B_{t+100}$. Number just the socket labels that
occur. There are at most eight times as many as records. This
proves all the bounds.
\end{proof}

\Sec{twocomp}{Two applications of compression}{Two compressions}

\Topic{descriptions}{Circuits, processors and sums}
A circuit lists single-output Boolean gates in dependency order.
Each gate is a truth table of the indicated maximum arity, with
inputs from earlier gates, input bits or constants. We count gates
and input and output lengths separately from arity. The full
truth tables are finite data.

\entry{From a circuit to a slab}
Consider a ternary-valued function of prescribed input bits and
additional guessed bits, computed by a circuit with at most $s$
gates and at most $s$ input bits, of arity at most $w\ge2$.
The sum of its values over the guesses is the value of a slab with
$O((s+1)^2)$ vertices and width at most $w+6$, provided at least
one prescribed bit occurs as an input position. The terminal order
can be prescribed.

Indeed, use a rectangular grid with one column for each input or
gate, input columns first, and one row per gate between initialization
and output. Use the planar rotation, with the upper stubs in the
desired terminal order, numbered port zero there. This is a panel
by the face cycles of the rectangular grid. Vertical edges carry
one bit per column. Initialize input bits freely and other columns
to zero. Mark the prescribed positions at the top and display their
bits. On each gate row communicate its list of argument bits as
a common horizontal word. At the column supplying an argument
require the bit to agree with the vertical input. Check constants
as well. The gate column writes the result. All other columns copy
vertically. Use a last row reading the output bits and placing the
weight at one vertex. An edge carrying a word $a$ uses message
$(a,a)$, and unused stubs have fixed zero messages. Take one state
per permitted local tuple of words and bits. The stated width
suffices, and every assignment has one computation. This proves
the signed count claim.

\entry{The host}
Use $N$ processors, indexed by $\ell$-bit words. Two are neighbors
along an axis if they differ just in that bit. A cable between them
has $n$ bits, read in reverse order at the two ends. A host is one
ternary table
\[
        F(u,b,i,c),\qquad 0\le i\le D_s,
\]
where $u$ is a processor, $b$ one bit, and $c$ the list of the
$\ell$ incident cable words. On a string $x$ of $N$ bits its value is
\begin{equation}\label{hosteq}
    \mathcal V_F(x)=\sum_{i=0}^{D_s} 2^{-i}
             \sum_{\text{cable assignments}}\prod_u F(u,x_u,i,c_u).
\end{equation}
We will use hosts computed by circuits of arity at most $B_{50}$
and size at most $B_{10^{1200}}$, including inputs. The pin $i$
uses $2\ell+1$ bits. Return zero on out-of-range pins.

\entry{Descriptions by multisets}
A description specifies a set of valid binary row codes of fixed
length. A row has a ternary weight, an integer exponent, and a
list of postings. A posting adds a signed integer to an address
of fixed bit length. Each processor also makes exterior postings
as a function of its name and $x_u$. A multiset of valid rows is
accepted when
\begin{enumerate}
\item its cardinality is at most a specified cap, and the sum of
exponents lies in $[-D_s,0]$,
\item at each address the total, including the exterior, is at most
the first bit of the address.
\end{enumerate}
The value is the sum over accepted multisets of the product of
weights times two to the total exponent. An equality to zero uses
two addresses of threshold zero receiving opposite postings.
For balance of directed pairs one can just post $+1$ at an ordered
pair and $-1$ at its reverse. Use disjoint address tags for distinct
tests. Input-independent offsets can be posted by processor zero.

Circuits compute validity and all fields from row bits, and exterior
postings from the processor and its bit. Lists have fixed lengths
with zero padding. Use the following bounds, allowing the indicated
size for each circuit and also for its input and total output lengths.
\[
\begin{array}{c|c|c|c}
  &\text{arity}&\text{size}&\text{cap}\\ \hline
 A&B_{1000}&s_A=B_{10^{200}}&R_A=N B_{p+10^{10}} B_1\\
 B&B_{30000}&s_B=B_{10^{600}}&R_B=N B_{p-g/10}
\end{array}
\]
For $A$ include in the output a key for grouping the rows.
Take the caps to be the indicated integers. Each multiset contributes once regardless of how its rows could
be ordered.

We will use the two instances of Lemma~\ref{compress} specified by
\begin{equation}\label{twotriples}
 (m,z,t)=(10^{1300},p+10^{10},100),\qquad
          (10^{1400},p-g/2,10000).
\end{equation}
Assume the indicated tests in both instances. Our goal in this
appendix is to obtain a description of type $B$ with value within
$1/2$ of \eqref{hosteq} modulo two, simultaneously on all inputs.

\Topic{firstcut}{First compression}
\begin{lemma}\label{firstsoup}
Under the first assumption of \eqref{twotriples} every such host
has a description of type $A$ with value $\sim_{1/4}$ to that of
the host at every input. For every accepted multiset, each group
of rows with the same key has at most $B_{10^{950}}$ members.
The number of nonempty groups plus the sum over groups of the
numbers of addresses with nonzero net row posting in that group
is at most $N B_{p-g}$.
\end{lemma}
\begin{proof}
Use one slab for $F$, with terminals in the order of the header
$(u,b,i)$ followed by the cable words, each consecutive in its
given order. The grid bounds fit the first triple. Write
$Y=N B_{p+10^{10}}$. The bundle of $N$ copies has at most $Y$
terminals since $\ell n+3\ell+2\le B_{p+10^{10}}$.
Compress once and use $j=-i$ for each summand of \eqref{hosteq}.
The number of calls is at most $(D_s+1)2^{N\ell n}\le2^Y$.
Thus summing the errors in \eqref{compnear} costs at most
$2^{Y-YB_1}\le1/4$. We describe the resulting sum exactly.

\entry{Joining the panels}
A vertex carries its header and a kit record. Within each
processor keep the kit map, except for the port-zero stubs at
cable terminals. Join these across the corresponding hypercube
edge in reverse order. By Lemma~\ref{mapmoves} the resulting
connected map has genus at most $N\ell$. The header and record
identifier give a distinct name at each vertex. Apply
Lemma~\ref{partcert} with
\[
             m'=2^{B_{10^7}},\qquad a'=B_{2g}
\]
as name bound and cut parameter. The names fit because a kit
identifier takes at most $B_{200}$ bits. Write $K'$ for the
part bound. Here $Q'=2B_{2g}$ and
$\lceil\log_2(4Q')\rceil=2gT+3$, so the formula in the lemma
gives $K'\le B_{10^{950}}$.

\entry{Local tests and postings}
A row is the full environment of a vertex labeled by header,
record and cut certificate. Its key is the part name. Test that
the vertex and neighboring basic labels are well formed, and
apply the cut checks. For an ordinary port require an ordinary
mate at the same header with reversed kit socket. A port zero
at a cable terminal is special. Require its original socket to be
self-reversing, and its mate to be the special port at the correct
neighbor, axis and reversed slot with matching displayed bit and
the same pin. At all header terminals require the displayed bit
to be the specified header bit.

Post balance of directed pairs using the whole own label and port
and the indicated neighbor label and port. At roots post one unit
for the pair $(u,b)$, requiring equality to the exterior count of
one at $(u,x_u)$ and zero elsewhere. Post the record charges for
the gate, using the root at processor zero for the offsets
$-i\sigma_d-l_d$. Use the record weight and the exponent-coordinate
charge, adding $-i$ to this exponent just at that same root.
This implements the gate and the summand weight.

\entry{No extra configurations}
A passing multiset can first be matched by balance. Undo the
special edges, making the corresponding ports fixed. At each
processor the resulting record multiset is balanced with exactly
one root by the exterior test. Thus it gives the unique kit panel,
and its connectedness forces one header there. The special edges
are now forced by the terminal indices. They force a common pin
on the connected hypercube, and the terminal bits give just one
cable assignment. All basic vertex names are distinct, which
justifies applying soundness and uniqueness of the cut certificate
even in this direction. The environments are determined by the map.
Conversely every accepted bundle in the sum gives exactly this
multiset, of size at most $YB_1=R_A$ and with the required exponent
bounds. This proves equality of the two sums, including multiplicities.

\entry{Sparsity and circuit size}
If the cut has size $d'$ then
\[
        d'\le (R_A+K'N\ell)/B_{2g}.
\]
There are at most $d'+1$ groups by connectedness. Within a group
internal port postings cancel. The crossing ports give at most
$2d'$ nonzero addresses in all, the root equalities at most $2N$,
and the gate tests at most $B_1$ per group. Thus
\[
               (B_1+1)(d'+1)+2d'+2N\le N B_{p-g}.
\]
The term $K'N\ell$ is absorbed since $10^{950}+10^6<p$ and
$10^{10}+2<g$.

All functions of a single kit identifier, including the terminal
index, charges and socket labels, can be looked up one bit at a
time by a gate on $B_{200}$ inputs. The pin, names, slot and axis
comparisons use ordinary binary operations. In particular a slot
number uses $\lceil\log_2 n\rceil=pT$ bits. Address selection in a
header or selection of a bit to flip in a processor name uses
comparisons with the $O(\ell)$ positions. The parameter $u$ in
Lemma~\ref{partcert} is at most $B_{10^8}$ for large $T$.
All the preceding tests, address strings and postings fit the
type $A$ budget. For example even $O((B_{10^8})^{20})$ bits
and gates, allowing a full copy of the label in each posting,
are less than $s_A$. This uses the certificate checks, with no
lookup indexed by the whole header.
\end{proof}

\Topic{secondcut}{Compressing the groups}
\begin{lemma}\label{secondsoup}
Under the second assumption of \eqref{twotriples} every type $A$
description with the sparsity properties of Lemma~\ref{firstsoup}
has a type $B$ description with value $\sim_{1/4}$ to it on all inputs.
\end{lemma}
\begin{proof}
Put
\[
  Y=N B_{p-g/2},\qquad Q_0=N B_{p-g},\qquad
  H_0=B_{10^{230}},\qquad r_{\max}=B_{10^{960}} .
\]
Summarize each nonempty group by a list of $r$ slots, each of
$H_0$ bits. Slot zero contains the key, group cardinality and
total exponent. Each other slot contains one address with nonzero
net posting and its signed amount, in strictly increasing address
order. Use fixed injective encodings. For example, allow
$B_{10^{210}}$ bits for each signed total. This suffices since
there are at most $B_{10^{950}}$ rows per group, each making
at most $s_A$ postings of at most $s_A$ bits, and the same bound
on bits for the exponent. The list has $1\le r\le r_{\max}$,
since $1+B_{10^{950}}s_A\le r_{\max}$. The sum of lengths in
slots is at most $Q_0$.

\entry{Public data and local sums}
Consider profiles consisting of a set of such lists with distinct
keys. For the public test allow \emph{all} lists within the field
bounds, including repeated or unsorted addresses. Require valid
individual slot formats, $1\le r\le r_{\max}$, at most $Q_0$
slots in all, total reported cardinality at most $R_A$, and total
reported exponent $j$ in $[-D_s,0]$. Check the address inequalities
of $A$ by the reported postings together with the original exterior.
These checks do not require a report to be realizable.

For each possible length $r$ build a slab on $rH_0$ bits. At a
list $l$ its value $S_r(l)$ is the signed count of the nonempty
groups with that exact canonical summary and at most $B_{10^{950}}$
rows. Guess a sorted vector of row codes, with a unique trailing
blank convention, of padded length $B_{10^{950}}$. Check validity,
key, count, sum of exponents and the product of signs. Check also
the canonical form of the report, including nonzero amounts in
strict address order. Compare net postings by subtracting the
reported ones and summing at each address that occurs anywhere
in the two lists. This tests all addresses since the difference
elsewhere is zero. Reject by weight zero. Each possible group has
one sorted representation, even for repeated rows.

The preceding checks use copies of the type $A$ circuits and
ordinary bit operations. The combined length of guessed rows,
reports and emitted data is at most $B_{10^{970}}$ for large $T$.
All pairwise address comparisons, masked additions and order tests
can be implemented with at most a fixed tenth power of this
bound times an absolute constant, by comparing every pair and
adding one list per address, with carry bits for the length of
the lists. Copies of the row circuits fit the same bound.
Circuit size is therefore at most $B_{10^{1100}}$ and arity
at most $B_{1000}$. The grid construction fits the second triple
in \eqref{twotriples}.

For each input, the type $A$ value is exactly
\begin{equation}\label{profilesum}
    \sum_{\text{publicly allowed profiles }P}
       2^{j(P)}\prod_{l\in P}S_{r(l)}(l).
\end{equation}
Indeed, grouping the rows of an accepted multiset determines its
unique profile. Conversely at a profile the local groups have
distinct keys, so their union determines them all. A noncanonical
or impossible report contributes zero here. Include the empty
profile when allowed.

The total number of terminals per profile is at most $Q_0H_0\le Y$.
Encode a profile in key order by its slots with one end-of-list bit
per slot and the total length. The number of codes is at most
$2^Y$, since $(H_0+1)Q_0+\lceil\log_2(Q_0+1)\rceil\le Y$.
Apply Lemma~\ref{compress} to the single library indexed by
$1\le r\le r_{\max}$. Its error summed over \eqref{profilesum}
is at most $2^{Y-YB_1}\le1/4$.
We must implement the result over the same public profiles.
In particular we cannot assume that compression has preserved
the zeros of impossible reports.

\entry{Rows for the new description}
Use two kinds of row, each tagged by a pair $(k,r)$ of a key
and a length. A record row specifies a record of the kit for $r$.
A slot row specifies a position $0\le a<r$ and the contents
of this slot, in valid individual format. At position zero the
reported key must be $k$. Give slot rows weight one and record
rows their kit weight. Use the following postings.
\begin{enumerate}
\item Balance the sockets of the record rows separately for each
tag. Post one at a threshold-one address for $k$ at every root,
independent of $r$.
\item Require one slot row per corresponding first terminal of
a slot, by equality of the two counts at each tag and position.
Require equality of the bits at every position of the slot word
with those displayed by the terminal records, by equality of the
numbers of ones, indexed by tag, slot and bit number.
\item Slot rows implement the public test. Count one per slot,
post the reported group sizes and both signs of the reported
exponents from the headers, and use the reported postings at the
original addresses. Retain the original exterior postings, with
constant offsets for $Q_0,R_A$ and the bounds on $j$.
\item Record rows post their charges for the common gate. Slot-zero
rows post $\sigma_d$ times their reported exponent at coordinate
$d$, and exterior offsets supply $-l_d$. For the row exponent
use the exponent-coordinate charge on each record, the reported
exponent on each slot-zero row, and zero otherwise.
\end{enumerate}
Every used tag with records must contain exactly one root by
balance and the kit property. The root test enforces distinct
keys between tags. Thus the terminal tests give precisely one
row per slot with all its bits determined. There can be no
slot-only tag. Conversely the data of a public profile and an
accepted tuple of configurations determine exactly one multiset.
The value and exponent agree by construction. The exponent is
within the required range, and
\[
                   YB_1+Q_0\le R_B
\]
bounds the total number of rows. Hence the cap cannot remove
an intended choice.

\entry{Circuit bounds}
A kit identifier uses at most $B_{10100}$ bits. Lookup of a
record field, including membership, can take both $r$ and the
identifier as input, since
$B_{10100}+\lceil\log_2(r_{\max}+1)\rceil<B_{30000}$.
No table is indexed by the key or the whole slot word.
Use binary comparison, copying and arithmetic on the larger fields.
The slot and bit numbers of a terminal are read from its index
by division by $H_0$, a power of two. A slot row uses at most
$O(H_0+B_1+1)$ postings besides the public data. The original
exterior circuit is reused. All the indicated fields, copied
addresses and tests fit, for instance, in
$O((B_{10^{240}})^{10})$ bits and gates, which is within $s_B$.
Encoding each row by its tag, kind and fields with fixed padding
gives unique codes. This proves the lemma.
\end{proof}

\Sec{diagproof}{A universal signed count and the contradiction}{The diagonal argument}

Store a circuit's wiring and truth tables in the input and
check requests for those bits by sorting. The circuit still
receives the entire input, including its own description.

\begin{lemma}\label{hostdiag}
For each sufficiently large $T$ there is one host $F$ of the
size and arity in \Sref{descriptions} with the following property.
For every type $B$ description with value $V_B$, some input $x$
satisfies
\[
                        \mathcal V_F(x)=1+V_B(x).
\]
\end{lemma}

\begin{proof}
Put $s=s_B$, $w=B_{30000}$, $q=B_{p-g/10}$, so $R_B=Nq$.
Use $q$ row slots at each processor and one separate exterior slot.
Our goal for a fixed pin $i$ is to count each valid multiset of
total exponent $-i$ once with its own sign, and to add one if
$i=0$. All auxiliary checks must have unique successful data.
Require zero in every unused field.

\Topic{program}{Storing a circuit in the input}
Use one circuit on a mode bit and $s$ further bits, encoding
either a row with checked zero padding or a processor name and
its input bit with padding. Output validity, sign, signed exponent
and $s$ postings, with $s$ bits per address and per signed amount.
Extend addresses by trailing zeros, keeping the threshold bit.
Use zero for unused postings and trivial auxiliary outputs in
exterior mode. Multiplex the two original circuits by the mode bit,
test padding by conjunction and copy the $O(s^2)$ output bits
into fixed final positions. Pad with constant gates and sources
to $s^4$ gates of arity $w$.

Use distinct $\ell$-bit addresses in $x$ for two tables. For
each gate and argument, one bit per possible source singles out
its source among constants, inputs and earlier gates. For each
gate and $w$-bit argument word, one bit gives its output.
A tag and fixed fields use $w+O(\log s)<\ell$ bits. Set all
remaining bits of $x$ to zero.

In each slot guess the source indices and gate outputs. Check
source ranges, read arguments from the trace, request a one at
each claimed wiring address and the guessed output at each
resulting truth-table address. Correct answers to these
$s^4(w+1)$ requests force one trace by induction on gates.
Blanks run the same check on zero input and ignore the result.
Occupied rows must pass validity. Exterior slots use the actual
processor name and input bit.

\entry{Ordering the rows}
Sort occupied row words lexicographically with repetitions,
then put blanks last. Traverse processors in the order
$u\mathbin{\mathrm{xor}}\lfloor u/2\rfloor$ for $0\le u<N$.
Recovering bits from the high end proves bijectivity. Adding
one to $u$ changes just one bit of its image, so consecutive
comparisons are local. This places each multiset of size at most
$R_B$ uniquely. Multiply the occupied weights at each processor
for its local sign.

\Topic{sortproof}{Checking requests and charges}
Each processor forms a fixed number $J=q s^{10}$ of items using
padding. Both $J$ and $N$ are powers of two. Use the following
disjoint types of items.
\begin{enumerate}
\item For each request, its address and demanded bit. At processor
$u$ also include a reference item giving address $u$ and bit $x_u$.
\item For each posting of an occupied row or exterior slot, its
address and signed amount. Use zero contributions at unused positions.
\item At a separate common address, all occupied exponents and
one additional amount $i$ from processor zero.
\end{enumerate}
This fits since $w<s$ and there are $q+1$ slots at a processor.
Use a distinct padding type. Sort by type of group and address,
with references preceding requests at their address. Include the
original position as final tie breaker. For this sort, positions
are in the usual binary order with processor bits first and then
the index within a processor.

\entry{Sorting with neighbor comparisons}
Let $b=\log_2(NJ)\le2\ell$. For stages $h=1,\ldots,b$ do layers
$j=h-1,\ldots,0$, comparing positions differing just in bit $j$,
numbered from zero at the low end. In each pair the position
whose bit $j$ equals bit $h$ keeps the smaller item, with bit
$b$ taken as zero. Each layer is local or uses just one hypercube
axis. There are at most $b^2$ layers.

For completeness, after stage $h$ each aligned block of length
$2^h$ is sorted increasingly when bit $h$ is zero and decreasingly
otherwise. Test by thresholding at any item, which commutes with
each comparison. Initially in that stage the two halves are
increasing and decreasing respectively, so the ones form a circular
interval. When comparing opposite positions, if there are at most
half ones then the smaller half of the outputs is all zero and
the ones in the other half form a circular interval by projection.
If there are more, apply the same reasoning to the zeros. Hence
the two halves are separated in the required direction and each
again has the circular interval property. Induction on the remaining
layers proves the assertion, including the first stage. Thresholds
detect every inversion. This proves sorting, and all intermediate
arrays are uniquely forced by the comparisons.

\entry{Verifying the sorted list}
For the request groups, check that each starts with its reference
and that every subsequent request has the same bit as its predecessor.
There is exactly one reference per address. For the numerical groups
store the signed running total, reset at each change of group and
checked by addition at every step. At the end of each posting group
test the threshold. Unrepresented addresses have total zero and
automatically pass. At the end of the exponent group test equality
to zero. Use $s+2\ell+4$ bits for signed totals, enough since there
are $NJ\le 2^{2\ell}$ items and $i\le D_s$. Require fixed zeros
for annotations of other kinds.

Pass each block's last annotated item to the next processor
in binary order in $\ell$ layers. From the highest bit down,
exchange along an axis exactly when all lower bits are ones.
Those bits still have their original values, so this implements
increment. Check each layer locally. At processor zero ignore
the returned item and start the first group. Check groups ending
at a block boundary from the next block and the final group at
the last position. The sorted list forces every transfer and total.

\Topic{realhost}{Realizing the verifier as a host}
A processor's history contains its slots, traces, sorting layers,
annotations and increment layers. The checks use its history
and its neighbors' histories, its input bit, name and pin.
Check all initial items and padding with no free auxiliary bits.
Each item uses $O(s)$ bits since $\ell<s$, each trace $O(s^6)$.
Including $J$ items in $O(\ell^2)$ layers, a history uses at most
$q s^{40}<n/2$ bits since $40\cdot10^{600}<g/10$. Include
a branch bit and require agreement along edges, hence throughout
the connected hypercube. The additional branch requires pin
zero, otherwise zero histories and sign one.

Put the local history, fixed zero padding and the reversed
neighbor history on each cable. Check agreement of all local
copies. Reversed reading at the other end enforces the two
histories. Return zero on failure and the local sign otherwise.
For the prescribed $x$ and pin each passing row placement now
has one wiring. Conversely successful histories force the given
circuit evaluations and both numerical tests. Zero weights do
not affect either sum.

Two-input gates suffice. Select a source by comparison with
$O(s^4)$ indices and disjunction, or a neighbor by trying
$\ell$ axes. Comparisons, conditional copies and additions on
items cost $O(s^2)$ gates. With fewer than $n$ stored fields per
processor and $O(n^2)$ bits of input and neighbor histories,
these scans check all fields, transitions and cable copies within
$O(n^{20})<B_{10^{1200}}$ gates. Only the requests refer to the
simulated circuit, so the same host works for every description.

Summing at pin $i$ gives the signed count at exponent $-i$ plus
the indicator of $i=0$. Multiplying by $2^{-i}$ and summing over
pins proves the lemma.
\end{proof}

\Topic{closecross}{The two lists of tests}
\begin{proof}[Proof of Theorem~\ref{obstruction}]
Apply Lemma~\ref{compress} to the two triples of
\eqref{twotriples}. Take their $j_0$ values as $j_1,j_2$,
their maximum precision and count parameters as $A_*,D_*$,
and a standard $T_0$ meeting all eventual requirements,
including positivity in \eqref{testwidths}. If all tests pass
at $T\ge T_0$, Lemma~\ref{normalcrop} supplies both compression
hypotheses. For the fixed host of Lemma~\ref{hostdiag},
Lemmas~\ref{firstsoup} and \ref{secondsoup} give one type $B$
description satisfying $\mathcal V_F(x)\sim_{1/2} V_B(x)$
on every input. At the input of Lemma~\ref{hostdiag} this
forces $|1-2z|\le1/2$ for an integer $z$, a contradiction.

All constructions after choosing $T$ use finite codes. The
verifier table was fixed before the compressed description.
The inductions on libraries and histories use the arithmetic
predicates given above. Since the contradiction holds in any
model of $\PA$, completeness gives the stated provability.
\end{proof}

\clearpage
\phantomsection\label{sourcelist}
\section*{Sources and scope of the adaptations}
\addcontentsline{toc}{section}{Sources and scope of the adaptations}
\markright{Sources}
The references to the tensor papers below identify the arguments
adapted here. The dates given for the papers are the dates of the
linked repository directories. In particular the title pages of
\AT{} and \Ad{} are dated December 9. None of the cited preprints
is assumed to hold in a nonstandard model by virtue of its
ordinary mathematical statement.

\sourcegroup{The logical strength of Fermat's Last Theorem}
\phantomsection\label{refF}%
\noindent [F] Harvey Friedman,
\href{https://fomarchive.ugent.be/1999-April/003014.html}{\textit{Grand conjectures}},
Foundations of Mathematics mailing list, 16 April 1999,
Conjecture~1 and the discussion of Wiles's proof.

\phantomsection\label{refMc}
\noindent [Mc] Colin McLarty,
\href{https://doi.org/10.2178/bsl/1286284558}{\textit{What does it
take to prove Fermat's Last Theorem? Grothendieck and the logic
of number theory}}, Bulletin of Symbolic Logic 16 (2010), 359--377.

\phantomsection\label{refMa}
\noindent [Ma] Angus Macintyre,
\href{https://doi.org/10.1017/CBO9780511974236.004}{\textit{The
impact of G\"odel's incompleteness theorems on mathematics}},
in \textit{Kurt G\"odel and the Foundations of Mathematics},
Cambridge University Press, 2011, 3--26. See the appendix
on first-order arithmetic.

\phantomsection\label{refGK}
\noindent [GK] Petr Glivick\'y and V\'it\v{e}zslav Kala,
\href{https://doi.org/10.1002/malq.201500069}{\textit{Fermat's
Last Theorem and Catalan's conjecture in weak exponential
arithmetics}}, Mathematical Logic Quarterly 63 (2017), 162--174.
See also \href{https://arxiv.org/abs/1602.03580}{arXiv:1602.03580}.

\sourcegroup{Logic, descent and the last step}
\phantomsection\label{refS}%
\noindent [S] Stephen G. Simpson,
\href{https://assets.cambridge.org/97805218/84396/excerpt/9780521884396_excerpt.pdf}{\textit{Subsystems of Second Order Arithmetic}},
second edition, Cambridge University Press, 2009, Remark I.3.3.
We use the definable-set expansion of a model of $\PA$. All
residue-field calculations take place in the same model.

\phantomsection\label{refE}
\noindent [E] Riccardo Brasca, Sanyam Gupta, Omar Haddad,
David Lowry-Duda, Lorenzo Luccioli, Pietro Monticone,
Alexis Saurin and Florent Schaffhauser,
\href{https://github.com/leanprover-community/mathlib4/blob/fc4f59e577feb1a4956671bc04ac18aaaf8cd842/Mathlib/NumberTheory/FLT/Three.lean}{\src{Mathlib.NumberTheory.FLT.Three}},
Mathlib, version 4.36.0. Their descent uses a multiplicity
in the third cyclotomic ring. Section~\ref{cube} minimizes
the squared product of a signed triple in a model of $\PA$.

\phantomsection\label{refR}
\noindent [R] Kenneth A. Ribet,
\href{https://math.berkeley.edu/~ribet/Articles/invent_100.pdf}{\textit{On
modular representations of $\operatorname{Gal}(\overline{\Q}/\Q)$
arising from modular forms}}, Inventiones Mathematicae 100 (1990),
431--476. See the proof of Corollary~1.2 for the semistable curve.

\phantomsection\label{refW}
\noindent [W] Andrew Wiles,
\href{https://annals.math.princeton.edu/1995/141-3/p01}{Modular
elliptic curves and Fermat's Last Theorem}, and Richard Taylor
and Andrew Wiles,
\href{https://annals.math.princeton.edu/1995/141-3/p02}{Ring-theoretic
properties of certain Hecke algebras}, \textit{Annals of Mathematics}
141 (1995), no.~3, 443--551 and 553--572, respectively.
We invoke the established truth of Fermat's
Last Theorem on the standard integers only in deriving
Corollary~\ref{main}.

\phantomsection\label{refAn}
\noindent [An] Anthropic,
\href{https://github.com/anthropics/fermats-last-theorem}{\textit{Fermat's Last Theorem in Lean 4}},
2026. See the theorem \src{flt\_mathlib} in \src{FinalCheck.lean}.
The development credits the Imperial College London FLT project
led by Kevin Buzzard, \src{flt-regular} and Mathlib.

\phantomsection\label{refB}
\noindent [B] OpenAI,
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Beals-conjecture-and-primes-of-order-three-December-14-2026/paper.pdf}{\textit{Beal's conjecture and primes of order three}},
14 December 2026, Theorem~1.1. The accompanying
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/docs/385.md}{scope note for family 385}
distinguishes the formal proof from the paper argument.
This is related work on standard integers. We do not invoke
Beal's conjecture in the argument for the uniform height bound.

\clearpage
\markright{Sources}
\sourcegroup{Scope of the formal checks}
The partial formalization uses Lean 4.36.0, the
\href{https://github.com/leanprover-community/mathlib4/tree/fc4f59e577feb1a4956671bc04ac18aaaf8cd842}{Mathlib library}
and Shogo Saitou and Mash\=u Noguchi's
\href{https://github.com/FormalizedFormalLogic/Foundation/tree/14119ba5988abb0b18853362c94f7cde76673b50}{\textit{Formalized Formal Logic}}.
It treats the reduction in Section~\ref{logic}, the arithmetic
of \Sref{contact}, and parts of Section~\ref{plane} and
Appendix~\ref{localpatch}. In particular,
\src{FLTPA.provable\_of\_height\_obstruction} takes both the exclusion
of nonstandard solution heights and the truth of $\FLT$ on the
natural numbers as hypotheses. A separate Lean check verifies
the equivalence in \Sref{reduction}. Theorems~\ref{uniform}
and~\ref{obstruction} remain outside these formal checks.

\sourcegroup{Geometry and compression}
\phantomsection\label{refSt}%
\noindent [St] Volker Strassen,
\href{https://doi.org/10.1515/crll.1988.384.102}{\textit{The
asymptotic spectrum of tensors}}, Journal f\"ur die reine und
angewandte Mathematik 384 (1988), 102--152.

\phantomsection\label{refG}
\noindent [G] OpenAI,
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026/paper.pdf}{\textit{Euclidean geometry in the asymptotic spectrum of tensors}},
November 24, 2026. We use its spectral comparison, shifted crossing
and curvature arguments. We count the crossing states by finite
sums. In \Sref{width} we need only the triangle width, obtained
by copying a label along a strip and retaining the terms of
degree zero in a product of three wires.

\phantomsection\label{refT}
\noindent [T] OpenAI,
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Arithmetic-tensor-geometry-December-11-2026/paper.pdf}{\textit{Arithmetic tensor geometry}},
December 11, 2026. Part III gives the background for compression.

\phantomsection\label{refD}
\noindent [D] OpenAI,
\href{https://github.com/openai/math/tree/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Transcendence/Tensor/Diagonal}{\textit{Diagonal argument for the tensor crossing obstruction}},
source directory, consulted December 2026. The 75 Lean files in
this directory have the following Git tree identifier.
\par\noindent
\href{https://api.github.com/repos/openai/math/git/trees/949ae5988b6475dd058e6fb311d9ffe802bddd83}{\texttt{\small 949ae5988b6475dd058e6fb311d9ffe802bddd83}}\par
See in particular
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Transcendence/Tensor/Diagonal/PatchCrossing.lean}{\src{PatchCrossing}},
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Transcendence/Tensor/Diagonal/GrammarStep.lean}{\src{GrammarStep}},
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Transcendence/Tensor/Diagonal/PhaseA.lean}{\src{PhaseA}},
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Transcendence/Tensor/Diagonal/PhaseBOutput.lean}{\src{PhaseBOutput}},
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Transcendence/Tensor/Diagonal/HostSimulate.lean}{\src{HostSimulate}} and
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Transcendence/Tensor/Diagonal/Final.lean}{\src{Final}}.
The weighted partition, local expansions, grammar, two applications
of compression and signed diagonal computation are adapted from
this development. Our argument prescribes the widths and ternary
precision, uses plane trees and face permutations, implements
the second description with separate slot rows, and verifies
a circuit by sorted requests to input addresses. The passage to
models of arithmetic is part of the argument here. In particular
the quantified statement of Theorem~\ref{obstruction} is specific
to this manuscript.

\sourcegroup{Height and the arithmetic test}
\phantomsection\label{refC}%
\noindent [C] OpenAI,
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Adelic-comparison-for-tensors-and-Hodge-filtrations-December-11-2026/paper.pdf}{\textit{Adelic comparison for tensors and Hodge filtrations}},
December 11, 2026, Appendix A. We use rational tensors and
smooth on the grid by the finite couplings of \Sref{smooth}.
In \Sref{special}--\Sref{test} we count primes using one fixed
tensor and compare rational lifts only twice, for the rectangle
and for the final output.

\phantomsection\label{refA}
\noindent [A] OpenAI,
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/The-abc-conjecture-December-11-2026/paper.pdf}{\textit{The abc conjecture}}, December 11, 2026.
We use the Witt polynomial methods, polarization, the
unitriangular action, and the geometric estimates. The triangular comparison of coefficient tests in \Sref{extmap}
uses the two gradings directly. The rational positivity calculation
in \Sref{cap} precedes reduction at the prime.

\phantomsection\label{refV}
\noindent [V] OpenAI,
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026/paper.pdf}{\textit{Vojta's conjecture and strong Bombieri--Lang}},
December 11, 2026, Sections 3--7 and Appendix A. We use the
probe, transport and marked-position constructions. The input
here consists of three coprime powers with the same exponent.
The reduction to a fixed range of contact exponents in
\Sref{contact} makes all initial choices independent of that
exponent.

\end{document}